\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\else
  \usepackage{lmodern,fontspec}
  \IfFileExists{TeXGyreTermesX-Regular.otf}{
    \setmainfont{TeXGyreTermesX-Regular.otf}[
      BoldFont=TeXGyreTermesX-Bold.otf, ItalicFont=TeXGyreTermesX-Italic.otf,
      BoldItalicFont=TeXGyreTermesX-BoldItalic.otf]
  }{\setmainfont{Latin Modern Roman}}
  \IfFontExistsTF{Consolas}{\setmonofont{Consolas}}{\setmonofont{Latin Modern Mono}}
\fi
\usepackage[english]{babel}
\usepackage{microtype}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage{xcolor,graphicx,hyperref,bookmark,fancyhdr}
\hypersetup{colorlinks=true,linkcolor=blue!40!black,urlcolor=blue!40!black,
 citecolor=blue!40!black,pdftitle={Reconstruction and sign prediction from sampled prime factors},
 pdfauthor={Brice Pouly},pdfsubject={Prime-factor observations, optimal reconstruction, Liouville signs and communication}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\allowdisplaybreaks[2]
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\Cov}{\operatorname{Cov}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{\vspace{-8mm}\textbf{Reconstruction and sign prediction\\from sampled prime factors}}
\author{Brice Pouly\\[2mm]\small Prepared with AI assistance}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much of an integer can be recovered from a few of its prime factors?
We study exact prime labels sampled with logarithmic weights from an
integer of harmonic law, distinguishing reconstruction, certification
without error, and prediction of a prescribed sign. With one observed
integer, sampling with replacement has its transition at order
$\log M$, whereas sequential removal has a uniform termination profile
and a Gaussian transition at order $\log\log M$. For the two related
integers $n$ and $an+1$, $a\in\{1,3\}$, one conditionally independent
label from each gives optimal reconstruction probability $1/2+o(1)$;
the optimal zero-error certificate has mass $3-4\log2+o(1)$.
One diverging budget and one auxiliary label suffice for reconstruction
with probability tending to one under every coupling with the specified
conditional marginals. Under conditional independence of the two sampling chains, we determine
fixed-budget reconstruction and entropy profiles for the with-replacement,
without-replacement and mixed experiments, with matching reconstruction
upper bounds over all decoders.
Two labels also predict every prescribed sign with success at least
$3/4-o(1)$. For either Liouville sign we give a strict asymptotic upper bound below
$21293/26208$, using large-sieve cancellation, smooth-supported
dispersion, and an explicit extension to rational residue classes.
The remaining signed posterior is identified precisely. Finally, when
one observer knows a rough cofactor and another knows three complete
small-prime parts, reconstruction and one-message Liouville-sign prediction are
governed by a four-variable Dickman probability, for which we give a
reproducible numerical enclosure.
\end{abstract}
\tableofcontents
\section{Introduction and main results}
\label{sec:introduction}

Knowing a prime divisor of an integer gives both a congruence and a
piece of its factorisation. These two uses of the same observation
lead to different reconstruction mechanisms. Repeated observations
of a single integer must eventually determine its missing small
valuations. Observations of two neighbouring integers can instead
combine through the Chinese remainder theorem, long before either
factorisation has been fully revealed. This paper quantifies the
best decisions available from the exact observed labels.

A small example explains why the decision itself must be specified.
Take an origin in $[10,100)$, and suppose that the observations are
$5\mid n$ and $7\mid n+1$. The compatible origins are $20,55,90$.
Returning the least one is correct when the origin is $20$, even
though the same transcript cannot certify that answer without error.
Predicting a sign is a third problem: a transcript may be informative
about a sign even when it does not determine the integer. All three
questions concern the posterior distribution, but optimise different
functionals of it.

\subsection{The sampled-label experiments}

For an integer $M\ge3$, set
\begin{equation}\label{intro:harmonic}
 I_M=[M,M^2)\cap\mathbb N,\qquad
 T_M=\sum_{n\in I_M}\frac1n,\qquad
 \mu_M(n)=\frac{\mathbf1_{I_M}(n)}{nT_M},\qquad
 L=\log M,\quad V=\log\log M.
\end{equation}
The hidden origin is $n\sim\mu_M$. Write $v_p(n)$ for its prime
valuations, $\Omega(n)=\sum_pv_p(n)$,
$\omega(n)=\#\{p:p\mid n\}$ and $\lambda(n)=(-1)^{\Omega(n)}$.
All logarithms are natural unless a base is written explicitly.
For laws on the same space, $\TV(P,Q)=\tfrac12\|P-Q\|_1$.

At a nontrivial integer $u$, one prime label has distribution
\begin{equation}\label{intro:kernel}
 \kappa_u(p)=\frac{v_p(u)\log p}{\log u}.
\end{equation}
With replacement, each observation uses this kernel at the original
$u$. Without replacement, one occurrence of the selected prime is
removed and the kernel is applied to the remaining cofactor; after
termination the transcript is padded by a distinguished symbol.
The exact prime labels, their order and their repetitions are
observed. The unrevealed cofactor, $\log u$, and the total number of
prime factors are not supplied. When a final termination bit is
included, its role will be stated explicitly; we also prove the
corresponding limits without it.

For a transcript $\mathsf T$, define the optimal reconstruction
probability and sign advantage by
\begin{equation}\label{intro:risks}
 \mathcal R_M(\mathsf T)=\sup_{\widehat n}\Prb(\widehat n(\mathsf T)=n),
 \qquad
 \mathcal A_M(W;\mathsf T)=\|\E[W(n)\mid\mathsf T]\|_1,
\end{equation}
where $W:I_M\to\{-1,1\}$ is a prescribed sign. The best probability
of a correct sign decision is $(1+\mathcal A_M(W;\mathsf T))/2$.
An error-free certificate may output $\bot$, but every integer it
outputs must be correct on every positive-probability transcript.
There is no computational restriction on any decoder.

\subsection{One anchor: two observation clocks}

One anchor already displays the effect of the sampling rule. With
replacement, the transition occurs at $r\asymp\log M$.
Section~\ref{subsec:wr-critical} identifies the complete critical
profiles through a product of geometric--Poisson channels, including
the averaging over the unobserved logarithmic size. Their small-time
asymptotics are
\[
 I(\tau)\sim\frac{\pi^2}{12}\tau^2,
 \qquad J(\tau)\sim(\log2)\tau
 \qquad(\tau\downarrow0),
\]
where $I$ is the sign-advantage profile and $J$ the reconstruction
profile. The limit in $M$ is taken first. Below this scale both
quantities vanish; above it both tend to one.

Without replacement the correct clock is the total number of prime
occurrences. In the notation of Section~\ref{sec:wor},
\begin{equation}\label{intro:termination}
 \sup_{r\ge0}\left|\mathcal R_M^-(r)
                     -\Prb(\Omega(n)\le r)\right|\longrightarrow0,
\end{equation}
and the same comparison holds for the Liouville advantage.
Consequently, for fixed $t\in\mathbb R$ and
$r=V+t\sqrt V+o(\sqrt V)$, reconstruction tends to $\Phi(t)$ and
sign-prediction success to $(1+\Phi(t))/2$.
The nontrivial part of \eqref{intro:termination} is its upper bound:
every decoder has negligible extra success before termination.
The proof separates a finite set of small valuations, shows that
they are unlikely to be observed sufficiently far before termination,
and then lets this finite set grow. Erdős--Kac supplies the Gaussian
shape after this decision comparison has been established.

\subsection{Two anchors: the exact labels form a useful joining}

Take anchors $u_0=n$ and $u_1=an+1$, with $a\in\{1,3\}$.
Each chain follows one of the two rules above. For positive budgets,
one budget tending to infinity already suffices for reconstruction
with probability tending to one, for every coupling having the
specified conditional marginals. An explicit asymmetric decoder
combines the almost-complete factor information at one anchor with
one sufficiently large auxiliary prime at the other.

Exact fixed-budget profiles require conditional independence of
the two chains given $n$. Write $+$ for with replacement and $-$ for
without replacement. For positive fixed $r,s$,
\begin{align}
 \mathcal R_M^{+,+}(r,s)
   &\longrightarrow1-\binom{r+s}{r}^{-1},
   \label{intro:fixed-wr}\\
 \mathcal R_M^{-,-}(r,s)
   &\longrightarrow1-\int_{x+y\le1}f_r^-(x)f_s^-(y)\,dx\,dy,
   \label{intro:fixed-wor}\\
 \mathcal R_M^{+,-}(r,s)
   &\longrightarrow1-(r+1)^{-s},
   \label{intro:mixed}
\end{align}
where $x,y>0$ in the integral and
\[
 f_r^-(x)=\frac{[-\log(1-x)]^{r-1}}{(r-1)!},\qquad 0<x<1.
\]
The density for the with-replacement observed logarithmic product
is $f_r^+(x)=rx^{r-1}$.
These are classical size-biased partition densities. The arithmetic
step is to count the two-anchor observation jointly on the region
where its congruence modulus is smaller than the origin, and then
show that no decoder extracts a positive limiting reconstruction
mass from this region. Full proofs appear below, together with
the leading entropy and mutual-information coefficients.
No independence of the two complete affine factorisations is assumed.

In particular, one label at each anchor gives optimal reconstruction
$1/2+o(1)$. The optimal error-free certificate instead has mass
\begin{equation}\label{intro:certificate}
 3-4\log2+o(1).
\end{equation}
The gap comes from the distinction illustrated by the opening example:
a decoder may correctly choose one of several possible origins, while
an error-free certificate must abstain there.

\subsection{A universal sign guarantee and the Liouville remainder}

With one conditionally independent label at each anchor, there is an
observable acceptance region of mass $1/2+o(1)$ on which the decoder's
conditional error tends uniformly to zero. Returning any prescribed
sign of the decoded origin, and guessing fairly elsewhere, gives
success at least $3/4-o(1)$, uniformly over the prescribed sign.
A fixed periodic sign, for example $(-1)^n$, attains this limit.

For the arithmetic signs $W(n)=\lambda(n)$ or $\lambda(an+1)$, the
optimal success probability has the more informative form
\begin{equation}\label{intro:signed-profile}
 \operatorname{Succ}_M^*(W)=\frac34+\frac12\Lambda_M(W)+o(1),
\end{equation}
where $\Lambda_M(W)$ is the absolute mass of the signed posterior
on the unreconstructed sector, defined in
Section~\ref{sec:labels-signed-reduction}. This isolates the quantity that
would have to vanish to make the universal guarantee exact for
Liouville. Large-sieve cancellation, smooth-supported dispersion and
a rational-residue extension give, for both signs,
\begin{equation}\label{intro:sign-bound}
 \frac34\le\liminf_M\operatorname{Succ}_M^*(W)
 \le\limsup_M\operatorname{Succ}_M^*(W)
 \le\frac{13}{16}-\frac1{26208}-\frac38\gamma_\eta
 <\frac{21293}{26208}.
\end{equation}
The positive constant $\gamma_\eta$ is a specified Dickman integral.
The supplementary saving involving it is not assigned a numerical
value, because the smooth-dispersion input supplies its exponent by
existence. The rational-sector saving $1/26208$ is explicit.
The equality $\operatorname{Succ}_M^*(\lambda)=3/4+o(1)$ is not
proved here.

\subsection{A different observation: complete small-prime parts}

Part~\ref{part:communication} studies an experiment with substantially
more structured information. Alice receives $r_y(n)$; Bob receives
the complete $z$-smooth parts of $n+1,3n+1,3n+2$. The harmonic window
is now $(U,V]$, with $1\le U<V$, $y,z\to\infty$,
$\ell=\log(V/U)\to\infty$ and
$\log(2\max(y,z))=o(\ell)$. If
$b/\log_2y\to t$ and $\log z/\log y\to\tau$, the optimal
reconstruction probability is
\[
 P(t,\tau)=\Prb\{D_0<t,\ D_0<\tau(D_1+D_2+D_3)\},
\]
for independent Dickman probability variables. The reconstruction
upper bound permits interaction, while one message attains it. For
one message from Bob to Alice, optimal Liouville-sign success tends
to $(1+P(t,\tau))/2$. At equal thresholds and unlimited normalised
budget, $P(\infty,1)$ lies in
$(0.9302864610,0.9302864868)$. This different numerical value
belongs to the complete-table experiment, rather than to the
two-prime-label experiment.

Table~\ref{tab:experiments} collects the observation, budget and decision
assumptions. In particular, the three constants for one label at each
anchor concern three different loss functions. The numerical Dickman
constant concerns the richer complete-table experiment.
\begin{table}[p]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\caption{Observations, budgets and decision criteria. All displayed
performances are asymptotic; local computation is unrestricted.
For the sampled-label experiments, $n\sim\mu_M$ and
$M\to\infty$, the budgets are deterministic, and the two anchors
are $n$ and $an+1$, $a\in\{1,3\}$. The complete-table experiment has the different window
and threshold assumptions of Theorem~\ref{comm:thm-reconstruction}.}
\label{tab:experiments}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}
                   >{\raggedright\arraybackslash}p{.35\linewidth}
                   >{\raggedright\arraybackslash}p{.35\linewidth}@{}}
\toprule
Observation and budget & Limit or guarantee & Decision and hypotheses \\
\midrule
One anchor, with replacement; $r/\log M\to\tau>0$
& Reconstruction $J(\tau)$; Liouville advantage $I(\tau)$.
& Independent draws given $n$; $\log n$ is hidden.
The uniform-in-budget statements are absolute-error limits
(Section~\ref{sec:wr}). \\
\addlinespace[7pt]
One anchor, without replacement; deterministic $r$
& Reconstruction and Liouville advantage equal
$\Prb(\Omega(n)\le r)+o(1)$, uniformly in $r$.
& Sequential removal. If $r=V+o(\sqrt V)$, reconstruction tends to
$1/2$ and sign success to $3/4$. Termination conventions are treated
explicitly (Section~\ref{sec:wor}). \\
\addlinespace[7pt]
Two anchors; fixed positive budgets $r,s$
& Exact reconstruction profiles
\eqref{intro:fixed-wr}--\eqref{intro:mixed}; corresponding entropy
coefficients.
& Conditional independence of the two chains given $n$.
Budgets stay fixed as $M\to\infty$
(Sections~\ref{sec:replace-fixed}--\ref{sec:labels-fixed-entropy}). \\
\addlinespace[7pt]
Two anchors; positive budgets with $\max(r,s)\to\infty$
& Reconstruction probability tends to one.
& Sufficiency holds for every coupling with the specified conditional
marginals. Necessity uses conditional independence
(Corollaries~\ref{cor:asym-budget} and~\ref{cor:budget-budget-criterion}). \\
\addlinespace[7pt]
One label at each anchor
& Optimal reconstruction $1/2$; optimal zero-error certificate
$3-4\log2$; success at least $3/4$ for every prescribed sign.
& Conditional independence given $n$.
The certificate must never return a false integer; the other criteria
allow error. Liouville has the bounds
\eqref{intro:sign-bound}, with equality at $3/4$ left open. \\
\addlinespace[7pt]
Complete small-prime data; $b/\log_2 y\to t$, $\log z/\log y\to\tau$
& Optimal reconstruction $P(t,\tau)$.
At $t=\infty$, $\tau=1$, it lies in
$(0.9302864610,\allowbreak 0.9302864868)$.
& Alice knows $r_y(n)$; Bob knows the three neighbour parts.
The budget counts Bob's bits to Alice; Alice may send unlimited bits
in return. One message attains the bound
(Theorem~\ref{comm:thm-reconstruction}). \\
\addlinespace[7pt]
The same complete data; one message Bob $\to$ Alice
& Optimal $\lambda(n)$-prediction success
$(1+P(t,\tau))/2$.
& Bob's encoder uses his table and independent public randomness;
there is no preliminary message from Alice.
The sign upper bound is proved for this protocol
(Theorem~\ref{comm:one-message}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Previous work and the role of the arithmetic inputs}

The probabilistic structure of prime factors has a substantial classical
literature. Billingsley's work~\cite{Billingsley} concerns the distribution
of large prime divisors; Donnelly and Grimmett~\cite{DG} establish the
stick-breaking limit for logarithmically size-biased factors removed
successively. Arratia~\cite{Arratia} develops couplings with
Poisson--Dirichlet factor sizes, and Haddad and
Koukoulopoulos~\cite{HaddadKoukoulopoulos} prove an optimal-order refinement
of the logarithmic-factor coupling. The GEM densities and Ewens partition
weights used below are part of the partition theory described by
Pitman~\cite{Pitman}. Bach's algorithm~\cite{Bach} addresses the related
generative problem of producing a uniform random integer together with
its factorisation. In the present experiments, the integer is hidden and
only specified samples of its factors are observed. The factor-size
limits are inputs to the decision analysis; they do not determine the
posteriors of the exact prime labels. Likewise, the Gaussian theorem for
the number of prime factors is due to Erdős and Kac~\cite{EK}; its transfer
to the harmonic window here follows by partial summation.

The harmonic Euler model in Part~III also has a direct antecedent.
Pinsky~\cite[Proposition~1 and Theorem~1]{Pinsky} gives the exact law
proportional to $1/a$ on integers supported on a finite initial set of
primes, its independent geometric valuations, and the Dickman limit of
the normalised logarithm, with density $e^{-\gamma}\rho$.
Jaramillo and Yang~\cite[Proposition~4.1 and Section~4.3]{JaramilloYang}
discuss the representation of a harmonic integer in $[1,N]$ by independent
geometric valuations conditioned on their product being at most $N$.
Further developments concern conditioned Dickman limits for additive
functionals~\cite{BernalJaramillo} and attenuated Poisson--Dirichlet
approximations for the prime-factor configuration of a harmonic
sample~\cite{BernalTorresJaramillo}. Thus neither the Euler model nor its
Dickman marginal is a contribution of this paper. The additional work
in Part~III is the joint separation of the small-prime parts from the
remaining logarithmic location on a moving harmonic window, followed by
the decision and communication analysis. General total-variation
comparisons with geometric models for sequences of positive level of
distribution are developed by Gorodetsky~\cite{Gorodetsky}; the simultaneous
weighted cell estimates needed here are stated and proved in the form
used by our protocols.

Information-theoretic arguments involving prime factorisation appear,
for example, in Kontoyiannis~\cite{Kontoyiannis}. Delsol et
al.~\cite[Sections~6.3--6.4]{Delsol} study reconstruction from full prime
signatures and congruence data, with observations and priors different
from the sampled-label experiments. The correlated-source coding
theorem of Slepian and Wolf~\cite{SlepianWolf} provides a broader context
for communication with side information; it concerns repeated samples
from a fixed joint source, whereas our profiles concern one arithmetic
sample from a growing family. The public hashing step uses the classical
universal-hashing principle of Carter and Wegman~\cite{CarterWegman}.
The binary Bayes-error/entropy inequalities are classical as well; see
Hellman and Raviv~\cite{HellmanRaviv}. In each case the paper's task is to
identify the relevant arithmetic posterior or collision law. The
inversion formula used in the certified Dickman calculation is the
classical formula of Gil-Pelaez~\cite{GilPelaez}.

For the two-anchor logarithmic limit, the analytic input is
Teräväinen's binary correlation theorem~\cite{Teravainen}. We give the
transfer from fixed thresholds to thresholds depending on the origin,
and the restriction needed for the anchor $3n+1$. Independence of the
limiting normalised logarithms does not imply independence of the exact
labels: their joint entropy and total variation retain substantial
dependence. Recent preprints~\cite{OpenAIJointDickman,OpenAITwoPoint}
address ordinary joint Dickman laws for the largest prime factors of
consecutive integers and
ordinary two-point correlations of multiplicative functions. They are
included for context; the proofs here use the explicitly stated
Teräväinen and dispersion inputs. Results for fixed affine forms do not
by themselves supply the uniform estimates over growing moduli and
residues required by the signed posteriors.

The sign upper bounds use the classical Liouville exponential-sum
estimate recalled in~\cite{MRT}, the smooth-support theorem of
Drappeau--Granville--Shao~\cite{DrappeauGranvilleShao}, Green's bilinear
reduction~\cite{Green}, and Bettin--Chandee's Kloosterman-fraction
bound~\cite{BettinChandee}. Later results improve several distribution
ranges. Fouvry and Radziwiłł~\cite[Corollary~1.3]{FouvryRadziwill} reach
level $17/33-\varepsilon$ for multiplicative functions under their
Siegel--Walfisz hypothesis, with a common integer residue and error
$O_\varepsilon(x/(\log x)^{1-\varepsilon})$; their prime-modulus convolution theorem has
a stronger error in its own range. Pascadi's published
Theorem~1.7~\cite{Pascadi} reaches level $66/107-\varepsilon$ for
one-bounded completely multiplicative functions with smooth support
and a Siegel--Walfisz condition, allowing specified rational classes;
its smoothness and residue ranges remain part of the hypothesis.
His Theorem~4.2 makes the removal of small-conductor characters
explicit. Wright's Theorem~2.1~\cite{Wright} treats Kloosterman fractions
with a partially fixed denominator and is structurally relevant to the
denominator factors arising here. Applying these results to our
posteriors would require verifying their coefficient norms, parameter
ranges, character terms, and frequency sums. We retain the proved
denominator cost and the range $39\vartheta+22\kappa<20$ obtained from
the stated Green--Bettin--Chandee argument; we do not identify that range
with the best distribution level available in other settings.

The smooth-number approximation is credited to de
Bruijn~\cite{deBruijn}. Friable averages of oscillating functions form
another established part of the analytic background; see de la Bretèche
and Tenenbaum~\cite{BretecheTenenbaum}. The communication proofs use the
classical additive and multiplicative large sieves and the
fixed-dimensional fundamental lemma of the sieve~\cite{IwaniecKowalski},
with their uniformity requirements recorded below.

The results are therefore formulated at the level of the specified
observation experiments: their optimal decision profiles, the effect
of combining two anchors, and the signed dispersion transfers that
control the remaining ambiguity. The reconstruction target is a hidden
integer. In the quadratic-probe model~\cite{PoulyProbes}, a public panel
of randomly chosen primes probes the Legendre symbols of \(n,n+1,3n+1,3n+2\).
Here the conditional sampling
law selects prime divisors of the forms themselves, with weights given
by their valuations and logarithms. In~\cite{PoulyTraces}, the target is instead a multiplicative
function observed on prescribed quadratic traces. Finally, a high
probability of reading a Liouville sign does not estimate its
unconditional mean; Section~\ref{sec:quartic} records the covariance
that remains for a quartic correlation.

\subsection{Organisation and limits}

Part~I builds the one-anchor profiles, the two-anchor decoders, and
the fixed-budget reconstruction and entropy formulas. Part~II passes
from reconstruction to sign decisions, proves the cancellation
estimates, and distinguishes observable confidence from a zero-error
certificate. Part~III gives a self-contained treatment of the
complete-table communication experiment and its numerical constant.
In all fixed-budget asymptotics, the budgets are held fixed while $M\to\infty$;
no growing-budget uniformity is inferred from them. The uniform
one-anchor profiles and the coupling-independent reconstruction
estimates have their own proofs. This separation of contracts is
also used whenever a parameter must be sent to zero after the
arithmetic limit.
\part{Reconstruction from sampled labels}
\section{A small-prime factorization shared by the two experiments}
\label{sec:common}

The obstruction to reconstructing an integer from a few sampled factors is
already present in any fixed finite set of small primes. We first separate
those valuations from the remaining cofactor. Throughout, $M\ge3$ is an
integer, $I_M=[M,M^2)\cap\mathbb N$, $L=\log M$ and
$\mu_M(n)=\mathbf1_{I_M}(n)/(nT_M)$, where
\begin{equation}\label{eq:common-divisibility}
 T_M=\sum_{n\in I_M}\frac1n=L+O(M^{-1}),\qquad T_M\ge L,
 \qquad \Prb_{\mu_M}(a\mid n)\le\frac2a\quad(a\ge1).
\end{equation}
For the divisibility bound, write $n=ak$ and use the upper bound $1+L$
for the harmonic sum over $k\in[M/a,M^2/a)$.

Fix a finite set $S$ of primes before taking $M\to\infty$, and put
\[
 P_S=\prod_{p\in S}p,\qquad c_S=\prod_{p\in S}(1-p^{-1}),\qquad
 d=D_S(n)=\prod_{p\in S}p^{v_p(n)},\qquad m=n/d.
\]
An integer is called $S$-smooth if all its prime factors belong to $S$.
The probability measure
\[
 \pi_S(d)=\frac{c_S}{d}\mathbf1_{\{d\text{ is }S\text{-smooth}\}}
\]
has independent geometric valuations:
$\Prb(v_p(d)=e)=(1-p^{-1})p^{-e}$ for $e\ge0$.
This classical small-prime model is discussed in
\cite[\S1.1]{Arratia}. For a harmonic integer on $[1,N]$,
Jaramillo and Yang~\cite[Proposition~4.1]{JaramilloYang} give an exact
representation by independent geometric valuations conditioned on
their product being at most $N$. The comparison below also separates
the remaining cofactor and pays for moving the harmonic window;
its product reference law is not conditioned on that product bound.
Define
\[
 a_{M,S}=\mu_M((n,P_S)=1),\qquad
 \rho_{M,S}=\mu_M(\,\cdot\mid(n,P_S)=1).
\]
For all sufficiently large $M$, depending on $S$, the conditional measure
is defined and $a_{M,S}=c_S+O_S((ML)^{-1})$.

\begin{lemma}[An independent small part]\label{lem:small-part}
The law $\eta_M=\mathcal L(D_S(n),n/D_S(n))$ satisfies
\begin{equation}\label{wr:base-tv}
 \beta_{M,S}:=\TV(\eta_M,\pi_S\otimes\rho_{M,S})
 =O_S(L^{-1}+M^{-1/2}).
\end{equation}
The product $dm$ under the reference law need not belong to $I_M$;
the displayed error includes this change of window.
\end{lemma}

\begin{proof}
The unique decomposition $n=dm$ gives
\[
 \eta_M(d,m)=\frac{
 \mathbf1_{\{d\text{ is }S\text{-smooth}\}}
 \mathbf1_{(m,P_S)=1}\mathbf1_{M\le dm<M^2}}{dmT_M}.
\]
Replace the last indicator by $\mathbf1_{M\le m<M^2}$. If $d\le M$,
the harmonic sum over the symmetric difference of the two windows is
at most $2\log d+O(d/M)$; if $d>M$, it is $O(L+1)$. The convergent
series
\[
 \sum_{d\ S\text{-smooth}}\frac{\log d}{d}<\infty,
 \qquad
 \sum_{d\ S\text{-smooth}}d^{-1/2}
 =\prod_{p\in S}(1-p^{-1/2})^{-1}<\infty
\]
show that the change has $\ell^1$ cost $O_S(L^{-1}+M^{-1/2})$.
Indeed, the number of $S$-smooth $d\le M$ is $O_S(\sqrt M)$,
and the reciprocal sum over $d>M$ is $O_S(M^{-1/2})$.
Inclusion--exclusion at the fixed modulus $P_S$ gives
\[
 H_{M,S}:=\sum_{\substack{m\in I_M\\(m,P_S)=1}}\frac1m
 =c_SL+O_S(M^{-1}).
\]
The modified measure has mass $H_{M,S}/(c_ST_M)=1+O_S((ML)^{-1})$,
and its normalization is exactly $\pi_S\otimes\rho_{M,S}$.
\end{proof}

We shall use the finite constants
\begin{equation}\label{eq:common-moments}
 h_S:=\E_{\pi_S}\Omega(d)=\sum_{p\in S}\frac1{p-1},\qquad
 b_S:=\E_{\pi_S}\log d=\sum_{p\in S}\frac{\log p}{p-1}.
\end{equation}
Two different properties of the small part control the two decision
problems:
\[
 \max_d\pi_S(d)=c_S\longrightarrow0,
 \qquad
 \ell_S:=\E_{\pi_S}\lambda(d)
 =\prod_{p\in S}\frac{p-1}{p+1}\longrightarrow0
\]
as $S$ increases to the set of all primes. The first bound controls
exact reconstruction; the second controls parity. Both limits follow
from $\sum_p1/p=\infty$.

Appending the same observation kernel contracts total variation. Thus
the error in a success probability is at most $\beta_{M,S}$, whereas
the error in the expectation of a function bounded in absolute value
by one is at most $2\beta_{M,S}$.

\section{One anchor with replacement}
\label{sec:wr}

Given $n\sim\mu_M$, draw independent prime labels with common law
\[
 \kappa_n(q)=\frac{v_q(n)\log q}{\log n},\qquad
 \mathcal P_r=(P_1,\ldots,P_r)\sim\kappa_n^{\otimes r}.
\]
The observation contains the exact labels, their order and their
repetitions. It does not contain $\log n$. Write
\[
 \mathcal R_M^+(r)=\sup_{\widehat n}\Prb\{\widehat n(\mathcal P_r)=n\},
 \qquad
 \mathcal A_M^+(r)=\left\|\E[\lambda(n)\mid\mathcal P_r]\right\|_1.
\]
The optimal sign-prediction probability is $(1+\mathcal A_M^+(r))/2$.
Decision rules may depend on $M,r$ and have unrestricted computational
complexity. Independent randomization does not improve either optimum.

\subsection{Small valuations below the logarithmic scale}

Append the exact kernel $\kappa_{dm}^{\otimes r}$ to both laws in
Lemma~\ref{lem:small-part}. Under the product law, $m\ge M$ and
$(d,m)=1$, so, for $d>1$,
\[
 \kappa_{dm}=\frac{\log m}{\log(dm)}\kappa_m
             +\frac{\log d}{\log(dm)}\kappa_d.
\]
A coordinatewise coupling replaces the kernel by
$\kappa_m^{\otimes r}$ at cost at most $r\log d/L$; the cost is zero
when $d=1$. Since $\E_{\pi_S}\log d=b_S<\infty$, the true joint law
of $(d,m,\mathcal P_r)$ is within total variation
\begin{equation}\label{wr:small-tv}
 O_S\left(\frac{r+1}{L}+M^{-1/2}\right)
\end{equation}
of the experiment in which $d\sim\pi_S$ and $m\sim\rho_{M,S}$ are
independent and then $\mathcal P_r\sim\kappa_m^{\otimes r}$.
This second kernel replacement will only be used when $r=o(L)$.

In the reference experiment, $d$ is independent of $(m,\mathcal P_r)$.
For any decoder and fixed $(m,\mathcal P_r)$, the equality
$\widehat n(\mathcal P_r)=dm$ selects at most one value of $d$.
Consequently,
\begin{equation}\label{wr:low-reconstruction}
 \mathcal R_M^+(r)\le c_S+
 O_S\left(\frac{r+1}{L}+M^{-1/2}\right).
\end{equation}
For any test $|\varphi|\le1$, complete multiplicativity gives
\[
 \left|\E_{\rm ref}\lambda(dm)\varphi(\mathcal P_r)\right|
 \le\left|\E_{\pi_S}\lambda(d)\right|
 =\prod_{q\in S}\frac{1-q^{-1}}{1+q^{-1}}.
\]
Conditional duality therefore yields
\begin{equation}\label{wr:low-sign}
 \mathcal A_M^+(r)\le\prod_{q\in S}\frac{1-q^{-1}}{1+q^{-1}}
 +O_S\left(\frac{r+1}{L}+M^{-1/2}\right).
\end{equation}
For $r_M=o(L)$, first let $M\to\infty$ with $S$ fixed and then
let $S=\{q:q\le Q\}$ increase through the primes. We obtain
\begin{equation}\label{wr:low-limits}
 \mathcal R_M^+(r_M)\longrightarrow0,
 \qquad \mathcal A_M^+(r_M)\longrightarrow0.
\end{equation}
The small-prime set remains fixed during the arithmetic limit.

\subsection{An explicit decoder above the logarithmic scale}
\label{subsec:wr-high}

Let $N_q=\#\{j:P_j=q\}$ and $R_r=\prod_{q:N_q>0}q$. For $r\ge1$
the transcript alone defines
\begin{equation}\label{wr:decoder}
 \widehat e_q=\left\lfloor\frac{N_q\log R_r}{r\log q}+\frac12\right\rfloor,
 \qquad \widehat n_r=\prod_{q:N_q>0}q^{\widehat e_q}.
\end{equation}
There are finite absolute constants $C_1,C_2$ such that
\begin{equation}\label{wr:high-error}
 \Prb(\widehat n_r\ne n)\le C_1\frac Lr+\frac{C_2}{L}
 \qquad(M\ge3, r\ge1).
\end{equation}
Here is a proof retaining the dependence on the sample size.
Define the radical defect
\[
 D(n)=\log\frac n{\operatorname{rad}(n)}
 =\sum_q\sum_{k\ge2}(\log q)\mathbf1_{q^k\mid n}
\]
and the convergent constants
\[
 U_1=\sum_q\frac{\log q}{q(q-1)},\qquad
 U_2=\sum_q\frac{(q+1)(\log q)^2}{q(q-1)^2},\qquad
 S_0=\sum_q\frac1{(q-1)\log q}.
\]
The first two series converge by comparison with sums over integers;
the third follows from Chebyshev's bound $\pi(x)\ll x/\log x$,
summed over dyadic intervals. The divisibility estimate
\eqref{eq:common-divisibility} implies
\begin{equation}\label{wr:radical-moments}
 \E D\le2U_1,\qquad \E D^2\le2(U_1^2+U_2),
 \qquad \max_qv_q(n)\le1+D/\log2.
\end{equation}
For the diagonal contribution to the second moment, use
$\sum_{k,j\ge2}q^{-\max(k,j)}=(q+1)/(q(q-1)^2)$;
for distinct primes use the product of their powers.

In the proof only, introduce
$\widetilde e_q=N_q\log n/(r\log q)$ for $q\mid n$.
The conditional binomial law gives
\[
 \E[\widetilde e_q\mid n]=e_q:=v_q(n),\qquad
 \operatorname{Var}(\widetilde e_q\mid n)
 \le\frac{2e_qL}{r\log q}.
\]
Chebyshev's inequality at threshold $1/3$, followed by a union bound
and $\E v_q(n)\le2/(q-1)$, yields
\[
 \Prb(G^c)\le36S_0L/r,\qquad
 G=\{\text{for every }q\mid n: |\widetilde e_q-e_q|<1/3\}.
\]
On $G$, every prime divisor has been observed and $R_r=\operatorname{rad}(n)$.
The difference between $\widetilde e_q$ and the quantity rounded in
\eqref{wr:decoder} is at most
\[
 (e_q+1/3)\frac D{\log n}
 \le\frac1L\left(\frac43D+\frac{D^2}{\log2}\right).
\]
If the right side is less than $1/6$, all the rounded valuations are
correct. Markov's inequality and \eqref{wr:radical-moments} prove
\eqref{wr:high-error}, for example with
\[
 C_1=36S_0,\qquad
 C_2=16U_1+\frac{12(U_1^2+U_2)}{\log2}.
\]
Thus $r_M/L\to\infty$ implies
$\mathcal R_M^+(r_M)\to1$ and $\mathcal A_M^+(r_M)\to1$.
More generally, any deterministic sign $W_M(n)$ can then be predicted
with vanishing error by evaluating $W_M(\widehat n_r)$, extending it
arbitrarily outside $I_M$ if necessary. These are averaged statements
under $\mu_M$. Pointwise reconstruction from the sampling law is
impossible, since $\kappa_{n^k}=\kappa_n$.

\subsection{Recovering the logarithmic size before the integer}

The product of the distinct observed labels satisfies
\[
 \log\frac n{R_r}=D(n)+\sum_{q\mid n}(\log q)\mathbf1_{N_q=0}.
\]
Put $a=r/(2L)>0$. A prime of valuation $e$ is missed with conditional
probability at most $q^{-ae}$. Since
$\Prb(v_q(n)=e)\le2q^{-e}$,
\begin{equation}\label{wr:log-mass}
 \E\log\frac n{R_r}
 \le2U_1+2\sum_q\frac{\log q}{q^{1+a}-1}
 =2U_1-2\frac{\zeta'(1+a)}{\zeta(1+a)}
 \ll1+L/r.
\end{equation}
The last estimate follows by partial summation from
$\sum_{k\le x}\Lambda(k)\ll x$. Hence
$\log R_{r_M}/\log n\to1$ in $L^1$ whenever $r_M\to\infty$.
In the range $r_M\to\infty$ and $r_M=o(L)$, almost all of the
logarithmic size is recovered, although exact reconstruction has
vanishing success probability and the optimal Liouville prediction
has success tending to $1/2$.

\subsection{The geometric--Poisson channel at the critical scale}
\label{subsec:wr-critical}

For $a\ge0$, let $\operatorname{Poi}_a(k)=e^{-a}a^k/k!$, with
$\operatorname{Poi}_0(0)=1$. For a prime $q$ and $u\ge0$, define
\begin{align}
 w_q(e,k;u)&=(1-q^{-1})q^{-e}\operatorname{Poi}_{ue\log q}(k),
 \qquad e,k\ge0,\label{wr:local-law}\\
 I_q(u)&=\sum_{k\ge0}\left|\sum_{e\ge0}(-1)^e w_q(e,k;u)\right|,
 &J_q(u)&=\sum_{k\ge0}\max_{e\ge0}w_q(e,k;u).
 \label{wr:local-values}
\end{align}
These are respectively the optimal parity advantage and exact-value
success for a geometric valuation observed through a Poisson count.
For $\tau>0$, put
\begin{equation}\label{wr:profiles}
 I(\tau)=\int_1^2\prod_qI_q(\tau/s)\,ds,\qquad
 J(\tau)=\int_1^2\prod_qJ_q(\tau/s)\,ds.
\end{equation}

\begin{theorem}[Critical profiles with replacement]\label{thm:wr-profile}
For every fixed $\tau>0$,
\begin{equation}\label{wr:pointwise}
 \mathcal A_M^+(\lfloor\tau L\rfloor)\longrightarrow I(\tau),\qquad
 \mathcal R_M^+(\lfloor\tau L\rfloor)\longrightarrow J(\tau).
\end{equation}
Both profiles are continuous and nondecreasing, take values strictly
between zero and one on $(0,\infty)$, and tend to one at infinity.
After the limit in $M$, they satisfy
\begin{equation}\label{wr:small-intensity}
 I(\tau)\sim\frac{\pi^2}{12}\tau^2,\qquad
 J(\tau)\sim(\log2)\tau\qquad(\tau\downarrow0).
\end{equation}
\end{theorem}

\paragraph{An auxiliary cofactor that can be estimated.}
Fix $Q\ge2$ and $S=\{q:q\le Q\}$. Temporarily reveal
$m=n/D_S(n)$, and denote the enriched optima by
$\mathcal A^{\rm aux}_{M,Q}$ and $\mathcal R^{\rm aux}_{M,Q}$.
The original transcript already provides
$\widehat m_Q=\prod_{q>Q,N_q>0}q$. If $r=\lfloor\tau L\rfloor$,
then, for large $M$, $r\ge\tau L/2$, and a prime $q>Q$ of
valuation $e$ is missed with probability at most $q^{-\tau e/4}$.
Thus
\begin{equation}\label{wr:oracle-error}
 \Prb(\widehat m_Q\ne m)
 \le2\sum_{q>Q}\left(q^{-2}+\frac1{q^{1+\tau/4}-1}\right)
 =:\delta_Q(\tau)\longrightarrow0.
\end{equation}
The two summands pay respectively for repeated large prime factors
and for unobserved large primes. Replacing the auxiliary cofactor by
its estimate in an optimal rule gives
\begin{equation}\label{wr:oracle-remove}
 \begin{split}
 0&\le\mathcal A^{\rm aux}_{M,Q}-\mathcal A_M^+(r)\le2\delta_Q(\tau),\\
 0&\le\mathcal R^{\rm aux}_{M,Q}-\mathcal R_M^+(r)\le\delta_Q(\tau).
 \end{split}
\end{equation}
These comparisons are uniform over all decision rules.
Lemma~\ref{lem:small-part} next replaces the law of $(d,m)$ by
$\pi_S\otimes\rho_{M,S}$ while retaining the exact kernel
$\kappa_{dm}^{\otimes r}$. Its error tends to zero by contraction,
even when $r\asymp L$. The subcritical replacement of that kernel
by $\kappa_m^{\otimes r}$ is not made here.

\paragraph{The small counts are sufficient.}
Write $e_q=v_q(d)$ and $K_q=\#\{j:P_j=q\}$ for $q\in S$.
Conditional on $(d,m)$, these counts and the count outside $S$
are multinomial with probabilities
\[
 \alpha_q=\frac{e_q\log q}{\log m+\log d},\qquad
 \alpha_0=\frac{\log m}{\log m+\log d}.
\]
Given $m$ and the small counts, the category positions are uniform
and the outside labels have law $\kappa_m$, independently of $d$.
The rest of the transcript therefore provides no further information
about $d$. This sufficiency statement holds for the finite experiment.

Set $s=\log m/L\in[1,2]$, and first restrict to $d\le D$. Uniformly
in $m$,
\[
 \sum_{q\in S}\alpha_q=O_D(L^{-1}),\qquad
 r\alpha_q=(\tau/s)e_q\log q+O_{D,\tau}(L^{-1}).
\]
The total count of the small categories can be coupled to a Poisson
variable at cost at most $2r(\sum\alpha_q)^2=O_{D,\tau}(L^{-1})$.
Given this total, the allocation among categories is unchanged, so
the vector couples to independent Poisson variables of means
$r\alpha_q$. Changing these means to $(\tau/s)e_q\log q$ costs
at most the sum of their differences. The tail $d>D$ has mass
$\pi_S(d>D)\to0$, uniformly in $m$. Taking $M\to\infty$ and then
$D\to\infty$ proves total-variation convergence of the joint law of
the small valuations and counts to the finite product of the channels
\eqref{wr:local-law}, uniformly in $m$.

The known sign $\lambda(m)$ can be removed. Absolute convergence
and product factorization give optimal values
$\prod_{q\in S}I_q(u)$ and $\prod_{q\in S}J_q(u)$, where $u=\tau/s$.
Each local value is continuous: truncate the valuation, use
total-variation continuity of Poisson laws, and then remove the
geometric tail. Under $\rho_{M,S}$, the variable $s=\log m/L$
converges to the uniform distribution on $[1,2]$, by harmonic
inclusion--exclusion at the fixed modulus $P_S$. Consequently,
\[
 \lim_M\mathcal A^{\rm aux}_{M,Q}
 =\int_1^2\prod_{q\le Q}I_q(\tau/s)\,ds,\qquad
 \lim_M\mathcal R^{\rm aux}_{M,Q}
 =\int_1^2\prod_{q\le Q}J_q(\tau/s)\,ds.
\]
The total number of samples has remained deterministic. Poisson
limits have only been used for a fixed finite collection of small
prime counts.

\paragraph{Infinite products and removal of the cofactor.}
Put $x=q^{-1}$ and $y=q^{-1-u}\le x$. The parity rule that answers
$+1$ at count zero and $-1$ otherwise has correlation
\[
 A_q(u)=(1-x)\left(\frac2{1+y}-\frac1{1+x}\right)
 =1-\frac{2(y+x^2)}{(1+x)(1+y)}>0.
\]
The valuation rule that answers zero at count zero and one otherwise
has success
\[
 B_q(u)=(1-x)(1+x-y)=1-x^2-(1-x)y>0.
\]
It follows that
\[
 1\ge I_q\ge A_q,\quad 1-I_q\le2y+2x^2,\qquad
 1\ge J_q\ge B_q,\quad1-J_q\le y+x^2.
\]
The defects are uniformly summable for $u\ge u_0>0$, so the infinite
products are positive and continuous on $(0,\infty)$. They are
strictly less than one: when the count at prime $2$ is zero, several
valuations of different parity still have positive posterior mass.
Letting $Q\to\infty$ in \eqref{wr:oracle-remove} establishes
\eqref{wr:pointwise} for the original observation.

\paragraph{Small intensity.}
At count zero the signed mass is $(1-x)/(1+y)>0$. At a positive
count the valuation-one contribution has negative sign. The
improvement over the preceding parity rule is therefore bounded by
twice the mass of valuations $e\ge2$. Similarly, zero is the most
likely valuation at count zero, and the possible improvement over
the choice one at positive counts is bounded by the mass of $e\ge2$.
Hence
\[
 0\le I_q(u)-A_q(u)\le2x^2,\qquad
 0\le J_q(u)-B_q(u)\le x^2.
\]
Uniformly for $u\ge0$,
\[
 \frac{I_q(u)}{(1-q^{-1-u})^2}=1+O(q^{-2}),\qquad
 \frac{J_q(u)}{1-q^{-1-u}}=1+O(q^{-2}).
\]
The corresponding regularized products $H_I,H_J$ are continuous
down to zero. Since $I_q(0)=(1-x)/(1+x)$ and $J_q(0)=1-x$,
\[
 H_I(0)=\prod_q(1-q^{-2})^{-1}=\zeta(2),\qquad H_J(0)=1.
\]
Euler's product and the simple pole of $\zeta$ at one give
\[
 \prod_qI_q(u)=\zeta(1+u)^{-2}H_I(u)\sim\zeta(2)u^2,\qquad
 \prod_qJ_q(u)=\zeta(1+u)^{-1}H_J(u)\sim u.
\]
These equivalents hold uniformly for $u\in[\tau/2,\tau]$ as
$\tau\downarrow0$. Integrating $s^{-2}$ and $s^{-1}$ over $[1,2]$
proves \eqref{wr:small-intensity}.

\paragraph{Monotonicity and large intensity.}
When $u\le v$, thinning a Poisson count of mean $ve\log q$
produces a count of mean $ue\log q$. Extra information cannot
decrease an optimal decision value; the local values and both
profiles are therefore nondecreasing. Rounding $K/(u\log q)$
estimates the valuation with error at most
$4/[u(q-1)\log q]$, by Chebyshev's inequality. A parity error costs
at most twice the reconstruction error, so
\[
 1-J(\tau)\le\frac{6S_0}{\tau},\qquad
 1-I(\tau)\le\frac{12S_0}{\tau}.
\]
This proves both limits at infinity and completes the theorem.

\subsection{Uniformity over deterministic budgets}
\label{subsec:wr-uniform}

Extend $I,J$ by $I(0)=J(0)=0$. Pointwise convergence, continuity
and monotonicity imply the absolute uniform limits
\begin{equation}\label{wr:uniform}
 \begin{split}
 \sup_{r\in\mathbb N_0}|\mathcal A_M^+(r)-I(r/L)|&\longrightarrow0,\\
 \sup_{r\in\mathbb N_0}|\mathcal R_M^+(r)-J(r/L)|&\longrightarrow0.
 \end{split}
\end{equation}
Indeed, longer transcripts contain the shorter ones, so the finite
optimal values are nondecreasing in $r$. On a compact interval
$r/L\in[a,b]\subset(0,\infty)$, bracket them by their values on a
finite grid and use uniform continuity of the profiles. For $r/L<a$,
bound above by the value near $aL$ and then take $a\downarrow0$.
For $r/L>b$, bound below by the value near $bL$ and then let
$b\to\infty$. All values lie in $[0,1]$.

The convergence in \eqref{wr:uniform} is absolute. It does not turn
\eqref{wr:small-intensity}, whose limit in $\tau$ follows the limit
in $M$, into a relative asymptotic for a moving $\tau_M\to0$.
Moreover, $I$ is an $L^1$ posterior advantage; it does not by itself
identify the optimal quadratic risk. Its product representation uses
$\lambda(dm)=\lambda(d)\lambda(m)$ and concerns this one-anchor
observation.

\section{One anchor without replacement: the termination profile}
\label{sec:wor}

Removing an observed occurrence changes the sampling weights after every
step. In this experiment the number of prime occurrences, rather than the
logarithmic size, determines the transition. The proof again separates
finitely many small valuations, and uses exponential clocks to show that
they are unlikely to have been observed well before termination.

\subsection{The observation and the optimal profiles}

Starting from $n\sim\mu_M$, remove one prime occurrence $p$ from the
current cofactor $m>1$, assigning each occurrence weight
$\log p/\log m$. The transcript $T_r$ records the first $r$ ordered
labels, with an absorbing symbol after exhaustion, and a final bit
indicating whether exhaustion has occurred by step $r$. Budgets
$r\in\mathbb N_0$ are deterministic. Neither $\Omega(n)$ nor a
nontrivial cofactor is revealed. Put
\[
 F_r=\{\Omega(n)\le r\},\qquad
 \mathcal R_M^-(r)=\sup_{\widehat n}\Prb\{\widehat n(T_r)=n\},
 \qquad q_{M,r}=\E[\lambda(n)\mid T_r].
\]
The decoder may abstain, and may use independent randomization;
neither option changes the optimal probability of a correct answer.
Let $V=\log\log M$, and let $\Phi$ be the standard normal distribution
function.

\begin{theorem}[Uniform exact reconstruction]\label{thm:wor-exact}
As $M\to\infty$,
\begin{equation}\label{eq:W-optimal-exact}
 \sup_{r\ge0}
 \left|\mathcal R_M^-(r)-\Prb_{\mu_M}(\Omega(n)\le r)\right|
 \longrightarrow0.
\end{equation}
Consequently,
\begin{equation}\label{eq:W-gaussian-exact}
 \sup_{r\ge0}\left|
 \mathcal R_M^-(r)-\Phi\left(\frac{r-V}{\sqrt V}\right)
 \right|\longrightarrow0.
\end{equation}
\end{theorem}

\begin{theorem}[The Liouville posterior]\label{thm:wor-sign}
Uniformly over deterministic budgets,
\begin{equation}\label{eq:W-lambda-posterior}
 \sup_{r\ge0}\E\left|q_{M,r}-\lambda(n)\mathbf1_{F_r}\right|
 \longrightarrow0.
\end{equation}
In particular, uniformly in $r$,
\[
 \|q_{M,r}\|_1=\Prb(F_r)+o(1),\qquad
 \E q_{M,r}^2=\Prb(F_r)+o(1).
\]
If $r=V+t\sqrt V+o(\sqrt V)$ for fixed $t$, the optimal
reconstruction probability tends to $\Phi(t)$, while the optimal
sign-prediction probability tends to $(1+\Phi(t))/2$.
The minimal absolute and quadratic prediction risks for $\lambda(n)$
both tend to $1-\Phi(t)$.
\end{theorem}

Theorem~\ref{thm:wor-exact} is an upper bound for every decoder,
including those that try to infer the unobserved factors before
termination. It is attained asymptotically by the rule that multiplies
the observed labels when the final bit certifies exhaustion.

\subsection{Small prime factors remain hidden before termination}

Fix the set $S$ from Section~\ref{sec:common}, and use the quantities
$c_S,a_{M,S},\beta_{M,S},h_S,b_S$ defined there. Let $K_r(u)$ be the
law of the without-replacement transcript, including its final bit,
when the initial integer is $u\ge1$.

Attach independent exponential clocks of rate $\log p$ to all prime
occurrences of $u$. Listing them in increasing order realizes the
required sampling law: after each removal the total rate of the
remaining clocks is the logarithm of the current cofactor. This is
the usual exponential-clock representation of size-biased sampling
\cite[\S1.3]{Arratia}.

Let $Z_\tau(m)$ count the clocks belonging to $m$ that have not rung
by time $\tau$. Keep those clocks and add the clocks of $d$ to couple
$K_r(m)$ and $K_r(dm)$. The added total rate is $\log d$. On
\[
 \{\Omega(m)>r+K\}\cap\{Z_{1/K}(m)\le K\}
\]
and in the absence of an added arrival before $1/K$, the first $r$
labels coincide and neither transcript has terminated. Therefore,
for every $K\ge1$,
\[
 \mathbf1_{\{\Omega(m)>r+K\}}
 \TV(K_r(dm),K_r(m))
 \le \frac{\E[Z_{1/K}(m)\mid m]}K+\frac{\log d}K.
\]
This remains a valid upper bound when its right side exceeds one.
The harmonic divisibility estimate gives
\[
 \E_{\rho_{M,S}}v_p(m)\le\frac{2}{a_{M,S}(p-1)}.
\]
Hence
\[
 \E_{\rho_{M,S}}Z_{1/K}(m)
 \le\frac2{a_{M,S}}\sum_p\frac{p^{-1/K}}{p-1}
 \le\frac{2}{a_{M,S}}\{\log(K+1)+1\}.
\]
For the last inequality, use
$\sum_pp^{-1-\tau}\le\log\zeta(1+\tau)\le\log(1+1/\tau)$ and
$\sum_p1/[p(p-1)]\le1$. Averaging over $d\sim\pi_S$ yields,
uniformly in $r$,
\begin{equation}\label{eq:W-deep-kernel}
 \E_{\pi_S\otimes\rho_{M,S}}
 \left[\mathbf1_{\{\Omega(m)>r+K\}}
 \TV(K_r(dm),K_r(m))\right]\le C_{M,S,K},
\end{equation}
where
\[
 C_{M,S,K}=
 \frac{2\{\log(K+1)+1\}/a_{M,S}+b_S}{K}.
\]
The variables $(d,m)$ are only a device for comparing experiments;
they are not included in the actual observation.

\subsection{Moving the nonterminated event}

Define the uniform Erdős--Kac discrepancy
\[
 \Delta_M=\sup_{x\in\mathbb R}
 \left|\Prb_{\mu_M}\left(
 \frac{\Omega(n)-V}{\sqrt V}\le x\right)-\Phi(x)\right|.
\]
We verify below that $\Delta_M\to0$. An interval of length $2K$ then
satisfies
\[
 \sup_r\rho_{M,S}\{r-K<\Omega(m)\le r+K\}
 \le\frac{2\Delta_M+2K/\sqrt{2\pi V}}{a_{M,S}}.
\]
Under the product law set
$G_r=\{\Omega(dm)>r\}$ and $H_r=\{\Omega(m)>r+K\}$.
Since $H_r\subseteq G_r$ and
\[
 G_r\setminus H_r
 \subseteq\{\Omega(d)>K\}\cup
 \{r-K<\Omega(m)\le r+K\},
\]
Markov's inequality gives
\begin{equation}\label{eq:W-mask-error}
 \Prb_{\pi_S\otimes\rho_{M,S}}(G_r\setminus H_r)
 \le B_{M,S,K}:=
 \frac{h_S}{K}+
 \frac{2\Delta_M+2K/\sqrt{2\pi V}}{a_{M,S}}.
\end{equation}
This estimate is uniform in $r$.

\subsection{Proof of the reconstruction theorem}

Fix a decoder $\widehat n$. Its success on $F_r$ is at most
$\Prb(F_r)$. For its success on $F_r^c$, first use
Lemma~\ref{lem:small-part}, then replace $G_r$ by $H_r$ using
\eqref{eq:W-mask-error}, and finally use the kernel comparison
\eqref{eq:W-deep-kernel}. Each test is an indicator, so each
total-variation cost is paid once:
\begin{align*}
 \Prb\{\widehat n(T_r)=n,F_r^c\}
 &\le\beta_{M,S}+B_{M,S,K}+C_{M,S,K}\\
 &\quad+
 \E_{\pi_S\otimes\rho_{M,S}K_r(m)}
 \left[\mathbf1_{H_r}\mathbf1_{\{\widehat n(T_r)=dm\}}\right].
\end{align*}
In the last experiment $d$ is independent of $(m,T_r)$ and of the
decoder's independent randomization. For fixed values of those
variables, success selects at most one $d$, with mass at most $c_S$.
Since multiplying the labels reconstructs $n$ on the observable
event $F_r$, we have for every $r$
\begin{equation}\label{eq:W-finite-exact}
 0\le\mathcal R_M^-(r)-\Prb(F_r)
 \le c_S+\beta_{M,S}+B_{M,S,K}+C_{M,S,K}.
\end{equation}
Take $K=\max(1,\lfloor V^{1/4}\rfloor)$. For fixed $S$,
$a_{M,S}\to c_S>0$ and all the displayed error terms tend to zero.
It follows that
\[
 \limsup_{M\to\infty}\sup_{r\ge0}
 \{\mathcal R_M^-(r)-\Prb(F_r)\}\le c_S.
\]
Now let $S=\{p:p\le y\}$ and then $y\to\infty$. Since $c_S\to0$,
this proves \eqref{eq:W-optimal-exact}. The proof uses the order
$M\to\infty$ followed by $S$ increasing through the primes.

\subsection{Proof of the signed posterior theorem}

For any test $|\varphi|\le1$ of the transcript, the same transport
applied to signed functions gives
\begin{align*}
 \left|\E[\lambda(n)\mathbf1_{F_r^c}\varphi(T_r)]\right|
 &\le2\beta_{M,S}+B_{M,S,K}+2C_{M,S,K}\\
 &\quad+\left|
 \E_{\pi_S\otimes\rho_{M,S}K_r(m)}
 [\lambda(d)\lambda(m)\mathbf1_{H_r}\varphi(T_r)]
 \right|.
\end{align*}
The last term factors through the average of $\lambda(d)$ and is
at most $\ell_S=\prod_{p\in S}(p-1)/(p+1)$. Thus
\begin{equation}\label{eq:W-finite-signed}
 \left|\E[\lambda(n)\mathbf1_{F_r^c}\varphi(T_r)]\right|
 \le\ell_S+2\beta_{M,S}+B_{M,S,K}+2C_{M,S,K}.
\end{equation}
With the same order of limits this tends to zero, uniformly in
$r,\varphi$. Since $F_r$ is observable and
$q_{M,r}=\lambda(n)$ on $F_r$, conditional duality identifies the
supremum over $\varphi$ with $\E[\mathbf1_{F_r^c}|q_{M,r}|]$.
This proves \eqref{eq:W-lambda-posterior}. The second-moment
conclusion follows from $|q_{M,r}|\le1$. For a sign target, the
minimal absolute and quadratic risks are respectively
$1-\E|q_{M,r}|$ and $1-\E q_{M,r}^2$, giving the asserted limits.

\subsection{Erdős--Kac on the harmonic window}

The classical theorem \cite{EK} first applies to $\omega(n)$ under
uniform sampling from $[1,x]$. In that experiment,
\[
 \E(\Omega(n)-\omega(n))
 \le\sum_p\frac1{p(p-1)}<\infty,
\]
so Markov's inequality replaces $\omega$ by $\Omega$ on the scale
$\sqrt{\log\log x}$. Continuity of the limiting normal distribution
then gives uniform convergence of the distribution functions.
For $x\in[M,M^2]$, the centering $\log\log x$ differs from $V$ by
at most $\log2+o(1)$, and the standard deviations are uniformly
equivalent. The discrepancy therefore tends to zero simultaneously
for all such $x$ and all thresholds.

Apply partial summation to
$A_r(x)=\sum_{n\le x}\mathbf1_{\{\Omega(n)\le r\}}$.
The boundary terms in the normalized harmonic sum are $O(1/T_M)$,
and the integral has weight $dt/(tT_M)$ on $[M,M^2]$ and total mass
$1+o(1)$. The preceding uniform convergence implies
$\Delta_M\to0$, uniformly in the integer threshold $r$.
This also proves \eqref{eq:W-gaussian-exact}.

\subsection{Removing the final bit and translating the anchor}

Without the final bit, $\{\Omega(n)<r\}$ remains observable through
the absorbing symbol or the transcript length. Multiplying the
labels on this event gives success at least $\Prb(\Omega(n)<r)$,
and the optimum is bounded above by the optimum with the bit.
Moreover,
\[
 \sup_r\Prb(\Omega(n)=r)\le2\Delta_M+\frac1{\sqrt{2\pi V}}\longrightarrow0.
\]
Thus the same reconstruction profile holds without the bit.
For the posterior $\widetilde q$ without the bit, the tower
property and convexity give
\[
 \E|\widetilde q-\lambda(n)\mathbf1_{F_r}|
 \le\E[\mathbf1_{F_r^c}|q_{M,r}|]
       +2\Prb(\Omega(n)=r).
\]
The stronger signed conclusion \eqref{eq:W-lambda-posterior}
therefore also survives.

The law of $n+1$ for $n\sim\mu_M$ has total variation exactly
$1/(MT_M)$ from $\mu_M$ on the integer being observed. This follows
by telescoping the differences between $1/(u-1)$ and $1/u$ on the
common support and including the two endpoints. Appending a common
sampling kernel does not increase this distance. The reconstruction
and signed profiles consequently transfer to the anchor $n+1$,
uniformly in $r$.

The vanishing posterior on the nonterminated event is a statement
about its unnormalized mass. At a fixed Gaussian threshold that
event has limiting mass $1-\Phi(t)>0$, so one may condition on it.
The proof does not assert uniformity after division by a vanishing
event probability, nor does it cover stopping rules that reveal
hidden occurrence counts or nontrivial cofactors.

\section{Two anchors: reconstruction and dependence}
\label{sec:two}

We now observe $u_0=n$ and $u_1=an+1$, where $a\in\{1,3\}$ is fixed
and $n\sim\mu_M$. Anchor $i$ supplies $r_i$ labels according to either
sampling protocol. Within an anchor sampled with replacement, the
draws are conditionally independent. The two chains may be coupled
arbitrarily, provided that each has its prescribed conditional
marginal law.

Without replacement, let $D_i$ be the product of all removed
occurrences; with replacement, let $D_i$ be the product of the
distinct labels seen. In either case $D_i\mid u_i$. Set
\[
 m_i=u_i/D_i,\qquad R=\log m_0+\log m_1,\qquad
 s_M=\frac1{r_0+1}+\frac1{r_1+1}.
\]
Only $D_0,D_1$ are observed. The cofactors $m_i$ enter the proof.

\subsection{A logarithmic remainder estimate}

\begin{lemma}[Unobserved logarithmic mass]\label{lem:two-remainder}
For $u=n,n+1$ or $3n+1$, either sampling protocol satisfies
\begin{equation}\label{eq:two-rest}
 \E\log\frac u{D_r}\le\frac{120L}{r+1}+42
 \qquad(M\ge3,\ r\ge0).
\end{equation}
In particular, $\E R\le120Ls_M+84$.
\end{lemma}

\begin{proof}
For all three forms, $u<M^3$ and $\Prb(d\mid u)\le7/d$.
The bound $2/d$ already holds for $u=n$. For $u=n+1=dk$,
$1/(dk-1)\le4/(3dk)$; for $u=3n+1=dk$,
$1/(dk-1)\le10/(9dk)$. Dropping the congruence restrictions and
summing over intervals of multiplicative length at most $M$
gives respectively
$(4/3d)(1+1/L)$ and $(10/3d)(1+1/L)$, both at most $7/d$.
Therefore $\E v_p(u)\le7/(p-1)$.

At a fixed $u$, mark the prime occurrences $(p,j)$ and draw these
objects independently with weights $\log p/\log u$. The order of
first appearance of distinct objects has the without-replacement
law. Every occurrence seen during the first $r$ independent draws
has therefore been removed within the first $r$ removals. It follows that
\[
 \E\left[\left.\log\frac u{D_r}\right|u\right]
 \le\sum_pv_p(u)\log p
       \left(1-\frac{\log p}{\log u}\right)^r.
\]
For $r\ge1$ the last power is at most $p^{-r/(3L)}$.
The elementary Chebyshev estimate
$\vartheta(x)\le C_\vartheta x$, with $C_\vartheta=4\log2$,
and partial summation imply
\[
 \sum_p\frac{\log p}{p^{1+\alpha}}
 \le C_\vartheta(1+1/\alpha),\qquad
 \sum_p\frac{\log p}{p(p-1)}<3.
\]
The first estimate follows from
$\prod_{m<p\le2m}p\mid\binom{2m}{m}\le2^{2m}$ and dyadic summation;
the second follows by comparison with $2\sum_{k\ge2}(\log k)/k^2$.
Thus
\[
 \E\log(u/D_r)
 \le7\{C_\vartheta(1+3L/r)+3\}
 \le\frac{120L}{r+1}+42.
\]
Here $1/r\le2/(r+1)$, $168\log2<120$, and
$28\log2+21<42$. The case $r=0$ follows from $\log u\le3L$.

With replacement,
\[
 \log(u/D_r)=\sum_p(v_p(u)-1)_+\log p
       +\sum_{p\mid u}(\log p)\mathbf1_{\{p\text{ is not seen}\}}.
\]
The first term has expectation at most $21$; conditional
independence bounds the probability in the second by $p^{-r/(3L)}$.
The same constants follow. Finally, the two remainder expectations
add without any assumption on the coupling between anchors.
\end{proof}

\subsection{Reconstruction with no false answer}

Because $(D_0,D_1)=(a,D_1)=1$, the observations specify one residue
class modulo $Q=D_0D_1$:
\[
 n\equiv0\pmod{D_0},\qquad an\equiv-1\pmod{D_1}.
\]
If $D_1=1$, the second congruence imposes no condition.
Let $\mathcal D_M$ return the unique representative in $I_M$ when
there is one, and otherwise abstain. The true origin is always a
candidate, so any returned value is correct. The sufficient
condition $Q\ge M^2$ makes the candidate unique.

\begin{theorem}[Certified reconstruction from two anchors]
\label{thm:two-reconstruction}
For either protocol at each anchor and every admissible coupling,
\begin{equation}\label{eq:two-decoder}
 e_M:=\Prb(\mathcal D_M=\bot)
 \le\min\left\{1,\ 2\sqrt{60s_M+42/L}+\frac1{ML}\right\}.
\end{equation}
In particular, $r_0,r_1\to\infty$ is sufficient for reconstruction
with probability tending to one.
\end{theorem}

\begin{proof}
The identity $Q=n(an+1)e^{-R}\ge n^2e^{-R}$ gives uniqueness when
$n\ge M^{1+\delta}$ and $R\le2\delta L$, where $0<\delta\le1$.
The lower part of the harmonic window has mass at most
$\delta+1/(ML)$. Markov's inequality and
Lemma~\ref{lem:two-remainder} give
\[
 e_M\le\delta+\frac1{ML}+\frac{60s_M+42/L}{\delta}.
\]
Optimize in $\delta$ when $60s_M+42/L\le1$, and otherwise use
the trivial bound one.
\end{proof}

The budgets may diverge arbitrarily slowly. On the observable success
event, every deterministic sign $W_M(n)\in\{-1,1\}$ is known, so
\begin{equation}\label{eq:two-sign}
 \|\E[W_M(n)\mid\mathcal O]\|_1\ge1-e_M,
\end{equation}
where $\mathcal O$ denotes the joint observation.
For $a=1$, take $r_0=r_1=r_M\to\infty$ with
$r_M=o(\log\log M)$ without replacement, or $r_M=o(\log M)$ with
replacement. Each separate transcript has vanishing optimal
reconstruction probability, by the one-anchor results and the
translation comparison above. Their joint observation reconstructs
the origin with probability tending to one.

The same mechanism applies to two fixed affine forms
$u_i=a_in+b_i$, with $a_i\ge1$ and
$\Delta=a_0b_1-a_1b_0\ne0$. The reduced moduli
$q_i=D_i/(a_i,D_i)$ determine a compatible class whose modulus is
at least $D_0D_1/(a_0a_1|\Delta|)$, since $(D_0,D_1)\mid\Delta$.
For large $M$, $u_i\ge a_in/2$. With
$R=\log(u_0/D_0)+\log(u_1/D_1)$, the abstention probability is
therefore at most
\[
 \delta+\frac1{ML}+
 \frac{\E R+\log(4|\Delta|)}{2\delta L}.
\]
Thus $\E R=o(L)$ suffices in this setting as well.

\subsection{Separation from the product of the marginals}

Let $P_M=\mathcal L(D_0,D_1)$ and
$Q_M=\mathcal L(D_0)\otimes\mathcal L(D_1)$. For $H>1$, let
$A_H$ be the observable event that there exist
$n\in I_M$ and integers $1\le k_0,k_1\le H$ such that
\[
 D_0k_0=n,\qquad D_1k_1=an+1.
\]
The true origin witnesses this event whenever $R\le\log H$, hence
\[
 P_M(A_H)\ge1-\frac{120Ls_M+84}{\log H}.
\]
On the other hand, $\Prb(D_i=d)\le\Prb(d\mid u_i)\le7/d$.
A union bound over candidate origins and cofactors gives
\begin{align*}
 Q_M(A_H)
 &\le49\sum_{n=M}^{M^2-1}\frac1{n(an+1)}
                 \left(\sum_{k\le H}k\right)^2\\
 &\le49H^4\sum_{n=M}^{\infty}\frac1{n(n+1)}
 =\frac{49H^4}{M}.
\end{align*}
Taking $H=M^{1/8}$ yields
\begin{equation}\label{eq:two-tv}
 \TV(P_M,Q_M)\ge1-960s_M-\frac{672}{L}-\frac{49}{\sqrt M}.
\end{equation}
Thus the distance tends to one when both budgets diverge.
By projection the same conclusion holds for the full transcripts.
The comparison is with the product of the unconditional marginals;
conditional independence given $n$ does not remove the dependence
created by the common origin.

\subsection{Mutual information of two revealed divisors}

All entropies in this paper use natural logarithms. For every
admissible coupling,
\begin{equation}\label{eq:two-information}
 \frac{I(D_0;D_1)}{\log M}\longrightarrow\frac32
 \qquad(r_0,r_1\to\infty).
\end{equation}
Indeed, sum--integral comparison gives
\[
 H(n)=\E\log n+\log T_M
     =\frac32L+\log L+O(M^{-1}).
\]
At fixed $D_i$, the cofactor $m_i$ and $n$ determine one another.
Gibbs' inequality with the probability $q(m)=1/[\zeta(2)m^2]$
therefore implies
\[
 H(n\mid D_i)=H(m_i\mid D_i)
 \le2\E\log m_i+\log\zeta(2).
\]
The three-variable information identity gives
\[
 I(D_0;D_1)\ge H(n)-H(n\mid D_0)-H(n\mid D_1)
 \ge H(n)-2\E R-2\log\zeta(2).
\]
For the reverse bound, $D_0$ belongs to the set of divisors of $n$.
The chain rule and Jensen's inequality yield
\[
 I(D_0;D_1)\le H(n)+H(D_0\mid n)
 \le H(n)+\log\E\tau(n)
 \le H(n)+\log(4L+2),
\]
using $\E\tau(n)\le2\sum_{d\le M^2}1/d\le4L+2$.
Since $\E R=o(L)$, the two bounds prove
\eqref{eq:two-information}. The upper bound uses the divisor support;
it is not an upper bound for arbitrarily long transcripts with
additional shared randomness.

\section{One growing observation and one auxiliary prime}
\label{sec:asym}

The preceding certified decoder uses two growing budgets. A decoder
allowed to make an error needs only one. Give an anchor $u_j$
$r$ observations, and let the other anchor reveal only its first
prime label $P$. Let $D\mid u_j$ be the product of removed occurrences
without replacement, or of distinct observed labels with replacement.
Put $m=u_j/D$. The first-label law is the same in both protocols:
\[
 \Prb(P=p\mid n)=\frac{v_p(u_{1-j})\log p}{\log u_{1-j}}.
\]
The coupling between the two observations may be arbitrary with the
prescribed conditional marginals. The cofactor $m$ is not revealed.

\subsection{A small cofactor and a large auxiliary label}

Lemma~\ref{lem:two-remainder} gives, in both orientations,
\begin{equation}\label{asym:remainder}
 \E\log m\le B_{M,r}:=\frac{120L}{r+1}+42.
\end{equation}

\begin{lemma}[The size of the auxiliary label]\label{lem:asym-small-prime}
For every $t>0$ and every prime $p$,
\begin{align}
 \Prb(P\le e^t)&\le\min\left\{1,\frac{20t+42}{L}\right\},
 \label{asym:small-prime}\\
 \Prb(P=p)&\le\frac{7\log p}{L(p-1)}
                 \le\frac{14\log p}{Lp}.
 \label{asym:pointmass}
\end{align}
\end{lemma}

\begin{proof}
The point-mass bound follows from $\log u_i\ge L$ and
$\E v_p(u_i)\le7/(p-1)$. For $H\ge2$, Chebyshev's bound and
partial summation give
\[
 \sum_{p\le H}\frac{\log p}{p-1}
 =\sum_{p\le H}\frac{\log p}{p}
   +\sum_{p\le H}\frac{\log p}{p(p-1)}
 \le C_\vartheta(1+\log H)+3.
\]
It follows that
\[
 \Prb(P\le H)\le
 \frac{7C_\vartheta\log H+7(C_\vartheta+3)}L
 \le\frac{20\log H+42}L.
\]
For $1<H<2$, the probability is zero. Combine this with the
trivial upper bound one.
\end{proof}

\subsection{The least compatible cofactor}

Suppose first that $D\mid n$ and $P\mid an+1$. Since $(aD,P)=1$,
there is a unique $h\in\{1,\ldots,P-1\}$ such that
\begin{equation}\label{asym:decoder-zero}
 aDh\equiv-1\pmod P.
\end{equation}
Return $\widehat n=Dh$ if it belongs to $I_M$, and otherwise
abstain. In the reverse orientation, $D\mid an+1$, $P\mid n$, and
$(D,P)=1$. Use the unique $h\in\{1,\ldots,P-1\}$ satisfying
\begin{equation}\label{asym:decoder-one}
 Dh\equiv1\pmod P,
\end{equation}
and return $\widehat n=(Dh-1)/a$ when this is an integer in $I_M$.
Under the true law the inverses exist. In either orientation, the
actual cofactor $m$ satisfies the congruence, so $m<P$ implies $m=h$
and exact reconstruction.

\begin{theorem}[Asymmetric reconstruction]\label{thm:asym-reconstruction}
For both protocols, either orientation and every admissible coupling,
the preceding decoder satisfies, for all $t>0$,
\begin{equation}\label{asym:error-t}
 \Prb(\widehat n\ne n)\le\frac{B_{M,r}}t+\frac{20t+42}{L}.
\end{equation}
In particular,
\begin{equation}\label{asym:error-optimized}
 \Prb(\widehat n\ne n)
 \le\min\left\{1,\
 2\sqrt{\frac{2400}{r+1}+\frac{840}{L}}+\frac{42}{L}\right\}.
\end{equation}
Thus $r=r_M\to\infty$ and a single label at the other anchor
suffice for reconstruction with probability tending to one.
\end{theorem}

\begin{proof}
On $\{m\le e^t<P\}$ the decoder is correct. A union bound,
Markov's inequality and Lemma~\ref{lem:asym-small-prime} give
\[
 \Prb(\widehat n\ne n)
 \le\Prb(\log m>t)+\Prb(P\le e^t)
 \le B_{M,r}/t+(20t+42)/L.
\]
No independence of $m$ and $P$ is used. Choose
$t=\sqrt{B_{M,r}L/20}$ to obtain
\eqref{asym:error-optimized}.
\end{proof}

This decoder does not certify its own success. For example, take
$a=1$, $M=8$ and $n=50$. Two removals with labels $(2,5)$ give
$D=10$, with a nontermination bit, while the anchor $51$ can reveal
$P=3$. The congruence gives $h=2$ and returns $20\in[8,64)$.
The origin $20$ admits the same nonterminated transcript $(2,5)$
and the auxiliary prime $3$ at $21$. The theorem controls the
average error; it does not provide a zero-error certificate.

\begin{corollary}[Positive unbalanced budgets]\label{cor:asym-budget}
Suppose both budgets are positive for all sufficiently large \(M\).
If \(\max(r_0(M),r_1(M))\to\infty\), the joint observation reconstructs
\(n\) in probability for every admissible coupling.
\end{corollary}

Use the larger-budget anchor and the first label of the other.
The constants are common to both orientations, so the choice of
orientation may vary with $M$. For any deterministic sign $W_M(n)$,
assign an arbitrary answer on abstention. Then
\begin{equation}\label{asym:sign}
 \|\E[W_M(n)\mid D,P]\|_1
 \ge1-2\Prb(\widehat n\ne n)\longrightarrow1.
\end{equation}
The factor two accounts for possibly incorrect returned values.
Section~\ref{sec:bounded-budgets} will prove necessity of the
diverging-maximum condition under conditional independence.

\subsection{Dependence persists with one auxiliary label}

Let $P_M=\mathcal L(D,P)$ and
$Q_M=\mathcal L(D)\otimes\mathcal L(P)$. For $H>1$ and $K>H$,
let $C_{H,K}$ be the event that $P>K$ and there exists an integer
$1\le h\le H$ for which
\[
 N(D,h)=
 \begin{cases}
 Dh,&j=0,\\
 (Dh-1)/a,&j=1
 \end{cases}
\]
is an integer in $I_M$ and $P$ divides its other anchor.

\begin{proposition}[Asymmetric separation]\label{prop:asym-tv}
For every $t>0$,
\begin{equation}\label{asym:tv}
 \TV(P_M,Q_M)\ge
 1-\frac{B_{M,r}}t-\frac{40t+42}L-42e^{-t}.
\end{equation}
In particular, this distance tends to one if $r_M\to\infty$.
\end{proposition}

\begin{proof}
Under the true law, the actual cofactor witnesses $C_{H,K}$ when
$m\le H$ and $P>K$. Thus
\[
 P_M(C_{H,K})\ge
 1-\frac{B_{M,r}}{\log H}-\frac{20\log K+42}L.
\]
Under $Q_M$, condition on $D$. For each admissible $h$, the other
anchor $v$ of the candidate is less than $M^3$. By
\eqref{asym:pointmass},
\[
 \sum_{\substack{p\mid v\\p>K}}\Prb(P=p)
 \le\frac{14}{LK}\sum_{p\mid v}\log p
 \le\frac{14\log v}{LK}\le\frac{42}K.
\]
A union bound over at most $H$ candidates gives
$Q_M(C_{H,K})\le42H/K$. Set $H=e^t$ and $K=e^{2t}$.
For the limit, choose $t=\sqrt{B_{M,r}L/40}$.
Since $B_{M,r}\ge42$, this tends to infinity, whereas
$t/L$ and $B_{M,r}/t$ tend to zero if $r_M\to\infty$.
\end{proof}

The same separation holds for full transcripts by projection.
For $a=1$, the regime $r_M\to\infty$ with
$r_M=o(\log\log M)$ without replacement, or $r_M=o(\log M)$ with
replacement, is especially instructive. Both individual observations
have vanishing optimal reconstruction probability, while their
union succeeds. Reconstruction permits evaluation of a prescribed
sign at the recovered origin; it does not calculate that sign's
arithmetic mean.

\section{Information carried by one auxiliary prime}
\label{sec:entropy-asym}

The mutual information of the asymmetric experiment has a different
leading coefficient from that of two growing divisor observations.
It can be computed from a single additive moment, without a joint
limit law for the factorizations of the two anchors.

\begin{theorem}[Asymmetric mutual information]\label{thm:asym-information}
For both orientations, either protocol at the growing anchor and
every admissible coupling,
\begin{equation}\label{ent:mutual}
 \frac{I(D;P)}{\log M}\longrightarrow\frac34
 \qquad(r_M\to\infty).
\end{equation}
The marginal law of the auxiliary prime satisfies
\begin{equation}\label{ent:marginal}
 \E\log P=\frac34L+O(1),\qquad
 H(P)=\frac34L+O(\log L),
\end{equation}
with constants common to the anchors $n,n+1,3n+1$.
\end{theorem}

\subsection{An additive moment}

The elementary form of Mertens' theorem is
\begin{equation}\label{ent:mertens}
 \sum_{p\le x}\frac{\log p}{p}=\log x+O(1).
\end{equation}
For completeness, combine
$\log(N!)=\sum_{d\le N}\Lambda(d)\lfloor N/d\rfloor$,
$\sum_{d\le N}\Lambda(d)=O(N)$ and
$\log(N!)=N\log N+O(N)$ to obtain
$\sum_{d\le N}\Lambda(d)/d=\log N+O(1)$.
Prime powers of exponent at least two contribute a bounded amount.
This proves \eqref{ent:mertens}; see also \cite[Remark 1]{TaoMertens}.
Partial summation gives
\begin{equation}\label{ent:mertens-square}
 \sum_{p\le x}\frac{(\log p)^2}{p}
 =\frac12(\log x)^2+O(\log x).
\end{equation}
Define $F(u)=\sum_pv_p(u)(\log p)^2$. For
$(a,b)\in\{(1,0),(1,1),(3,1)\}$,
\begin{equation}\label{ent:additive-sum}
 A_{a,b}(x):=\sum_{n\le x}F(an+b)
 =\frac12x(\log x)^2+O_a(x\log x).
\end{equation}
Indeed, if $p\nmid a$, the congruence $an+b\equiv0\pmod{p^k}$
has one residue class, so its count is $x/p^k+O(1)$.
Primes dividing $a$ do not occur. With $Y=a\lfloor x\rfloor+b\ll_a x$,
\[
 A_{a,b}(x)
 =x\sum_{\substack{p^k\le Y\\p\nmid a}}\frac{(\log p)^2}{p^k}
   +O\left(\sum_{p^k\le Y}(\log p)^2\right).
\]
The $k=1$ main term is given by \eqref{ent:mertens-square};
the higher-power main term is $O(x)$.
The $k=1$ error is at most $(\log Y)\vartheta(Y)=O_a(x\log x)$,
and the higher-power error is
$O_a(\sqrt x(\log x)^3)=O_a(x\log x)$.
Excluding the finitely many primes dividing $a$ and replacing
$\log Y$ by $\log x+O_a(1)$ preserves the stated error.

\subsection{Harmonic averaging of the prime size}

Conditionally on the origin,
\[
 \E[\log P\mid n]=\frac{F(an+b)}{\log(an+b)}.
\]
Since $\log(an+b)=\log n+O_a(1)$ and
$F(an+b)\le(\log(an+b))^2$, replacing the denominator by
$\log n$ costs $O_a(1)$ in the harmonic expectation.
Apply partial summation to \eqref{ent:additive-sum}, with
$w(t)=1/(t\log t)$, on $[M,M^2]$.
The error contributes $O_a(L)$, because its boundary terms are
$O_a(1)$ and
$\int_M^{M^2}t\log t\,|w'(t)|\,dt=O(L)$.
The derivative of $\tfrac12t(\log t)^2$ is
$\tfrac12(\log t)^2+\log t$, giving
\[
 \sum_{M\le n<M^2}\frac{F(an+b)}{n\log n}
 =\int_M^{M^2}\left(\frac{\log t}{2t}+\frac1t\right)\,dt+O_a(L)
 =\frac34L^2+O_a(L).
\]
Division by $T_M=L+O(M^{-1})$ proves the first part of
\eqref{ent:marginal}.

\subsection{From label size to entropy}

Write $q_M(p)=\Prb(P=p)$. Since $p<M^3$,
\eqref{asym:pointmass} implies $q_M(p)\le42/p$, hence
\begin{equation}\label{ent:lower}
 H(P)\ge\E\log P-\log42.
\end{equation}
For the reverse bound, apply Gibbs' inequality to the probability
$\nu_M(p)=1/(Z_Mp)$ on primes $p<M^3$, where
$Z_M=\sum_{p<M^3}1/p\le1+3L$. Then
\begin{equation}\label{ent:upper}
 H(P)\le\E\log P+\log Z_M
       \le\E\log P+\log(1+3L).
\end{equation}
This proves the entropy statement in \eqref{ent:marginal}.

At a fixed $D$, the cofactor $m$ and origin $n$ determine one another.
Gibbs' inequality with $k\mapsto1/[\zeta(2)k^2]$ gives
$H(n\mid D)\le2B_{M,r}+\log\zeta(2)$.
Given $n$, the auxiliary prime belongs to at most
$3L/\log2$ possible labels. The entropy chain rule yields
\begin{equation}\label{ent:conditional}
 \begin{split}
 0\le H(P)-I(D;P)=H(P\mid D)
 &\le H(n\mid D)+H(P\mid n,D)\\
 &\le2B_{M,r}+\log\zeta(2)+\log(3L/\log2).
 \end{split}
\end{equation}
The right side is $o(L)$ when $r_M\to\infty$,
proving \eqref{ent:mutual} for every admissible coupling.
The coefficients $3/4$ here and $3/2$ in
\eqref{eq:two-information} refer to different observed variables.

\section{Exact two-anchor profiles with fixed replacement budgets}
\label{sec:replace-fixed}\label{sec:one-one}

Fix positive integers $r_0,r_1$, and put $R=r_0+r_1$.
At $u_0=n,u_1=an+1$, $a\in\{1,3\}$, observe $r_i$ draws
with replacement. All draws, including those at different anchors,
are independent conditionally on $n$:
\[
 \Prb(P_{i,j}=p\mid n)=\frac{v_p(u_i)\log p}{\log u_i}.
\]
Let $D_i$ be the product of the distinct labels at anchor $i$ and
$D=D_0D_1$. Write $\mathcal R_M^{+,+}(r_0,r_1)$ for the optimal
reconstruction probability from the two ordered transcripts.

\begin{theorem}[The reciprocal-binomial deficit]\label{thm:replace-profile}
For fixed $r_0,r_1\ge1$,
\begin{equation}\label{replace:optimal}
 \mathcal R_M^{+,+}(r_0,r_1)
 =1-\frac{r_0!\,r_1!}{(r_0+r_1)!}+O_{a,r_0,r_1}(1/\log M).
\end{equation}
More precisely,
\begin{equation}\label{replace:lowmass}
 \Prb(D\le n)=\binom{r_0+r_1}{r_0}^{-1}
                         +O_{a,r_0,r_1}(1/L),
\end{equation}
and uniformly over all decoders,
\begin{equation}\label{replace:lowsuccess}
 \Prb\{\widehat n=n,\ D\le n\}=O_{a,r_0,r_1}(1/L).
\end{equation}
The decoder that returns the least positive representative of
\begin{equation}\label{replace:crt}
 z\equiv0\pmod{D_0},\qquad az\equiv-1\pmod{D_1},
\end{equation}
abstaining if it lies outside $I_M$, succeeds exactly on $D>n$.
It attains \eqref{replace:optimal}.
\end{theorem}

One prime per anchor gives success $1/2+O_a(1/L)$.
Budgets $(1,k)$ give $k/(k+1)+O_{a,k}(1/L)$, while $(2,2)$ and
$(3,3)$ give respectively $5/6+O_a(1/L)$ and $19/20+O_a(1/L)$.
These errors are not asserted uniformly for growing budgets.

\subsection{A positive approximation to the likelihood}

For $u=n,n+1,3n+1$, put
$\Delta(u)=\log(u/\operatorname{rad}(u))$. Since
$\Prb(d\mid u)\le7/d$,
\begin{equation}\label{replace:radicaldefect}
 \E\Delta(u)\le
 7\sum_p\sum_{k\ge2}\frac{\log p}{p^k}
 =7\sum_p\frac{\log p}{p(p-1)}=O(1).
\end{equation}
Replace each factor $v_p(u_i)$ in the likelihood by
$\mathbf1_{p\mid u_i}$. This gives a positive submeasure whose
conditional mass at $n$ is
\[
 \left(\frac{\log\operatorname{rad}(n)}{\log n}\right)^{r_0}
 \left(\frac{\log\operatorname{rad}(an+1)}{\log(an+1)}\right)^{r_1}.
\]
The inequality $1-x^r\le r(1-x)$ for $0\le x\le1$ shows that
the removed mass is $O_R(1/L)$. Since
$0\le\log(an+1)-\log n\le\log(a+1)$, replacing
$(\log n)^{r_0}(\log(an+1))^{r_1}$ by $(\log n)^R$ costs
$O_{a,R}(1/L)$ in $\ell^1$.
The true joint law of the origin and transcripts is therefore
within $O_{a,R}(1/L)$ in $\ell^1$ of
\begin{equation}\label{replace:approxlaw}
 \begin{split}
 \widetilde w_M(n,\mathbf p,\mathbf q)
 =\frac{\mathbf1_{I_M}(n)}{nT_M(\log n)^R}
 &\prod_{j=1}^{r_0}
       \bigl(\mathbf1_{p_j\mid n}\log p_j\bigr)\\[-2pt]
 {}\cdot&
 \prod_{j=1}^{r_1}
       \bigl(\mathbf1_{q_j\mid an+1}\log q_j\bigr).
 \end{split}
\end{equation}
This applies to every bounded test, including the success
indicator of a decoder depending on $M$.

\subsection{Repetitions and weighted prime convolutions}

Each ordered transcript determines a partition $\pi_i$ of
$\{1,\ldots,r_i\}$: two positions are in the same block exactly
when they carry the same prime. Order blocks by their least
position. The partition pair and the assigned block primes
then specify the transcript uniquely.
If the block sizes are $b_1,\ldots,b_k$, then $\sum_jb_j=R$.
All block primes are distinct since the anchors are coprime.
Set
\[
 W_{\mathbf b}(\mathbf p)=\prod_{j=1}^k(\log p_j)^{b_j},
 \qquad d(\mathbf p)=\prod_{j=1}^kp_j.
\]

\begin{lemma}[Weighted simplex sums]\label{lem:replace-simplex}
For fixed $\mathbf b=(b_1,\ldots,b_k)$, with $b_j\ge1$ and
$R=\sum_jb_j$,
\begin{align}
 F_{\mathbf b}(x)
 &:=\sum_{\substack{p_1\cdots p_k\le x\\p_j\ {\rm distinct}}}
       \prod_{j=1}^k\frac{(\log p_j)^{b_j}}{p_j}
 =\frac{\prod_j(b_j-1)!}{R!}(\log x)^R
       +O_{\mathbf b}((1+\log x)^{R-1}),
 \label{replace:weighted-simplex}\\
 W_{\mathbf b}(x)
 &:=\sum_{p_1\cdots p_k\le x}
           \prod_{j=1}^k(\log p_j)^{b_j}
 \ll_{\mathbf b}x(1+\log x)^{R-1}.
 \label{replace:weighted-count}
\end{align}
The first estimate remains valid when fixed finite sets of
primes are excluded from selected coordinates; the error constant
may depend on those sets.
\end{lemma}

\begin{proof}
By \eqref{ent:mertens},
$A(t):=\sum_{p\le e^t}(\log p)/p=t+O(1)$ for $t\ge0$.
Without distinctness and with $T=\log x$, the first sum is
\[
 \int_{t_1+\cdots+t_k\le T}
       \prod_{j=1}^kt_j^{b_j-1}\,dA(t_1)\cdots dA(t_k).
\]
Replace $dA(t_j)$ by $dt_j$, one coordinate at a time.
Keeping the others fixed, integration by parts against
$d(A(t)-t)$ on $[0,U]$ bounds the change by
$O_{b_j}((1+U)^{b_j-1})$. The other weighted masses total
$O_{\mathbf b}((1+T)^{R-b_j})$. All replacements therefore cost
$O_{\mathbf b}((1+T)^{R-1})$.
The remaining Dirichlet integral is
\[
 \int_{t_1+\cdots+t_k\le T}\prod_jt_j^{b_j-1}\,dt
 =\frac{\prod_j(b_j-1)!}{R!}T^R.
\]
A collision $p_i=p_j$ contributes at most
\[
 O_{\mathbf b}\left((1+T)^{R-b_i-b_j}
       \sum_p\frac{(\log p)^{b_i+b_j}}{p^2}\right)
 =O_{\mathbf b}((1+T)^{R-2}).
\]
Excluding finitely many primes in coordinate $j$ costs
$O_{\mathbf b}((1+T)^{R-b_j})$, with dependence on the excluded
set, and is absorbed by the stated error.

For the second estimate, Chebyshev gives
$\sum_{p\le y}(\log p)^b\ll_b y(1+\log y)^{b-1}$.
Sum first over $p_k$ and then use the weighted-convolution
upper bound for the other $k-1$ coordinates:
\[
 W_{\mathbf b}(x)\ll_{\mathbf b}
 x(1+\log x)^{b_k-1}(1+\log x)^{R-b_k}.
\]
For $k=1$ this is the weighted Chebyshev bound itself.
\end{proof}

\subsection{The mass below the origin}

Fix a partition pair $\pi=(\pi_0,\pi_1)$ with block sizes
$\mathbf b$, assign its primes to the two anchors, and let
$d_i$ be their product at anchor $i$. Put
\[
 A_{\pi,a}(x)=\sum_{n\le x}
 \sum_{\substack{\mathbf p\ {\rm distinct}\\
                 d_0\mid n,\ d_1\mid an+1\\d_0d_1\le n}}
 W_{\mathbf b}(\mathbf p).
\]
When no prime at the second anchor divides $a$, the divisibilities
specify one class modulo $d=d_0d_1$. Its number of representatives
in $[d,x]$ is $x/d+O(1)$, uniformly in the class and modulus.
Lemma~\ref{lem:replace-simplex} gives
\begin{equation}\label{replace:cumulative}
 \begin{split}
 A_{\pi,a}(x)&=c_\pi x(\log x)^R+
        O_{a,\pi}(x(1+\log x)^{R-1}),\\
 c_\pi&=\frac{\prod_{B\in\pi_0\cup\pi_1}(|B|-1)!}{R!}.
 \end{split}
\end{equation}
The unweighted estimate \eqref{replace:weighted-count} absorbs the
CRT counting error. Excluding primes dividing $a$ from the second
anchor does not change the leading term.
Partial summation with $f(x)=1/[x(\log x)^R]$ on $[M,M^2]$
gives main term $c_\pi(L+R\log2)$ and error $O_{a,\pi}(1)$,
using
\[
 -f'(x)=\frac1{x^2(\log x)^R}
          +\frac R{x^2(\log x)^{R+1}}.
\]
Changing integer endpoints costs $O_{a,R}(1/M)$, since the
numerator at one origin is at most
$(\log\operatorname{rad}(n))^{r_0}
 (\log\operatorname{rad}(an+1))^{r_1}\ll_{a,R}(\log n)^R$.
After division by $T_M$, the mass of $D\le n$ with partition
$\pi$ under \eqref{replace:approxlaw} is
$c_\pi+O_{a,\pi}(1/L)$.

The constants sum by
\begin{equation}\label{replace:cycle-identity}
 \sum_{\pi\ {\rm a\ partition\ of}\ \{1,\ldots,r\}}
       \prod_{B\in\pi}(|B|-1)!=r!.
\end{equation}
A permutation decomposes uniquely into cycles; a prescribed
block of $b$ elements supports $(b-1)!$ cycles.
These are the weights in the Ewens formula with parameter one
\cite[formula (2.19)]{Pitman}. Hence
\[
 \sum_{\pi_0,\pi_1}c_{(\pi_0,\pi_1)}
 =\frac{r_0!r_1!}{R!}=\binom R{r_0}^{-1}.
\]
The number of partitions is fixed. Restoring the true law proves
\eqref{replace:lowmass}.

\subsection{Every decoder has negligible success below the origin}

For each transcript with partition $\pi$, a deterministic decoder
selects at most one origin. On $D=d\le n$, it satisfies
$n\ge\max(M,d)$ and $\log n\ge L$. Its success mass under
\eqref{replace:approxlaw} is at most
\[
 \frac1{T_ML^R}
 \sum_{\substack{\mathbf p\ {\rm distinct}\\d\le M^2}}
       \frac{W_{\mathbf b}(\mathbf p)}{\max(M,d)}
 \le\frac1{T_ML^R}
       \left\{\frac{W_{\mathbf b}(M)}M+F_{\mathbf b}(M^2)\right\}
 =O_{a,\pi}(1/L).
\]
Sum over the partitions and restore the true law to obtain
\eqref{replace:lowsuccess}. The uniformity in deterministic decoders
also covers their independent randomized mixtures.

\subsection{Optimality of the least CRT representative}

Under the true law, \eqref{replace:crt} has a representative
$z\in\{1,\ldots,D-1\}$; its class is nonzero since $D_1\ge2$.
If $D>n$, it equals $n$. If $D\le n$, it is strictly smaller.
Equality $D=n$ is impossible, since then $D_1$ would divide both
$n$ and $an+1$. The decoder thus succeeds exactly on $D>n$.
Every decoder also satisfies
\[
 \Prb(\widehat n=n)\le
 \Prb(D>n)+\Prb(\widehat n=n,D\le n).
\]
Equations \eqref{replace:lowmass}--\eqref{replace:lowsuccess} give
the matching upper bound, proving
Theorem~\ref{thm:replace-profile}.

The same profile survives any additional observation taking at most
$K$ values, with $K$ fixed independently of $M$. For each label
transcript it allows at most $K$ candidate origins, multiplying
the low-product bound by at most $K$. For randomized side
information, append its conditional kernel to both measures in
the $\ell^1$ comparison. The CRT decoder can ignore it.

Conditional independence is used in the product likelihood
\eqref{replace:approxlaw}. The deficit is not asserted for arbitrary
couplings. Also, $D>n$ involves the hidden origin, so the
least-representative decoder does not supply an observable
zero-error certificate.

\section{Fixed budgets without replacement and mixed protocols}
\label{sec:fixed-wor-v30}

The anchors remain $n,an+1$ with $a\in\{1,3\}$ and
$n\sim\mu_M$, and the two chains are independent given $n$.
All budgets in this section are positive and fixed before
$M\to\infty$. For $0<x<1$, define
\[
 f_r^-(x)=\frac{[-\log(1-x)]^{r-1}}{(r-1)!},
 \qquad f_r^+(x)=rx^{r-1}.
\]
The signs $-$ and $+$ denote sampling without and with replacement.
These marginal densities belong to the classical theory of
size-biased partitions and successive fractions
\cite{DG,Arratia,Pitman}. The proof below derives the required
measures by counting and identifies the two-anchor decision
limit on the small-modulus region; it makes no independence
assumption on the full arithmetic factorizations.

\begin{theorem}[Fixed without-replacement and mixed profiles]
\label{thm:fixed-wor-v30}
For $r$ removals at the first anchor and $s$ at the second,
\begin{equation}\label{fwor:main}
 \mathcal R_M^{-,-}(r,s)=1-\gamma_{r,s}+o_{r,s,a}(1),\qquad
 \gamma_{r,s}=\int_{\substack{x,y>0\\x+y\le1}}
 f_r^-(x)f_s^-(y)\,dx\,dy.
\end{equation}
In particular,
\begin{align}
 \mathcal R_M^{-,-}(r,1)&=1-2^{-r}+o_{r,a}(1),
 \label{fwor:one-aux}\\
 \mathcal R_M^{-,-}(2,2)&=\frac74-\frac{\pi^2}{12}+o_a(1).
 \label{fwor:two-two}
\end{align}
For $r$ draws with replacement at one anchor and $s$ removals
at the other, in either orientation,
\begin{equation}\label{fwor:mixed}
 \mathcal R_M^{+,-}(r,s)
 =1-\frac1{(r+1)^s}+o_{r,s,a}(1),
\end{equation}
where each budget is attached to the listed protocol.
These conclusions hold with or without final termination bits.
\end{theorem}

Thus $(r,s)=(2,1)$ without replacement gives success $3/4+o(1)$,
and mixed budgets $(2,2)$ give $8/9+o(1)$.
The little-oh terms are not asserted uniformly for growing budgets.

\subsection{An arithmetic measure on the simplex}

\begin{lemma}[Weighted counting below the origin]\label{lem:fwor-simplex}
Fix $k\ge1$ and assign $k$ labels to the two anchors, or to a
single form chosen from $n,n+1,3n+1$. A tuple of distinct primes
$(p_1,\ldots,p_k)$ is admissible at $n$ if each prime divides its
assigned form. Let $d=\prod_jp_j$ and
$S_k=\{x\in\mathbb R_{\ge0}^k:\sum_jx_j\le1\}$.
The finite measure
\begin{equation}\label{fwor:nu}
 \nu_M(F)=\frac1{T_M}\sum_{n\in I_M}\frac1{n(\log n)^k}
 \sum_{\substack{(p_1,\ldots,p_k)\ {\rm admissible}\\d\le n}}
 \left(\prod_j\log p_j\right)
 F\left(\frac{\log p_1}{\log n},\ldots,
        \frac{\log p_k}{\log n}\right)
\end{equation}
converges weakly to Lebesgue measure on $S_k$.
The same convergence holds for bounded functions whose
discontinuities form a Lebesgue-null set.
\end{lemma}

\begin{proof}
It suffices to check monomials on the compact simplex.
Fix nonnegative integers $m_1,\ldots,m_k$, put
$D=k+\sum_jm_j$ and $c_{\boldsymbol m}=\prod_jm_j!/D!$.
Lemma~\ref{lem:replace-simplex}, with $b_j=m_j+1$, gives
\begin{align}
 \sum_{\substack{\prod p_j\le X\\p_j\ {\rm distinct}}}
 \frac{\prod_j(\log p_j)^{m_j+1}}{\prod_jp_j}
 &=c_{\boldsymbol m}(\log X)^D
      +O_{\boldsymbol m}((1+\log X)^{D-1}),
 \label{fwor:weighted-convolution}\\
 W_{\boldsymbol m}(X):=
 \sum_{\prod p_j\le X}\prod_j(\log p_j)^{m_j+1}
 &\ll_{\boldsymbol m}X(1+\log X)^{D-1}.
 \label{fwor:weighted-count}
\end{align}
Excluding primes dividing affine coefficients does not alter
the leading term. For each admissible tuple the divisibilities
specify one class modulo $d$, with $X/d+O(1)$ representatives
in $[d,X]$. Consequently,
\[
 A_{\boldsymbol m}(X):=
 \sum_{n\le X}\sum_{\substack{(p_j)\ {\rm admissible}\\d\le n}}
 \prod_j(\log p_j)^{m_j+1}
 =c_{\boldsymbol m}X(\log X)^D
  +O_{\boldsymbol m,a}(X(1+\log X)^{D-1}).
\]
Partial summation with $1/[x(\log x)^D]$ on $[M,M^2]$ gives
\[
 \nu_M\left(\prod_jx_j^{m_j}\right)
 =c_{\boldsymbol m}+O_{\boldsymbol m,a}(1/L).
\]
The integer endpoints contribute no larger error, since the
numerator at one origin is bounded by a constant times
$(\log(an+1))^D$. As
$c_{\boldsymbol m}=\int_{S_k}\prod_jx_j^{m_j}\,dx$,
polynomial approximation proves weak convergence. Approximation
outside a neighborhood of the discontinuity set proves the
extension to bounded almost-everywhere continuous tests.
\end{proof}

The restriction $d\le n$ controls the sum of the $O(1)$ errors
in the CRT counts through \eqref{fwor:weighted-count}; it is
part of the lemma's contract.

\subsection{Marginal submeasures and sampling denominators}

At an anchor $u$, distinguish one occurrence of each prime divisor.
Retain only paths selecting these distinguished occurrences.
Their labels are distinct and they form a submeasure of the true
law; the marks are not observed. The path
$(p_1,\ldots,p_r)$ has weight
\[
 \frac{\prod_{j=1}^r\log p_j}
      {\prod_{j=1}^r(\log u-\sum_{h<j}\log p_h)}.
\]
Put $K_r(x)=\prod_{j=1}^r(1-x_1-\cdots-x_{j-1})^{-1}$.
For fixed $0<\delta<1$, also impose
\[
 \prod_{j=1}^rp_j\le n,\qquad
 \sum_{h<r}\log p_h\le(1-\delta)\log n.
\]
Every denominator is then at least $\delta\log n$.
Replacing $\log u=\log n+O_a(1)$ in the normalizers changes
the weight by a relative factor $1+O_{r,a,\delta}(1/L)$.
Lemma~\ref{lem:fwor-simplex} gives retained limiting mass
\begin{equation}\label{fwor:I-delta}
 I_r(\delta)=\int_{S_r}K_r(x)
       \mathbf1_{x_1+\cdots+x_{r-1}\le1-\delta}\,dx.
\end{equation}
The successive-fraction substitution
$z_j=x_j/(1-x_1-\cdots-x_{j-1})$, $0<z_j<1$,
sends $K_r(x)\,dx$ to $dz_1\cdots dz_r$. Hence
\begin{equation}\label{fwor:normalization}
 \int_{S_r}K_r=1,\qquad
 1-x_1-\cdots-x_r=\prod_{j=1}^r(1-z_j).
\end{equation}
Thus $I_r(\delta)\uparrow1$ as $\delta\downarrow0$.
More explicitly, $I_1(\delta)=1$, and for $r\ge2$,
\begin{equation}\label{fwor:tail}
 1-I_r(\delta)=
 \delta\sum_{j=0}^{r-2}\frac{(\log(1/\delta))^j}{j!}.
\end{equation}
The limsup of the mass omitted from the true law is at most
$1-I_r(\delta)$. This controls the small sampling denominators,
repetitions, early absorption and, at the affine anchor,
observed products between $n$ and $an+1$.
Since the product of $r$ independent uniforms on $(0,1)$ has
density $(-\log z)^{r-1}/(r-1)!$, the projection
$x\mapsto\sum_jx_j$ of $K_r(x)\,dx$ has density $f_r^-$.

\subsection{The two-anchor low-product mass}

Let $D_i$ be the product of occurrences actually removed,
ignoring absorbing symbols, and $d=D_0D_1$.
Conditional independence permits multiplication of the preceding
submeasures at each origin. For their conditional masses
$k_0(n),k_1(n)\in[0,1]$,
\[
 \E[1-k_0(n)k_1(n)]
 \le\E[1-k_0(n)]+\E[1-k_1(n)].
\]
The limsup of the loss is at most $2-I_r(\delta)-I_s(\delta)$.
On $d\le n$, all primes in these submeasures are distinct.
Apply the simplex lemma to the bounded truncated weight
$K_r(x)K_s(y)$. The retained limiting mass is
\[
 \int_{\sum_i x_i+\sum_jy_j\le1}
 K_r(x)K_s(y)
 \mathbf1_{\sum_{i<r}x_i\le1-\delta}
 \mathbf1_{\sum_{j<s}y_j\le1-\delta}\,dx\,dy.
\]
Let $M\to\infty$ and then $\delta\downarrow0$.
Monotone convergence yields
\begin{equation}\label{fwor:failure-mass}
 \Prb(D_0D_1\le n)\longrightarrow
 \int_{\sum x_i+\sum y_j\le1}K_r(x)K_s(y)\,dx\,dy
 =\gamma_{r,s}.
\end{equation}
The product integral is restricted to the low-product region.
No product law for the full factorizations is used.

\subsection{Optimality on the low-product region}

Fix $\delta>0$ and a deterministic decoder.
In the truncated submeasures a transcript specifies an ordered
tuple of $R=r+s$ distinct primes. If $d\le n$, both final bits
are zero: termination would give $D_i=u_i\ge n$ and the other
positive budget gives $D_{1-i}\ge2$.
At most one origin is selected per tuple, and it is at least
$\max(M,d)$. Its mass is at most
\[
 \frac{C_{r,s,\delta}}{T_ML^R}
       \frac{\prod_{j=1}^R\log p_j}{\max(M,d)}.
\]
Equations \eqref{fwor:weighted-convolution}--\eqref{fwor:weighted-count}
give, uniformly over decoders,
\begin{align*}
 \Prb(\widehat n=n,d\le n)
 &\le2-I_r(\delta)-I_s(\delta)+o_{r,s,a,\delta}(1)\\
 &\quad+\frac{C_{r,s,\delta}}{T_ML^R}
 \left\{\frac{W_{\boldsymbol0}(M)}M+
       \sum_{\prod p_j\le M^2}
       \frac{\prod_j\log p_j}{\prod_jp_j}\right\}.
\end{align*}
The explicit term is $O_{r,s,\delta}(1/L)$.
Taking $M\to\infty$ and then $\delta\downarrow0$ proves
\begin{equation}\label{fwor:low-success}
 \sup_{\widehat n}
 \Prb(\widehat n=n,D_0D_1\le n)=o_{r,s,a}(1).
\end{equation}
Independent randomized decoders are covered by mixtures.

The least positive CRT representative for
$z\equiv0\pmod{D_0}$, $az\equiv-1\pmod{D_1}$ lies in
$\{1,\ldots,d-1\}$ and equals $n$ exactly when $d>n$.
This includes repeated and absorbed paths: $D_i$ always remains
a divisor of its anchor. Returning this representative when
it belongs to $I_M$ gives success $1-\Prb(d\le n)$.
Together with \eqref{fwor:low-success}, this proves
\eqref{fwor:main}.

\subsection{Constants and the mixed experiment}

Since $f_1^-=1$,
\[
 \gamma_{r,1}=\frac1{(r-1)!}\int_0^1
       (1-x)[-\log(1-x)]^{r-1}\,dx=2^{-r}.
\]
For $|u|,|v|<1/2$,
\begin{align}
 \sum_{r,s\ge1}\gamma_{r,s}u^{r-1}v^{s-1}
 &=\int_{x+y\le1}(1-x)^{-u}(1-y)^{-v}\,dx\,dy\notag\\
 &=\frac1{(1-u)(1-v)}
   -\frac{\Gamma(1-u)\Gamma(1-v)}{\Gamma(3-u-v)}.
 \label{fwor:generating}
\end{align}
The coefficient of $uv$ is $\pi^2/12-3/4$, proving
\eqref{fwor:two-two}.

In the mixed experiment, take $r$ replacement draws and again
distinguish one occurrence of each prime. The same distinguished
occurrence can be selected repeatedly.
For a repetition partition of block sizes $b_1,\ldots,b_k$,
the reduced weight is
$\prod_j(\log p_j)^{b_j}/(\log u)^r$.
The simplex lemma gives density $\prod_jx_j^{b_j-1}$ on $S_k$,
with mass $t^r\prod_j(b_j-1)!/r!$ on $\sum_jx_j\le t$.
The cycle identity \eqref{replace:cycle-identity} shows that the
sum of these submeasures has limiting mass one and
logarithmic-product density $f_r^+(x)=rx^{r-1}$.

Multiply these by the removal submeasures of budget $s$.
Conditional independence and the simplex lemma give
\[
 \int_{x+y\le1}f_r^+(x)f_s^-(y)\,dx\,dy
 =\frac1{(s-1)!}\int_0^1
       (1-y)^r[-\log(1-y)]^{s-1}\,dy
 =\frac1{(r+1)^s}.
\]
For the matching upper bound on success, use
\eqref{fwor:weighted-convolution}--\eqref{fwor:weighted-count}
with $m_j=b_j-1$ at replacement blocks and $m_j=0$ at removal
labels. The total degree is $r+s$.
Summing the finitely many partitions preserves the
$O_{r,s,\delta}(1/L)$ low-product success bound, while the
omitted mass tends to zero after truncation is removed.
The CRT decoder uses the distinct-label product at the
replacement anchor and the occurrence product at the removal
anchor, and succeeds exactly when their product exceeds $n$.
This proves \eqref{fwor:mixed} in either orientation.

\section{Comparison of protocols and the positive-budget criterion}
\label{sec:bounded-budgets}

The fixed-budget reconstruction limits are summarized below.
In the mixed column, $r$ is the replacement budget and $s$
the removal budget, irrespective of which anchor uses them.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Budgets $(r,s)$ & With/with & With $r$/without $s$ & Without/without\\
\midrule
$(1,1)$ & $1/2$ & $1/2$ & $1/2$\\
$(2,1)$ & $2/3$ & $2/3$ & $3/4$\\
$(1,2)$ & $2/3$ & $3/4$ & $3/4$\\
$(2,2)$ & $5/6$ & $8/9$ & $7/4-\pi^2/12$\\
\bottomrule
\end{tabular}
\end{center}
For a fixed total budget $R=r+s$ and replacement at both anchors,
the limiting success is maximized by balancing the budgets:
this is exactly the maximization of $\binom Rr$.
This is a comparison after taking $M\to\infty$ at fixed $R$.

\begin{corollary}[The obstruction at fixed positive budgets]
\label{cor:budget-budget-criterion}
Under conditional independence, for fixed positive
$r_0,r_1$ and any of the four choices of protocols,
\begin{equation}\label{eq:budget-fixed-deficit}
 \limsup_{M\to\infty}\mathcal R_M^{\rm joint}(r_0,r_1)
 \le1-\frac1{(r_0+r_1)!}.
\end{equation}
For deterministic budgets that are both positive for all large $M$,
\begin{equation}\label{eq:joint-budget-iff}
 \mathcal R_M^{\rm joint}(r_0(M),r_1(M))\longrightarrow1
 \quad\Longleftrightarrow\quad
 \max(r_0(M),r_1(M))\longrightarrow\infty.
\end{equation}
Sufficiency holds for every admissible coupling; necessity here
is proved under conditional independence.
\end{corollary}

\begin{proof}
With replacement, the exact deficit
$r_0!r_1!/(r_0+r_1)!$ is at least $1/(r_0+r_1)!$.
Without replacement, $K_{r_0}K_{r_1}\ge1$ on the simplex of
dimension $r_0+r_1$, whose volume is $1/(r_0+r_1)!$.
For a mixed pair, retain the singleton partition at the
replacement anchor and use $K_s\ge1$ at the other anchor.
This proves \eqref{eq:budget-fixed-deficit}.

Sufficiency in \eqref{eq:joint-budget-iff} is
Corollary~\ref{cor:asym-budget}, with the larger-budget anchor
and one label from the other. If the maximum does not tend to
infinity, there is a fixed $B\ge1$ and a subsequence on which
both budgets are at most $B$. Extend both chains to budget $B$.
This enriches the observation and preserves conditional
independence. For a removal chain, the final bit at a smaller
budget $r<B$ is recoverable from the symbol at step $r+1$;
at $r=B$, use the final bit of the extended transcript.
Hence the original transcript is a function of the extended one.
Along this subsequence, optimal success has limsup at most
$1-1/(2B)!$, contradicting convergence to one.
\end{proof}

A zero budget is a one-anchor experiment and is not characterized
by \eqref{eq:joint-budget-iff}. A coupling depending on the
origin may itself carry information; the necessity assertion
is therefore not extended to arbitrary couplings.

\section{First-order entropies for fixed budgets}
\label{sec:labels-fixed-entropy}

Fix $r,s\ge1$ and write $\sigma,\tau\in\{+,-\}$ for the
protocols at the first and second anchors. Let $\mathcal T_i$
denote the ordered transcript and $D_i$ its divisor: the
distinct-label product with replacement, or the removed-occurrence
product without replacement. Define
\begin{align}
 m_r^+&=\frac r{r+1},&
 m_r^-&=1-2^{-r},
 \label{v31ent:marginal-means}\\
 K_{r,s}^{\sigma,\tau}
 &:=\int_{\substack{x,y>0\\x+y\le1}}
 (1-x-y)f_r^\sigma(x)f_s^\tau(y)\,dx\,dy.
 \label{v31ent:K}
\end{align}
The factor $1-x-y$ measures the logarithmic size still
undetermined when the combined divisor is below the origin.
Thus $K_{r,s}^{\sigma,\tau}$ differs from the probability
mass of that region.

\begin{theorem}[Entropy coefficients]\label{thm:labels-fixed-entropy}
Under conditional independence of the two chains given $n$,
\begin{align}
 H(\mathcal T_0)&=\frac32m_r^\sigma L+o(L),&
 H(\mathcal T_1)&=\frac32m_s^\tau L+o(L),
 \label{v31ent:marginal}\\
 H(\mathcal T_0,\mathcal T_1)
 &=\frac32(1-K_{r,s}^{\sigma,\tau})L+o(L),
 \label{v31ent:joint}\\
 I(\mathcal T_0;\mathcal T_1)
 &=\frac32\bigl(m_r^\sigma+m_s^\tau-1+
 K_{r,s}^{\sigma,\tau}\bigr)L+o(L).
 \label{v31ent:mutual}
\end{align}
When both anchors are sampled with replacement, every $o(L)$
remainder can be replaced by $O_{a,r,s}(\log L)$.
Adding termination bits, or side-information alphabets of fixed
sizes at the respective anchors, does not change the coefficients.
\end{theorem}

The constants include
\begin{align}
 K_{r,s}^{+,+}&=\frac{r!s!}{(r+s+1)!},
 \label{v31ent:Kplus}\\
 K_{r,s}^{+,-}&=\frac1{(r+1)(r+2)^s},&
 K_{r,s}^{-,+}&=\frac1{(s+1)(s+2)^r},
 \label{v31ent:Kmixed}\\
 K_{r,1}^{-,-}&=\frac1{2\cdot3^r},&
 K_{2,2}^{-,-}&=\frac{31}{108}-\frac{\pi^2}{36}.
 \label{v31ent:Kminus}
\end{align}

\subsection{Entropy before taking the arithmetic limit}

The following comparison holds without conditional independence.

\begin{lemma}[The entropy of a revealed divisor]
\label{lem:v31ent-divisor}
For the fixed budgets above, uniformly over all admissible
couplings between the chains,
\begin{align}
 H(\mathcal T_i)&=\E\log D_i+O_{a,r,s}(\log L),
 \label{v31ent:universal-marginal}\\
 H(\mathcal T_0,\mathcal T_1)
 &=\E\log\min(n,D_0D_1)+O_{a,r,s}(\log L),
 \label{v31ent:universal-joint}\\
 I(\mathcal T_0;\mathcal T_1)
 &=\E\left[\left(\log\frac{D_0D_1}{n}\right)_+\right]
       +O_{a,r,s}(\log L).
 \label{v31ent:universal-mutual}
\end{align}
The identities also hold with termination bits.
\end{lemma}

\begin{proof}
We first treat the labels. For a one-anchor transcript $t$, let
$D(t)$ be its divisor. Compatible origins belong to one residue
class modulo $D(t)$. They are at least $D(t)$ at the first anchor
and at least $D(t)/(2a)$ at the affine anchor. Separating the
first term of the progression and comparing the rest with an
integral gives a harmonic sum at most $(2a+L)/D(t)$.
The observation kernel is bounded by one. Since $T_M\ge L$,
\begin{equation}\label{v31ent:marginal-mass-bound}
 \Prb(\mathcal T_i=t)\le\frac{C_a}{D(t)}.
\end{equation}
It follows that $H(\mathcal T_i)\ge\E\log D_i-\log C_a$.

For the upper bound, all labels are at most $4M^2$.
With replacement, group transcripts by their repetition partitions;
for each partition, the sum of $1/D(t)$ is bounded by a product
of at most $r_i$ harmonic sums. Without replacement, sum over
the lengths $0\le k\le r_i$ before absorption and ordered
$k$-tuples of primes, allowing repetitions. Their weight is
the product of the reciprocals of the removed occurrences.
In either case,
\begin{equation}\label{v31ent:normalizer}
 Z_i:=\sum_{t\ {\rm possible}}\frac1{D(t)}
 \le C_{r_i}(1+\log(4M^2))^{r_i}.
\end{equation}
Gibbs' inequality with the reference law $1/[Z_iD(t)]$ proves
$H(\mathcal T_i)\le\E\log D_i+\log Z_i$ and hence
\eqref{v31ent:universal-marginal}.

For a joint transcript $t=(t_0,t_1)$, put
$d=D_0(t_0)D_1(t_1)$ and let $z(t)\in\{1,\ldots,d-1\}$
be its CRT representative. Set $B=\{d\le n\}$,
$G=\{d>n\}$ and define subprobabilities
\[
 \ell(t)=\Prb(\mathcal T=t,B),\qquad
 h(t)=\Prb(\mathcal T=t,G).
\]
With $S(v)=\sum_tv(t)\log(1/v(t))$, the exact mixing identity is
\begin{equation}\label{v31ent:mixture}
 0\le S(h)+S(\ell)-H(\mathcal T)
 =H(\mathbf1_G\mid\mathcal T)\le\log2.
\end{equation}
On $B$, possible origins are $z(t)+kd$ with $k\ge1$, so
\[
 \ell(t)\le\frac1{T_M}
       \sum_{1\le k<M^2/d}\frac1{kd}\le\frac3d.
\]
This gives $S(\ell)\ge\E[\log d\,\mathbf1_B]-\log3$.
The reference weight $1/d$ on the support of $\ell$ has
normalizer at most $Z_0Z_1$.
If $b=\Prb(B)>0$, Gibbs' inequality applied to $\ell/b$ gives
\[
 S(\ell)\le\E[\log d\,\mathbf1_B]
       +b\log(Z_0Z_1)-b\log b.
\]
The case $b=0$ has zero contribution. Thus
\begin{equation}\label{v31ent:low-entropy}
 S(\ell)=\E[\log d\,\mathbf1_B]+O_{r,s}(\log L).
\end{equation}

On $G$, the only possible origin is $n=z(t)$.
Let $k_n(t)$ denote the conditional joint kernel, for any
admissible coupling. Then
\begin{align*}
 S(h)
 &=\E[\log n\,\mathbf1_G]+\Prb(G)\log T_M\\
 &\quad+\sum_{n\in I_M}\mu_M(n)
       \sum_{t:\,d(t)>n}k_n(t)\log\frac1{k_n(t)}.
\end{align*}
The last term is nonnegative and at most $\E H(k_n)$.
At a fixed origin, every label belongs to the prime divisors of
its anchor, a set of size at most $\log(4M^2)/\log2$.
Including the absorbing symbol increases that bound by one.
The conditional support therefore has size at most
$(1+CL)^{r+s}$, so its entropy is at most
$(r+s)\log(1+CL)$, irrespective of how small its nonzero
probabilities are. Hence
\begin{equation}\label{v31ent:high-entropy}
 S(h)=\E[\log n\,\mathbf1_G]+O_{a,r,s}(\log L).
\end{equation}
Combining \eqref{v31ent:mixture}--\eqref{v31ent:high-entropy}
proves \eqref{v31ent:universal-joint}. Subtracting from the two
marginal entropies proves \eqref{v31ent:universal-mutual}, since
\[
 \log(D_0D_1)-\log\min(n,D_0D_1)
 =[\log(D_0D_1/n)]_+.
\]
Finally, adding an alphabet of size $A_i$ at anchor $i$ changes
the marginal entropy by at most $\log A_i$ and the joint
entropy by at most $\log(A_0A_1)$. This includes termination
bits and proves the last assertion.
\end{proof}

\subsection{The harmonic scale factor in the moments}

To use the previous lemma we need a joint moment with $\log n$.
Convergence of $\log D/\log n$ alone does not justify multiplying
its limit by $\E\log n$.

\begin{lemma}[The simplex weighted by the origin scale]
\label{lem:v31ent-weighted-simplex}
In the notation of \eqref{fwor:nu}, the measure
\[
 \widehat\nu_M(F)=\frac1{LT_M}
 \sum_{n\in I_M}\frac1{n(\log n)^{k-1}}
 \sum_{\substack{(p_j)\ {\rm admissible}\\\prod p_j\le n}}
 \left(\prod_j\log p_j\right)
 F\left(\frac{\log p_1}{\log n},\ldots,
        \frac{\log p_k}{\log n}\right)
\]
converges weakly to $\tfrac32$ times Lebesgue measure on $S_k$.
The conclusion also holds for bounded functions with a
Lebesgue-null discontinuity set. For a fixed polynomial the
error is $O(1/L)$.
\end{lemma}

\begin{proof}
For a monomial of multi-degree $\boldsymbol m$, set
$D=k+\sum_jm_j$ and $c_{\boldsymbol m}=\prod_jm_j!/D!$.
The proof of Lemma~\ref{lem:fwor-simplex} gave
\[
 A_{\boldsymbol m}(X)
 =c_{\boldsymbol m}X(\log X)^D
       +O_{\boldsymbol m,a}(X(1+\log X)^{D-1}).
\]
Partial summation with $1/[x(\log x)^{D-1}]$ now gives main term
\[
 c_{\boldsymbol m}\int_M^{M^2}
       \frac{\log x+D}{x}\,dx
 =\frac32c_{\boldsymbol m}L^2+O_{\boldsymbol m}(L)
\]
and error $O_{\boldsymbol m,a}(L)$.
Divide by $LT_M=L^2+O(L/M)$.
Endpoint estimates and approximation on the compact simplex
then finish the proof as before.
\end{proof}

Apply this lemma to the submeasures used for the fixed-budget
profiles. With replacement, the repetition partitions have
weights $\prod_jx_j^{b_j-1}$ and project to density $f_r^+$.
Deleting the extra valuations and then restricting the affine
anchor to $D_i\le n$ loses $O_{a,r}(1/L)$.
For the latter statement, the retained mass is
$1+O_{a,r}(1/L)$ by the polynomial moment calculation, while
the mass before restriction is $1-O_r(1/L)$.
It follows that
\begin{equation}\label{v31ent:wr-marginal-moment}
 \E\log D_i=\frac32
       \left(\int_0^1xf_r^+(x)\,dx\right)L+O_{a,r}(1).
\end{equation}
Without replacement, first impose the prefix truncation in
\eqref{fwor:I-delta}. Its weight is bounded at fixed $\delta$,
and the lemma applies. The lost mass has limsup at most
$1-I_r(\delta)$, while $0\le\log D_i/L\le2+o(1)$.
Taking $M\to\infty$ followed by $\delta\downarrow0$ gives
\begin{equation}\label{v31ent:wor-marginal-moment}
 \frac{\E\log D_i}{L}\longrightarrow
 \frac32\int_0^1xf_r^-(x)\,dx.
\end{equation}
These integrals are $r/(r+1)$ and $1-2^{-r}$, respectively.

On $B=\{D_0D_1\le n\}$, use the same argument with the bounded
weight $1-x-y$:
\begin{equation}\label{v31ent:deficit-moment}
 \frac1L\E\left[\log\frac n{D_0D_1}\,\mathbf1_B\right]
 \longrightarrow\frac32K_{r,s}^{\sigma,\tau}.
\end{equation}
Conditional independence is needed here to multiply the two
submeasures. Their lost mass is bounded by the sum of the
marginal losses, and the normalized logarithmic weight lies
between zero and two. This justifies removal of the truncation
without a joint product law beyond $x+y\le1$.

When both protocols use replacement, there is no prefix
singularity. For each partition pair the needed integral is
\[
 \int_{S_k}\left(1-\sum_jx_j\right)
             \prod_jx_j^{b_j-1}\,dx
 =\frac{\prod_j(b_j-1)!}{(r+s+1)!}.
\]
Summing the partitions gives $r!s!/(r+s+1)!$.
The polynomial moment errors and the $\ell^1$ comparison
give an $O_{a,r,s}(1/L)$ error in
\eqref{v31ent:deficit-moment}. Finally,
\[
 \E\log\min(n,D_0D_1)
 =\E\log n-\E\left[\log\frac n{D_0D_1}\,\mathbf1_B\right],
 \qquad \E\log n=\frac32L+O(1).
\]
These identities and Lemma~\ref{lem:v31ent-divisor} prove
Theorem~\ref{thm:labels-fixed-entropy}.

\subsection{Explicit constants and successive limits}

Formula \eqref{v31ent:Kplus} is the Dirichlet integral above.
For the mixed case, first integrate the replacement variable:
\[
 \int_0^{1-y}(1-x-y)rx^{r-1}\,dx
 =\frac{(1-y)^{r+1}}{r+1}.
\]
The substitution $t=-\log(1-y)$ gives
$K_{r,s}^{+,-}=1/[(r+1)(r+2)^s]$.
For one auxiliary prime without replacement,
\[
 K_{r,1}^{-,-}
 =\frac12\int_0^1(1-x)^2f_r^-(x)\,dx
 =\frac1{2\cdot3^r}.
\]
For the remaining constants, when $|u|,|v|<1/2$,
\begin{align}
 \sum_{r,s\ge1}K_{r,s}^{-,-}u^{r-1}v^{s-1}
 &=\int_{x+y\le1}(1-x-y)(1-x)^{-u}(1-y)^{-v}\,dx\,dy\notag\\
 &=\frac{uv-u-v}{(1-u)(2-u)(1-v)(2-v)}
   +\frac{\Gamma(1-u)\Gamma(1-v)}{\Gamma(4-u-v)}.
 \label{v31ent:generating}
\end{align}
Indeed, integration in $y$ gives
$1/(2-v)-x/(1-v)+x^{2-v}/[(1-v)(2-v)]$;
integration in $x$ gives the displayed expression.
Its $uv$ coefficient is $31/108-\pi^2/36$.

Some joint-entropy and mutual-information coefficients are:
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
Budgets & Protocols & $\lim H(\mathcal T_0,\mathcal T_1)/L$
 & $\lim I(\mathcal T_0;\mathcal T_1)/L$\\
\midrule
$(1,1)$ & all & $5/4$ & $1/4$\\
$(2,1)$ & $(+,+)$ or $(+,-)$ & $11/8$ & $3/8$\\
$(2,1)$ & $(-,+)$ or $(-,-)$ & $17/12$ & $11/24$\\
$(2,2)$ & $(+,+)$ & $29/20$ & $11/20$\\
$(2,2)$ & mixed & $47/32$ & $21/32$\\
$(2,2)$ & $(-,-)$ & $77/72+\pi^2/24$ & $85/72-\pi^2/24$\\
\bottomrule
\end{tabular}
\end{center}
Each limit is taken as $M\to\infty$ with the displayed budgets
fixed. In particular,
\[
 \lim_{M\to\infty}\frac{I(\mathcal T_r^+;\mathcal T_1)}L
 =\frac{3r}{4(r+2)},\qquad
 \lim_{M\to\infty}\frac{I(\mathcal T_r^-;\mathcal T_1)}L
 =\frac34-\frac3{2^{r+1}}+\frac3{4\cdot3^r}.
\]
Taking $r\to\infty$ afterwards recovers the coefficient $3/4$
of the asymmetric experiment. This agreement uses successive
limits, not a uniform statement for $r=r(M)$.

The entropy comparison identifies the logarithmic size revealed
by the joint congruence information: its leading value is
$\E\log\min(n,D_0D_1)$. Mutual information is the expected
positive logarithmic excess of the combined divisor over the
origin, up to $O(\log L)$. The explicit limits above require
only the small-modulus measures already proved.
\part{Predicting a sign from two labels}
\section{Predicting a sign on an observable confidence region}
\label{sec:labels-confidence}

We now observe one prime from each of the anchors \(n\) and \(an+1\),
where \(a\in\{1,3\}\), with the two draws independent conditional on \(n\).
The first draw has the same law with or without replacement.
Write \(L=\log M\), \(d=pq\), and let \(z=z_a(p,q)\) be the least
positive solution of
\[
 z\equiv0\pmod p,\qquad az\equiv-1\pmod q.
\]
Every pair that can be observed has \(p\ne q\) and \(q\nmid a\);
for such a pair, \(1\le z<pq\).
The least solution is a natural candidate for the hidden integer.
The following estimate identifies observations on which this candidate
has a uniformly high conditional probability of being correct.

\begin{theorem}[Observable confidence and universal sign prediction]
\label{thm:labels-confidence}
For sufficiently large \(M\), define
\begin{equation}\label{labels:acceptance}
 \mathcal A_M=
 \bigl\{(p,q):z_a(p,q)\in I_M,\quad pq>z_a(p,q)L^4\bigr\}.
\end{equation}
The decoder \(\widehat n_M\) returns \(z_a(p,q)\) on
\(\mathcal A_M\) and abstains otherwise. It satisfies
\begin{align}
 \Prb(\widehat n_M\ne n,\mathcal A_M)&\le \frac{100}{L},
 \label{labels:false-acceptance}\\
 \liminf_{M\to\infty}\Prb(\widehat n_M=n,\mathcal A_M)&\ge\frac14.
 \label{labels:true-acceptance}
\end{align}
More precisely, every accepted observation satisfies
\begin{equation}\label{labels:posterior-confidence}
 \Prb\{n=z_a(p,q)\mid P=p,Q=q\}\ge\frac1{1+100/L}.
\end{equation}
Consequently, for every deterministic sign
\(W_M:I_M\to\{-1,1\}\), which may depend on \(M\),
\begin{align}
 \liminf_{M\to\infty}\bigl\|\E[W_M(n)\mid P,Q]\bigr\|_1
 &\ge\frac14,\label{labels:universal-sign}\\
 \liminf_{M\to\infty}\sup_{\widehat W}
      \Prb\{\widehat W=W_M(n)\}
 &\ge\frac58.\label{labels:universal-success}
\end{align}
If a termination bit is observed at either or both anchors, also require
each observed bit to agree with the candidate \(z=z_a(p,q)\): the two
candidate bits are \(\mathbf1_{\{p=z\}}\) and \(\mathbf1_{\{q=az+1\}}\),
respectively. With this acceptance rule the same bounds hold, including
\eqref{labels:posterior-confidence} conditional on the full observed transcript.
\end{theorem}

For labels alone the acceptance region is \(\mathcal A_M\). When bits
are used, a disagreement rules out the candidate and the decoder abstains.
On either acceptance region the conditional error tends uniformly to zero.
The zero-error problem, treated in
Section~\ref{sec:one-one-certificate}, has a different answer.

\subsection{Marginals of the reconstructible region}

Put
\[
 X_M=\frac{\log P}{\log n},\qquad
 Y_M=\frac{\log Q}{\log n},\qquad
 G_M=\{PQ>n\},\qquad B_M=\{PQ\le n\}.
\]
For every fixed \(t\in[0,1]\),
\begin{equation}\label{labels:high-marginal}
 \Prb(G_M,X_M\le t)\longrightarrow\frac{t^2}{2},
 \qquad
 \Prb(G_M,Y_M\le t)\longrightarrow\frac{t^2}{2}.
\end{equation}
Indeed, Lemma~\ref{lem:fwor-simplex} with \(k=1\), together
with the valuation and denominator comparison
\eqref{replace:approxlaw}, gives the uniform law on \([0,1]\)
for each marginal. For the affine anchor, the restriction \(q\le n\)
already has mass tending to one, so the possible labels \(q>n\)
have vanishing mass. With \(k=2\), the same simplex lemma gives
Lebesgue measure on \(\{x,y\ge0:x+y\le1\}\) for the restriction
to \(B_M\). Its first marginal has density \(1-x\); subtracting
\[
 \Prb(B_M,X_M\le t)\longrightarrow
 \int_0^t(1-x)\,dx=t-\frac{t^2}{2}
\]
from \(\Prb(X_M\le t)\to t\) proves the first formula.
The second follows in the same way. In particular,
\(\Prb(G_M)\to1/2\).

The formulas remain valid for \(t_M\to t\in(0,1)\):
bound \(t_M\) between \(t-\varepsilon\) and \(t+\varepsilon\),
take \(M\to\infty\), and then let \(\varepsilon\downarrow0\).
This argument uses no rate of convergence in the simplex lemma.

\subsection{A pointwise posterior estimate}

Split the label law into two subprobability measures:
\[
 h(p,q)=\Prb(P=p,Q=q,G_M),\qquad
 \ell(p,q)=\Prb(P=p,Q=q,B_M).
\]
If \(z\in I_M\), the only compatible origin in \(G_M\) is \(n=z\).
Thus
\begin{equation}\label{labels:h-exact}
 h(p,q)=\frac1{zT_M}
   \frac{v_p(z)\log p}{\log z}
   \frac{v_q(az+1)\log q}{\log(az+1)}.
\end{equation}
Since the valuations are at least one, \(\log z\le2L\), and
\(\log(az+1)\le4L\), we have
\begin{equation}\label{labels:h-lower}
 h(p,q)\ge\frac{(\log2)^2}{8zT_ML^2}.
\end{equation}
The compatible origins in \(B_M\) are \(z+kd\), \(k\ge1\).
Bounding their observation probabilities by one gives
\begin{equation}\label{labels:ell-upper}
 \ell(p,q)\le\frac1{T_M}
 \sum_{\substack{k\ge1\\z+kd<M^2}}\frac1{z+kd}
 \le\frac{1+\log(M^2/d)}{dT_M}\le\frac3d
\end{equation}
when \(d<M^2\); if \(d\ge M^2\), then \(\ell(p,q)=0\).
Using \(T_M\le2L\), we obtain
\begin{equation}\label{labels:likelihood-ratio}
 \frac{\ell(p,q)}{h(p,q)}
 \le\frac{48}{(\log2)^2}L^3\frac zd
 <100L^3\frac zd.
\end{equation}
On \(\mathcal A_M\), this is less than \(100/L\).
The conditional probability of \(n=z\) is \(h/(h+\ell)\),
which proves \eqref{labels:posterior-confidence}. If termination bits
are observed and agree with \(z\), the mass at \(z\) is still \(h(p,q)\),
since its bits are deterministic. The competing mass for this transcript
is at most \(\ell(p,q)\). This proves the conditional bound for every
accepted full transcript. Requiring agreement retains every correct
acceptance and can only remove false acceptances. Summing
\(\ell\le(100/L)h\) over \(\mathcal A_M\) proves
\eqref{labels:false-acceptance}.

\subsection{The elementary lower bound for acceptance}

On \(G_M\), we have \(z=n\). An origin in \(G_M\) that is not
accepted therefore satisfies
\[
 X_M+Y_M\le1+\frac{4\log L}{\log n}
              \le1+\frac{4\log L}{L}.
\]
Set \(t_M=1/2+2\log L/L\). This event is contained in
\(\{X_M\le t_M\}\cup\{Y_M\le t_M\}\). Formula
\eqref{labels:high-marginal} consequently gives
\[
 \limsup_M\Prb(G_M,\mathcal A_M^c)
 \le\frac18+\frac18=\frac14.
\]
Together with \(\Prb(G_M)\to1/2\), this proves
\eqref{labels:true-acceptance}.

For an accepted pair, the signed mass of the origin \(z\) is
\(W_M(z)h(p,q)\), while the absolute signed mass of all other
origins is at most \(\ell(p,q)\). Hence
\begin{align*}
 \bigl\|\E[W_M(n)\mid P,Q]\bigr\|_1
 &\ge\sum_{(p,q)\in\mathcal A_M}(h(p,q)-\ell(p,q))\\
 &\ge\Prb(\widehat n_M=n,\mathcal A_M)-100/L.
\end{align*}
The binary decision identity
\[
 \sup_{\widehat W}\Prb(\widehat W=W_M)
 =\frac12+\frac12\bigl\|\E[W_M\mid P,Q]\bigr\|_1
\]
completes the proof of Theorem~\ref{thm:labels-confidence}.
An explicit randomized rule achieves the same lower bound:
return \(W_M(z)\) on \(\mathcal A_M\), and an independent fair
sign elsewhere. An optimal deterministic rule performs at least
as well.

\subsection{The posterior outside the confidence region}

For an admissible pair with positive observation probability, put
\[
 \rho_{p,q}(m)=
 \frac{v_p(m)v_q(am+1)}{m\log m\log(am+1)}.
\]
The common factor \(\log p\log q/T_M\) cancels from the posterior:
\begin{equation}\label{labels:exact-signed-posterior}
 \E[W_M(n)\mid P=p,Q=q]
 =\frac{\displaystyle
   \sum_{\substack{m\in I_M\\m\equiv z\ (pq)}}
       W_M(m)\rho_{p,q}(m)}
 {\displaystyle
   \sum_{\substack{m\in I_M\\m\equiv z\ (pq)}}\rho_{p,q}(m)}.
\end{equation}
For \(W_M(m)=\lambda(m)\), writing \(m=pk\) turns the numerator
into a weighted sum of \(-\lambda(k)\) over
\[
 k\equiv-(ap)^{-1}\pmod q.
\]
For \(\lambda(am+1)\), write \(am+1=qk'\); the sign becomes
\(-\lambda(k')\). Their product gives
\(\lambda(k)\lambda(k')\) subject to \(apk-qk'=-1\).
Thus the undecoded part of the experiment leads to sums over
progressions whose moduli and lengths vary together with \(M\).
Cancellation for a fixed modulus does not control this posterior.

\section{The joint law of the logarithmic prime sizes}
\label{sec:labels-joint-primes}

The preceding lower bound used only the two marginals and the
small-product simplex. To recognize asymptotically the whole
reconstructible half, we need a joint law also above that simplex.
The following theorem transfers Teräväinen's logarithmic
independence of large-prime-factor counts
\cite[Theorem~1.11]{Teravainen} to the sampled prime labels.
Its inputs are his binary-correlation theorem for real
multiplicative functions and the uniformity calculation in
Section~4 of the same paper. We give the affine reduction,
the moving-threshold argument, and the passage to weighted
prime labels explicitly.

\begin{theorem}[One prime from each anchor]
\label{thm:labels-joint-law}
For \(a\in\{1,3\}\), with the draws independent conditional on \(n\),
put
\[
 S_M=\frac{\log n}{L},\qquad
 X_M=\frac{\log P}{\log n},\qquad
 Y_M=\frac{\log Q}{\log n}.
\]
Then
\begin{equation}\label{labels:joint-cube}
 (S_M,X_M,Y_M)\ \Longrightarrow\
 \mathbf1_{[1,2]}(s)\,ds\otimes
 \mathbf1_{[0,1]}(x)\,dx\otimes
 \mathbf1_{[0,1]}(y)\,dy.
\end{equation}
This is weak convergence of logarithmic sizes. It does not assert
independence of the integer labels \(P,Q\), or convergence in total
variation of their discrete laws.
\end{theorem}

\subsection{The external input and the anchor \(3n+1\)}

For \(0<\alpha<1\), \(u\in[0,1]\), and \(x\to\infty\), define
\[
 g_{x,\alpha,u}(m)=u^{\omega_{>x^\alpha}(m)},\qquad
 \omega_{>y}(m)=\#\{p>y:p\mid m\},\qquad 0^0=1.
\]
These functions are multiplicative and take values in \([0,1]\).
Equations (4.5)--(4.8) of \cite{Teravainen} give a polynomial
\(A_\alpha(u)\) such that, for every residue \(c\) modulo a fixed
integer \(q\), including nonreduced residues,
\begin{equation}\label{labels:external-AP}
 \frac1x\sum_{\substack{x\le m\le2x\\m\equiv c\ (q)}}
 g_{x,\alpha,u}(m)\longrightarrow\frac{A_\alpha(u)}q.
\end{equation}
Theorem~1.4 there permits the real multiplicative functions to
depend on \(x\). When one factor is uniform in the residue classes
of every fixed modulus, its logarithmic correlation with the
other factor at a fixed nonzero shift, on \([x/\log x,x]\),
approaches the product of their means on \([x,2x]\).
Applying this with \(g_1=g_{x,\alpha,u}\) and
\(g_2=g_{x,\beta,v}\) gives
\begin{equation}\label{labels:external-correlation}
 \frac1{\log\log x}
 \sum_{x/\log x<m\le x}\frac{g_1(m)g_2(m+1)}m
 \longrightarrow A_\alpha(u)A_\beta(v).
\end{equation}

To obtain \(3n+1\), let
\(\chi_{0,3}(m)=\mathbf1_{3\nmid m}\).
The real multiplicative function \(g_1\chi_{0,3}\) has mean
\(\frac23A_\alpha(u)+o(1)\), by \eqref{labels:external-AP},
but is not uniform modulo three. We therefore use \(g_2\) as the
uniform factor, \(g_1\chi_{0,3}\) as the other factor, and shift
\(-1\). Changing the index and replacing \(1/(m+1)\) by \(1/m\)
costs \(o(1)\). The resulting limit is
\[
 \frac1{\log\log x}\sum_{x/\log x<m\le x}
 \frac{g_1(m)\chi_{0,3}(m)g_2(m+1)}m
 \longrightarrow\frac23A_\alpha(u)A_\beta(v).
\]
Subtract this from \eqref{labels:external-correlation}. The remaining
sum is over \(3\mid m\). For \(m=3n\), we have \(g_1(3n)=g_1(n)\)
once \(x^\alpha>3\); the factor \(1/3\) in the harmonic weight
cancels the factor \(1/3\) in the limit. Thus, for \(a=1\) and \(a=3\),
\begin{equation}\label{labels:affine-local-generating}
 \frac1{\log\log x}\sum_{x/(a\log x)<n\le x/a}
 \frac{g_{x,\alpha,u}(n)g_{x,\beta,v}(an+1)}n
 \longrightarrow A_\alpha(u)A_\beta(v).
\end{equation}
This proves the required affine case from the integer-shift theorem.

\subsection{Replacing fixed thresholds by thresholds relative to \(n\)}

On the interval in \eqref{labels:affine-local-generating}, changing
\(x^\alpha\) to \(n^\alpha\) can alter a count only when a prime in
\[
 \left[\left(\frac{x}{a\log x}\right)^\alpha,x^\alpha\right]
\]
divides the relevant anchor. Its normalized harmonic probability
is at most
\[
 C_a\sum_{(x/(a\log x))^\alpha\le p\le x^\alpha}\frac1p
 +O_a\left(\frac{x^\alpha}{[x/(a\log x)]\log\log x}\right)=o(1).
\]
Mertens' formula handles the first term, and \(\alpha<1\) handles
the second. Counting one residue class modulo \(p\) suffices for
either anchor; primes dividing \(a\) are absent from this band for
large \(x\). The same argument applies to \(\beta\).

Put
\[
 N_\alpha(n)=\omega_{>n^\alpha}(n),\qquad
 N_{\beta,a}(n)=\omega_{>n^\beta}(an+1).
\]
For fixed \(\alpha,\beta\), the degrees of
\(u^{N_\alpha(n)}v^{N_{\beta,a}(n)}\) are bounded uniformly for
large \(n\); any integer larger than \(2/\alpha+2/\beta\) is a
common bound. Evaluating at finitely many distinct values of
\(u,v\) and inverting the two Vandermonde matrices converts
\eqref{labels:affine-local-generating} into convergence of every
coefficient to the corresponding coefficient of
\(A_\alpha(u)A_\beta(v)\).

These local limits imply harmonic limits on \([2,X]\).
Writing \(y=x/a\), successively concatenate intervals
\([y/\log(ay),y]\) until reaching a fixed lower threshold \(Y\).
They cover \([Y,X]\) up to negligible endpoints. Above \(Y\),
every local error is small by the definition of the local limit,
and the total harmonic weight is \(\log X+O_Y(1)\).
The initial segment below \(Y\) disappears after normalization;
then let \(Y\to\infty\).

The marginal first moment equals \(\log(1/\alpha)\), since
\[
 \frac1x\sum_{x\le m\le2x}\omega_{>x^\alpha}(m)
 =\sum_{x^\alpha<p\le2x}\frac1p
   +O\left(\frac{\pi(2x)}x\right)
 =\log(1/\alpha)+o(1).
\]
Bounded degree identifies this moment with \(A_\alpha'(1)\).
The coefficient limits therefore imply
\begin{equation}\label{labels:count-cross-moment}
 \frac1{\log X}\sum_{2\le n\le X}
 \frac{N_\alpha(n)N_{\beta,a}(n)}n
 \longrightarrow\log(1/\alpha)\log(1/\beta).
\end{equation}
Subtracting the sums at \(X=M^s\) and \(X=M^t\) gives, for
\(1\le s<t\le2\), the limit
\((t-s)\log(1/\alpha)\log(1/\beta)\) on \([M^s,M^t)\)
after division by \(T_M\).

\subsection{From factor counts to the sampled labels}

Consider the counting measures of distinct prime factors
\[
 \nu_{0,n}=\sum_{p\mid n}\delta_{\log p/\log n},\qquad
 \nu_{1,n}=\sum_{q\mid an+1}\delta_{\log q/\log n}.
\]
Their tails are the preceding counts. Four differences of
\eqref{labels:count-cross-moment} show that the averaged measure
\(\nu_{0,n}\otimes\nu_{1,n}\), restricted to
\(S_M\in[s,t)\), converges on compact rectangles in \((0,1)^2\) to
\[
 (t-s)\frac{dx\,dy}{xy}.
\]
Away from zero, the numbers of factors are uniformly bounded.
Step-function approximation therefore permits multiplication by
\(xy\) and by an arbitrary bounded continuous test function.
After removing excess valuations, the conditional weight of a
prime pair is
\[
 \frac{\log p\log q}{\log n\log(an+1)}
 =xy\,\frac{\log n}{\log(an+1)}.
\]
The last ratio tends uniformly to one on \(I_M\), and
\eqref{replace:approxlaw} bounds the total cost of removing the
excess valuations by \(O_a(1/L)\).
Conditional independence is used precisely to multiply the two
sampling weights.

Each logarithmic marginal tends to the uniform law on \([0,1]\).
Thus the limiting upper bound for the mass within distance
\(\varepsilon\) of an endpoint, or outside the square, is
\(O(\varepsilon)\). Remove these edges, apply the preceding compact
argument, and let \(\varepsilon\downarrow0\).
Approximation first in the scale variable \(s\), then in
\((x,y)\), proves \eqref{labels:joint-cube}.

\subsection{Recognizing the whole reconstructible half}

\begin{corollary}[Confidence selection and separation]
\label{cor:labels-full-selection}
For the acceptance region \eqref{labels:acceptance},
\begin{align}
 \Prb(\widehat n_M=n,\mathcal A_M)&\longrightarrow\frac12,
 &\Prb(\widehat n_M\ne n,\mathcal A_M)&=O(1/L),
 \label{labels:half-selected}\\
 J_M:=\sum_{p,q}\min\{h(p,q),\ell(p,q)\}&\longrightarrow0.
 \label{labels:separation-proved}
\end{align}
Uniformly over deterministic signs \(W_M:I_M\to\{-1,1\}\),
\begin{equation}\label{labels:universal-three-quarters}
 \liminf_M\|\E[W_M(n)\mid P,Q]\|_1\ge\frac12,\qquad
 \liminf_M\sup_{\widehat W}\Prb(\widehat W=W_M(n))\ge\frac34.
\end{equation}
With termination bits, use the bit-agreement rule of
Theorem~\ref{thm:labels-confidence}. The selection and sign bounds then
hold for the enriched transcript. Its overlap, defined by summing the
minimum of the two subprobability masses over full transcripts, also
tends to zero.
\end{corollary}

\begin{proof}
The rejected part of \(G_M\) lies in
\[
 1<X_M+Y_M\le1+4\log L/L.
\]
For every fixed \(\varepsilon>0\), this strip eventually lies in
\(\{|x+y-1|\le\varepsilon\}\).
The joint limit \eqref{labels:joint-cube} puts no mass on the line
\(x+y=1\), so the rejected mass tends to zero.
Now \(\Prb(G_M)\to1/2\), while the false-acceptance probability
is at most \(100/L\). Moreover,
\[
 J_M\le\sum_{\mathcal A_M}\ell+\sum_{\mathcal A_M^c}h=o(1).
\]
The signed contribution on \(\mathcal A_M\) is bounded below by
\(\sum_{\mathcal A_M}(h-\ell)\), uniformly in \(W_M\).
The binary decision identity gives the sign bound. With bits, true
acceptance is unchanged and false acceptance can only decrease.
Splitting each pair by its bits can only decrease the overlap, since
\(\sum_b\min(h_b,\ell_b)\le\min(\sum_bh_b,\sum_b\ell_b)\).
The same sign rule therefore attains the stated lower bound.
\end{proof}

The constant \(3/4\) thus follows from the binary correlation
input after the affine reduction and the logarithmic weighting.
To identify the optimal success probability for a particular sign,
we must still estimate its signed mass outside the decoded region.

\section{The signed remainder beyond the universal guarantee}
\label{sec:labels-signed-reduction}

Retain the subprobability measures \(h,\ell\) from
Section~\ref{sec:labels-confidence}. For a deterministic sign
\(W_M:I_M\to\{-1,1\}\), define
\begin{align}
 b_{M,W}(p,q)
 &=\E\bigl[W_M(n)\mathbf1_{\{P=p,Q=q,PQ\le n\}}\bigr],
 \label{labels:low-signed-submeasure}\\
 \Lambda_M(W)&=\sum_{p,q}|b_{M,W}(p,q)|.
 \label{labels:lambda-residual}
\end{align}
Always \(|b_{M,W}(p,q)|\le\ell(p,q)\), so that
\(0\le\Lambda_M(W)\le\Prb(B_M)\).
The following finite inequality isolates the role of the overlap
between the two label submeasures.

\begin{proposition}[Uniform reduction of sign prediction]
\label{prop:labels-signed-reduction}
If
\begin{equation}\label{labels:separation-assumption}
 J_M:=\sum_{p,q}\min\{h(p,q),\ell(p,q)\}\longrightarrow0,
\end{equation}
then, uniformly over deterministic signs \(W_M\),
\begin{align}
 \bigl\|\E[W_M(n)\mid P,Q]\bigr\|_1
 &=\Prb(G_M)+\Lambda_M(W)+O(J_M),
 \label{labels:signed-norm-decomposition}\\
 \sup_{\widehat W}\Prb\{\widehat W=W_M(n)\}
 &=\frac34+\frac12\Lambda_M(W)+o(1).
 \label{labels:signed-optimum-decomposition}
\end{align}
The error in the first line lies between \(-2J_M\) and zero;
the \(o(1)\) in the second does not depend on \(W_M\).
The same formulas, with the same \(\Lambda_M(W)\), hold if the
two termination bits are included.
\end{proposition}

\begin{proof}
The compatible origin in \(G_M\) is unique. Its signed
contribution is \(W_M(z)h(p,q)\), and hence
\[
 \bigl\|\E[W_M(n)\mid P,Q]\bigr\|_1
 =\sum_{p,q}|W_M(z)h(p,q)+b_{M,W}(p,q)|.
\]
Choose \(W_M(z)\) arbitrarily when \(h(p,q)=0\).
For \(u\ge0\), \(|s|=1\), and \(b\in\mathbb R\),
\[
 0\le u+|b|-|su+b|\le2\min\{u,|b|\}.
\]
Apply this with \(u=h(p,q)\), \(s=W_M(z)\), and
\(b=b_{M,W}(p,q)\), use \(|b_{M,W}|\le\ell\), and sum.
The binary decision identity and
\(\Prb(G_M)=1/2+O_a(1/L)\) prove the second formula.

Both termination bits are zero on \(B_M\):
termination at the first anchor would require \(P=n\), and
termination at the second would require \(Q=an+1\);
either condition implies \(PQ>n\).
Thus the lower signed submeasure is simply assigned to the
extended transcript \((p,q,0,0)\), without a change of norm.
The upper mass carries bits determined by its unique origin.
Its overlap with the lower mass is no greater than \(J_M\),
so the same argument applies.
\end{proof}

The acceptance set gives the finite bound
\begin{equation}\label{labels:overlap-selector}
 J_M\le
 \sum_{(p,q)\in\mathcal A_M}\ell(p,q)
 +\sum_{(p,q)\notin\mathcal A_M}h(p,q).
\end{equation}
The first term is \(O(1/L)\), and the joint law makes the second
\(o(1)\), as proved in Corollary~\ref{cor:labels-full-selection}.
The unsigned separation is therefore already available; the
remaining problem for a prescribed sign is \(\Lambda_M(W)\).

\subsection{An exact remaining estimate for Liouville}

For \(W_M(n)=\lambda(n)\), the positive comparison
\eqref{replace:approxlaw} removes excess valuations and replaces
\(\log n\log(an+1)\) by \((\log n)^2\), at total cost \(O_a(1/L)\).
Since the \(\ell^1\)-norm is Lipschitz with constant one,
\begin{equation}\label{labels:liouville-absolute-progression}
 \Lambda_M(\lambda)
 =\frac1{T_M}\sum_{\substack{p,q\ \mathrm{prime}\\p\ne q,\ q\nmid a}}
 \log p\log q
 \left|\sum_{\substack{m\in I_M\\m\equiv z_a(p,q)\ (pq)\\pq\le m}}
       \frac{\lambda(m)}{m(\log m)^2}\right|+O_a(1/L).
\end{equation}
Writing \(m=pk\) and using \(\lambda(pk)=-\lambda(k)\) gives
\begin{equation}\label{labels:liouville-cofactor-progression}
 \Lambda_M(\lambda)
 =\frac1{T_M}\sum_{\substack{p,q\ \mathrm{prime}\\p\ne q,\ q\nmid a}}
 \frac{\log p\log q}{p}
 \left|\sum_{\substack{M/p\le k<M^2/p\\k\ge q\\
                        k\equiv-(ap)^{-1}\ (q)}}
       \frac{\lambda(k)}{k(\log(pk))^2}\right|+O_a(1/L).
\end{equation}
Only \(p<M^2\) and \(q<3M^2+1\) can contribute.
Consequently, the statement that the optimal success probability
for Liouville is \(3/4+o(1)\) is equivalent to
\begin{equation}\label{labels:missing-signed-estimate}
 \Lambda_M(\lambda)\longrightarrow0.
\end{equation}
This is a sum of absolute values of progression sums.
Cancellation only after a signed sum over the labels does not
suffice. The moduli and interval endpoints vary simultaneously.
The analogous reduction for \(\lambda(an+1)\), or for a product
of affine signs, uses the corresponding numerator in
\eqref{labels:liouville-absolute-progression}; it does not by itself
establish cancellation.

For example, \(W_M\equiv1\) gives
\(\Lambda_M(W_M)=\Prb(B_M)\) and perfect prediction.
Thus a universal lower bound for prediction need not be an
exact profile for an individual sign.

\subsection{The minimax value over deterministic signs}
\label{subsec:labels-minimax}

For \(W:I_M\to\{-1,1\}\), let
\[
 \mathfrak A_M(W)=\bigl\|\E[W(n)\mid P,Q]\bigr\|_1,\qquad
 \mathfrak S_M(W)=\sup_{\widehat W}\Prb\{\widehat W=W(n)\}
                 =\frac{1+\mathfrak A_M(W)}2.
\]
The decoder knows the sign function to be predicted. The
following infimum ranges over deterministic tables chosen before
\(n,P,Q\) are drawn; the table may depend on \(M\).

\begin{theorem}[Minimax optimality of the universal guarantee]
\label{thm:labels-minimax}
Under \eqref{labels:separation-assumption},
\begin{align}
 \inf_{W:I_M\to\{-1,1\}}\mathfrak A_M(W)&\longrightarrow\frac12,
 \label{labels:minimax-advantage}\\
 \inf_{W:I_M\to\{-1,1\}}\mathfrak S_M(W)&\longrightarrow\frac34.
 \label{labels:minimax-success}
\end{align}
The same limits hold with the termination bits observed.
\end{theorem}

\begin{proof}
Write \(o=(p,q)\) and
\[
 w_B(n,o)=\Prb\{n,(P,Q)=o,PQ\le n\}.
\]
Then \(\ell(o)=\sum_n w_B(n,o)\). Maximizing separately for
each transcript gives
\begin{equation}\label{labels:minimax-low-reconstruction}
 R_{B,M}:=\sum_o\max_{n\in I_M}w_B(n,o)
 =\sup_{\widehat n}\Prb\{\widehat n=n,B_M\}
 =O_a(1/L),
\end{equation}
where the last bound is \eqref{replace:lowsuccess} with budgets
\((1,1)\).

For the existence argument only, take independent fair signs
\((\varepsilon_n)_{n\in I_M}\). Vanishing cross terms and
Cauchy--Schwarz imply
\[
 \E_\varepsilon\left|\sum_n\varepsilon_n w_B(n,o)\right|
 \le\left(\sum_n w_B(n,o)^2\right)^{1/2}
 \le\left(\ell(o)\max_n w_B(n,o)\right)^{1/2}.
\]
Summing over \(o\) and applying Cauchy--Schwarz once more gives
\begin{equation}\label{labels:minimax-random-sign}
 \E_\varepsilon\Lambda_M(\varepsilon)
 \le\sqrt{\Prb(B_M)R_{B,M}}=O_a(L^{-1/2}).
\end{equation}
At least one deterministic sign table satisfies the same bound.
For every \(W\), the proof of
Proposition~\ref{prop:labels-signed-reduction} gives
\[
 \Prb(G_M)+\Lambda_M(W)-2J_M
 \le\mathfrak A_M(W)
 \le\Prb(G_M)+\Lambda_M(W).
\]
Therefore
\begin{equation}\label{labels:minimax-sandwich}
 \Prb(G_M)-2J_M
 \le\inf_W\mathfrak A_M(W)
 \le\Prb(G_M)+\sqrt{\Prb(B_M)R_{B,M}}.
\end{equation}
Now use \(\Prb(G_M)=1/2+O_a(1/L)\), \(J_M\to0\), and
\(R_{B,M}=O_a(1/L)\).
With termination bits, all lower mass still has bits \((0,0)\);
neither \(\Lambda_M(W)\) nor \(R_{B,M}\) changes, and the upper
and lower overlap can only decrease.
\end{proof}

This existence argument allows the minimizing table to change
with \(M\). It does not identify the value for Liouville.
Section~\ref{sec:phase-periodic} will give a fixed periodic sign
that attains the same minimax limit.

\section{Large-sieve cancellation on a region of mass \texorpdfstring{\(3/8\)}{3/8}}
\label{sec:disp-ls-transfer}

For a deterministic sign \(W\), write
\[
 \mathrm{Succ}^*_M(W)=\sup_{\widehat W}
       \Prb\{\widehat W=W(n)\},
\]
using the two prime labels, or their extension by termination bits
when specified. This section bounds the remainder for
\(\lambda(n)\) using the qualitative prime number theorem
\begin{equation}\label{disp:liouville-pnt-input}
 S(t):=\sum_{k\le t}\lambda(k)=o(t).
\end{equation}
For the second anchor we also use this cancellation in the residue
classes of the fixed modulus \(a\). Both follow, for example,
from the uniform Davenport estimate recalled after Lemma~1.4
of \cite{MRT}, by taking frequency zero and the rational
frequencies \(j/a\). No rate is required.

\subsection{An elementary additive large sieve}

We use \(e(t)=\exp(2\pi i t)\).

\begin{lemma}[Sampling at separated points]
\label{lem:disp-elementary-ls}
If \(0<\Delta\le1\) and the points of
\(\mathcal F\subset\mathbb R/\mathbb Z\) are separated modulo one
by at least \(\Delta\), then
\begin{equation}\label{disp:additive-ls-input}
 \sum_{\alpha\in\mathcal F}
   \left|\sum_{1\le k\le H}c_k e(k\alpha)\right|^2
 \le(\Delta^{-1}+4\pi H)\sum_{1\le k\le H}|c_k|^2.
\end{equation}
\end{lemma}

\begin{proof}
Let \(A(\theta)=\sum_{1\le k\le H}c_k e(k\theta)\) and
\(F(\theta)=|A(\theta)|^2\).
The arcs \(I_\alpha\), centred at \(\alpha\) and of length
\(\Delta\), are disjoint except possibly at endpoints.
The fundamental theorem of calculus, averaged over \(I_\alpha\),
gives
\[
 F(\alpha)\le\Delta^{-1}\int_{I_\alpha}F(\theta)\,d\theta
                       +\int_{I_\alpha}|F'(\theta)|\,d\theta.
\]
Sum and apply Parseval and Cauchy--Schwarz:
\[
 \sum_\alpha F(\alpha)
 \le\Delta^{-1}\|A\|_2^2+2\|A'\|_2\|A\|_2
 \le(\Delta^{-1}+4\pi H)\sum_k|c_k|^2.
\]
\end{proof}

\subsection{A maximal estimate in prime residue classes}

For a prime \(q\) and \(r\bmod q\), define
\[
 E_q(r,t)=\sum_{\substack{k\le t\\k\equiv r\ (q)}}\lambda(k)
             -\frac{S(t)}q,\qquad
 D_q(r;H)=\max_{0\le t\le H}|E_q(r,t)|.
\]
The centre is \(S(t)/q\), because all \(q\) residue classes,
including zero, are included.

\begin{lemma}[Maximal large sieve for residue classes]
\label{lem:disp-maximal-ls}
For \(H,Q\ge2\),
\begin{equation}\label{disp:maximal-ls}
 \sum_{\substack{Q\le q<2Q\\q\ \mathrm{prime}}}
 \sum_{r\bmod q}D_q(r;H)^2
 \ll(\log(2H))^2\left(\frac{H^2}{Q}+HQ\right).
\end{equation}
The same absolute implied constant works for arbitrary complex
coefficients \(|c_k|\le1\), with \(\lambda(k)\) replaced by
\(c_k\) and \(S(t)\) by \(\sum_{k\le t}c_k\).
\end{lemma}

\begin{proof}
We prove the general version. For an integer interval
\(J\subset[1,H]\), additive orthogonality gives
\[
 \sum_{r\bmod q}
 \left|\sum_{\substack{k\in J\\k\equiv r\ (q)}}c_k
       -\frac1q\sum_{k\in J}c_k\right|^2
 =\frac1q\sum_{b=1}^{q-1}
       \left|\sum_{k\in J}c_k e(bk/q)\right|^2.
\]
The fractions \(b/q\), for primes \(Q\le q<2Q\) and
\(1\le b<q\), are distinct, reduced, and separated modulo one
by at least \((4Q^2)^{-1}\). Applying
Lemma~\ref{lem:disp-elementary-ls} to \(c_k\mathbf1_J(k)\)
therefore yields
\begin{equation}\label{disp:interval-ls}
 \sum_{q\sim Q}\sum_{r\bmod q}
 \left|\sum_{\substack{k\in J\\k\equiv r\ (q)}}c_k
       -\frac1q\sum_{k\in J}c_k\right|^2
 \ll\left(\frac HQ+Q\right)|J|.
\end{equation}
Here and below a sum over \(q\sim Q\) is over prime \(q\).
Extend the coefficients by zero to a power of two
\(H_0\in[H,2H]\).
Every prefix \([1,t]\) is a disjoint union of at most
\(1+\log_2H_0\) canonical dyadic intervals.
Cauchy--Schwarz bounds the squared maximum by
\(O(\log(2H))\) times the sum of squared discrepancies over
all such intervals. At each level their useful lengths sum
to at most \(H\). Summing \eqref{disp:interval-ls} over the
\(O(\log(2H))\) levels proves the lemma.
\end{proof}

\subsection{Transferring the estimate to the sampled labels}

Fix \(0<\varepsilon<1/6\) and define the source event
\begin{equation}\label{disp:interior-event}
 \mathcal C_{\varepsilon,M}
 =\{n^\varepsilon\le P,Q,\quad Q\le n^{1/2-\varepsilon},
                         \quad PQ\le n^{1-\varepsilon}\}.
\end{equation}
This event is contained in \(B_M\). It need not be observable:
we use it to split a signed submeasure, rather than to define
a decoder. Put
\[
 \Lambda_{\varepsilon,M}^{\rm int}
 =\sum_{p,q}\left|
   \E[\lambda(n)\mathbf1_{\{P=p,Q=q\}}
                    \mathbf1_{\mathcal C_{\varepsilon,M}}]\right|.
\]

\begin{proposition}[Cancellation in the interior region]
\label{prop:disp-interior-cancellation}
For every fixed \(0<\varepsilon<1/6\),
\begin{equation}\label{disp:interior-cancellation}
 \Lambda_{\varepsilon,M}^{\rm int}\longrightarrow0.
\end{equation}
\end{proposition}

\begin{proof}
The positive-law comparison \eqref{replace:approxlaw} is uniform
for bounded tests of the origin and labels. It therefore remains
valid after restriction to \eqref{disp:interior-event}, at cost
\(O_a(1/L)\). We are left to bound
\begin{equation}\label{disp:interior-weighted-sum}
 \frac1{T_M}\sum_{\substack{p,q\ \mathrm{prime}\\p\ne q,\ q\nmid a}}
 \frac{\log p\log q}{p}
 \left|\sum_{\substack{M\le pk<M^2\\
                (pk,p,q)\in\mathcal C_{\varepsilon,M}\\
                k\equiv r_{p,q}\ (q)}}
       \frac{\lambda(k)}{k(\log(pk))^2}\right|,
 \qquad r_{p,q}=-(ap)^{-1}\pmod q.
\end{equation}
The sign from \(\lambda(pk)=-\lambda(k)\) disappears inside
the absolute value.

Partition the origin range into \(O(L)\) intervals
\([N,2N)\cap I_M\), with \(N=M2^j\). For fixed \(p,q\),
the restrictions are
\[
 n\le p^{1/\varepsilon},\quad n\le q^{1/\varepsilon},\quad
 n\ge q^{1/(1/2-\varepsilon)},\quad
 n\ge(pq)^{1/(1-\varepsilon)}.
\]
Their intersection with the block is an interval, possibly
empty. After \(n=pk\), denote the resulting interval by
\(J_{N,p,q}\).

Also split the prime sizes into \(p\in[P,2P)\) and
\(q\in[Q,2Q)\), with dyadic \(P,Q\), and put \(K=N/P\).
Then \(J_{N,p,q}\subset[K/2,2K]\).
The weight \(w_p(u)=1/(u(\log(pu))^2)\) is positive and
decreasing. Partial summation gives
\begin{equation}\label{disp:abel-centered}
 \left|\sum_{k\in J_{N,p,q}}w_p(k)
   \left(\lambda(k)\mathbf1_{k\equiv r_{p,q}\ (q)}
                          -\frac{\lambda(k)}q\right)\right|
 \ll\frac{D_q(r_{p,q};2K)}{KL^2}.
\end{equation}
Both endpoints may depend on \(p,q\).
For fixed \(q\), the residue \(r_{p,q}\) determines one
residue class of \(p\bmod q\), of multiplicity at most
\(1+P/Q\) in \([P,2P)\).
There are \(O(PQ)\) pairs. By Cauchy--Schwarz and
Lemma~\ref{lem:disp-maximal-ls},
\begin{equation}\label{disp:residue-multiplicity}
 \sum_{\substack{p\sim P,q\sim Q\\p\ne q,\ q\nmid a}}
 D_q(r_{p,q};2K)
 \ll\log(2K)
 \sqrt{PQ\left(1+\frac PQ\right)
                \left(\frac{K^2}Q+KQ\right)}.
\end{equation}
Using \(\log p,\log q\ll L\), \(T_M\asymp L\), and \(PK=N\),
the centred contribution of a size rectangle is bounded by
\begin{align}
 \frac{C\log(2K)}{T_MN}
 \sqrt{PQ\left(1+\frac PQ\right)
                \left(\frac{K^2}Q+KQ\right)}
 &\ll\sqrt{\frac1P+\frac1Q+\frac{Q^2}N+\frac QK}.
 \label{disp:rectangle-ratio}
\end{align}
The identity behind this bound is
\[
 \frac{PQ(1+P/Q)(K^2/Q+KQ)}{(PK)^2}
 =\frac1P+\frac1Q+\frac{Q^2}{PK}+\frac QK.
\]
Whenever the rectangle contains an admissible triple,
\[
 P,Q\gg_\varepsilon N^\varepsilon,\qquad
 Q\ll_\varepsilon N^{1/2-\varepsilon},\qquad
 PQ\ll_\varepsilon N^{1-\varepsilon}.
\]
The bound \eqref{disp:rectangle-ratio} is therefore
\(O_\varepsilon(N^{-\varepsilon/2})\). There are \(O(L^3)\)
triples of blocks \((N,P,Q)\), so their total centred contribution is
\begin{equation}\label{disp:centered-total}
 O_\varepsilon(M^{-\varepsilon/2}L^3)=o(1).
\end{equation}

For the mean term \(S(t)/q\), sum directly within each origin
block before splitting the prime sizes. If \(J_{N,p,q}\ne\varnothing\),
then \(p\le(2N)^{1-2\varepsilon}\), and therefore
\(X=N/p\gg_\varepsilon N^{2\varepsilon}\).
Set
\[
 \eta_\varepsilon(M)=
 \sup_{X\ge c_\varepsilon M^{2\varepsilon}}
      \frac1X\max_{0\le t\le2X}|S(t)|.
\]
By \eqref{disp:liouville-pnt-input},
\(\eta_\varepsilon(M)\to0\). Partial summation now gives
\[
 \frac1q\left|
 \sum_{k\in J_{N,p,q}}\frac{\lambda(k)}{k(\log(pk))^2}
 \right|\ll\frac{\eta_\varepsilon(M)}{qL^2}.
\]
Chebyshev's estimate and partial summation imply
\(\sum_{p\le z}(\log p)/p\ll\log(2z)\).
Extending to all primes \(p,q\le2N\), the mean contribution
of the block is thus at most
\[
 \frac{C\eta_\varepsilon(M)}{T_ML^2}
 \left(\sum_{p\le2N}\frac{\log p}p\right)
 \left(\sum_{q\le2N}\frac{\log q}q\right)
 \ll\frac{\eta_\varepsilon(M)}L.
\]
Summing the \(O(L)\) blocks proves, more precisely,
\[
 \Lambda_{\varepsilon,M}^{\rm int}
 \ll_{a,\varepsilon}
 L^{-1}+M^{-\varepsilon/2}L^3+\eta_\varepsilon(M)=o(1).
\]
\end{proof}

\subsection{The first upper bound for Liouville prediction}

\begin{corollary}
\label{cor:disp-liouville-upper-13-16}
For one exact prime label from each anchor,
\begin{equation}\label{disp:lambda-upper-eighth}
 \limsup_{M\to\infty}\Lambda_M(\lambda)\le\frac18.
\end{equation}
Consequently, with or without termination bits,
\begin{equation}\label{disp:prediction-13-16}
 \frac34\le\liminf_M\mathrm{Succ}^*_M(\lambda)
 \le\limsup_M\mathrm{Succ}^*_M(\lambda)\le\frac{13}{16}.
\end{equation}
\end{corollary}

\begin{proof}
Split the lower signed submeasure on
\(\mathcal C_{\varepsilon,M}\) and its complement:
\[
 \Lambda_M(\lambda)\le\Lambda_{\varepsilon,M}^{\rm int}
                 +\Prb(B_M\setminus\mathcal C_{\varepsilon,M}).
\]
In logarithmic coordinates the interior region is
\[
 \Omega_\varepsilon
 =\{x,y\ge\varepsilon,\ y\le1/2-\varepsilon,\
                                 x+y\le1-\varepsilon\}.
\]
It has a null boundary and area
\[
 |\Omega_\varepsilon|
 =\int_\varepsilon^{1/2-\varepsilon}(1-2\varepsilon-y)\,dy
 =\frac38-\frac52\varepsilon+4\varepsilon^2.
\]
The joint law and \(\Prb(B_M)\to1/2\) give
\[
 \limsup_M\Lambda_M(\lambda)
 \le\frac18+\frac52\varepsilon-4\varepsilon^2.
\]
First take \(M\to\infty\) for fixed \(\varepsilon\), then
\(\varepsilon\downarrow0\), and use
Proposition~\ref{prop:labels-signed-reduction}.
\end{proof}

\subsection{Prediction at the second anchor}

\begin{corollary}
\label{cor:disp-affine-sign-13-16}
For \(a\in\{1,3\}\), both
\eqref{disp:lambda-upper-eighth} and
\eqref{disp:prediction-13-16} hold with \(\lambda(n)\)
replaced by \(\lambda(an+1)\).
\end{corollary}

\begin{proof}
Use the transposed region
\begin{equation}\label{disp:affine-interior-event}
 \mathcal C'_{\varepsilon,M}
 =\{n^\varepsilon\le P,Q,\quad P\le n^{1/2-\varepsilon},
                              \quad PQ\le n^{1-\varepsilon}\}.
\end{equation}
Writing \(an+1=qk\) gives \(n=(qk-1)/a\),
\(\lambda(an+1)=-\lambda(k)\), and \(qk\equiv1\pmod{ap}\).
For large \(M\), \(p>a\) on this region, so the congruence is
equivalent to the two conditions
\begin{equation}\label{disp:affine-congruences}
 k\equiv q^{-1}\pmod p,\qquad k\equiv q^{-1}\pmod a.
\end{equation}
For each reduced class \(s\bmod a\), set
\[
 c_s(k)=\lambda(k)\mathbf1_{\{k\equiv s\ (a)\}},\qquad
 S_s(t)=\sum_{k\le t}c_s(k).
\]
The Davenport estimate cited above gives
\begin{equation}\label{disp:fixed-class-pnt}
 S_s(t)=o(t)\qquad(s\bmod a\ \hbox{fixed}),
\end{equation}
because
\[
 S_s(t)=\frac1a\sum_{j=0}^{a-1}e(-js/a)
                  \sum_{k\le t}\lambda(k)e(jk/a).
\]
For a given \(q\), use \(s=q^{-1}\bmod a\).
There are only finitely many such classes.

On an origin block \(N\le n<2N\), with \(p\sim P\), \(q\sim Q\),
and \(K=N/Q\), the allowed \(k\)'s form an interval in
\([c_aK,C_aK]\). The exact transformed weight in the simplified
law is
\[
 v_q(k)=\frac1{((qk-1)/a)(\log((qk-1)/a))^2},
\]
positive and decreasing, with maximum and total variation
\(O_a(1/(NL^2))\).
Apply Lemma~\ref{lem:disp-maximal-ls} to \(c_s(k)\), now with
prime modulus \(p\) and centre \(S_s(t)/p\).
For fixed \(p\), each residue \(q^{-1}\bmod p\) has multiplicity
at most \(1+Q/P\). Restricting \(q\) modulo \(a\) cannot
increase it. Abel summation and Cauchy--Schwarz give a centred
contribution at most
\[
 \frac{C_a\log(2K)}{T_MN}
 \sqrt{PQ\left(1+\frac QP\right)
                \left(\frac{K^2}P+KP\right)}
 \ll_a\sqrt{\frac1P+\frac1Q+\frac{P^2}N+\frac PK}.
\]
Here \(P,Q\gg N^\varepsilon\),
\(P^2/N\ll N^{-2\varepsilon}\), and
\(P/K=PQ/N\ll N^{-\varepsilon}\).
The total is again \(O_{a,\varepsilon}(M^{-\varepsilon/2}L^3)\).

For the mean term, \(q\le n^{1-2\varepsilon}\), so
\(N/q\gg N^{2\varepsilon}\). Define the analogue of
\(\eta_\varepsilon(M)\) using
\(\max_{s\bmod a}|S_s(t)|\), \(t\le C_aX\).
It tends to zero by \eqref{disp:fixed-class-pnt}.
For each pair, partial summation gives a mean term
\(O_a(\eta_\varepsilon(M)/(pqL^2))\), before multiplication
by \(\log p\log q/T_M\): the weight is \(O_a(1/(NL^2))\),
the prefix mean is \(o(N/q)\), and the centre contributes \(1/p\).
The two prime-weight sums then give
\(O_a(\eta_\varepsilon(M))\) over all origin blocks.
The law comparison adds \(O_a(1/L)\).
The region therefore has signed norm \(o(1)\); its limiting
domain is the transpose of \(\Omega_\varepsilon\), with the
same area. The preceding argument proves the claim.
\end{proof}

For \(\lambda(n)\), the untreated lower region is
\(\{y>1/2,\ x+y<1\}\), of area \(1/8\).
For \(\lambda(an+1)\), it is the transpose.
These two cancellations concern different signs; combining
their regions would not cancel the lower measure for either
one of the signs.

\section{A further gain from smooth cofactors}
\label{sec:disp-smooth-gain}

The preceding large sieve leaves the region
\(\log Q/\log n>1/2\). A distribution theorem for multiplicative
functions on smooth numbers cancels an additional part of this
region. Its mass is strictly positive, although we do not assign
it a numerical value.

\subsection{The distribution theorem and its prime-modulus form}

Let \(P^+(m)\) be the largest prime factor of \(m\), with
\(P^+(1)=1\), and write
\(S(X,Y)=\{m\le X:P^+(m)\le Y\}\).
Theorem~2.2 of Drappeau--Granville--Shao
\cite{DrappeauGranvilleShao} states that, for every
\(\epsilon_0>0\), there are \(C,\delta>0\) such that
\begin{equation}\label{disp:dgs-input}
 \sum_{\substack{q\le X^{3/5-\epsilon_0}\\(q,a_1a_2)=1}}
 \left|\sum_{m\in S(X,Y)}
 f(m)u_D(m\overline{a_1}a_2;q)\right|
 \ll_{\epsilon_0}D^{-1/2}X(\log X)^{10},
\end{equation}
uniformly for
\[
 1\le D\le X^\delta,\qquad
 (\log X)^C\le Y\le X^\delta,\qquad
 0<|a_1|,|a_2|\le X^\delta.
\]
Here an overline denotes a modular inverse, and
\[
 u_D(v;q)=\mathbf1_{v\equiv1\ (q)}
 -\frac1{\varphi(q)}
   \sum_{\substack{\chi\bmod q\\\operatorname{cond}(\chi)\le D}}
        \chi(v).
\]
The theorem applies to the class \(\mathcal C\) of multiplicative
functions whose logarithmic-derivative coefficients are bounded
in modulus by those of \(-\zeta'/\zeta\).
In particular it applies to every completely multiplicative
function of modulus at most one, including \(1\) and \(\lambda\).

If \(q\) is prime and \(q>\max(D,Y)\), the only character modulo
\(q\) of conductor at most \(D\) is the principal character,
and every \(m\in S(X,Y)\) is coprime to \(q\).
Thus the correction term becomes exactly
\[
 \frac1{q-1}\sum_{m\in S(X,Y)}f(m).
\]
This prime-modulus specialization is unconditional.

Pascadi's later distribution theorem
\cite[Theorem~1.7]{Pascadi}, in the published numbering,
reaches moduli of size \(X^{66/107-\epsilon_0}\) for
1-bounded completely multiplicative functions supported on
\(Y\)-smooth integers, under its Siegel--Walfisz criterion.
For its associated constant \(\delta_{\rm P}>0\), the range includes
\(\exp(\sqrt{\log X\log\log X})\le Y\le X^{\delta_{\rm P}}\) and
rational classes with \(0<|a_i|\le X^{\delta_{\rm P}}\);
the summed error has arbitrary logarithmic saving relative
to the smooth-number count. The conductor-truncated input
is Theorem~4.2 of that paper. We use
\eqref{disp:dgs-input}, whose short-conductor subtraction
specializes directly as above. Improving the gain by the later
theorem requires checking the conductor terms, the uniformity
in the smoothness threshold and rational classes, and the
fixed-character twists at the second anchor. That additional
transfer is not used in the bounds below.

Fix \(\epsilon_0=1/100\), decrease the admissible \(\delta\)
in \eqref{disp:dgs-input}
if necessary so that \(0<\delta\le1/100\), and set
\begin{equation}\label{disp:smooth-eta}
 \eta=\delta/10,\qquad c=51/100,\qquad d=11/20.
\end{equation}
Then \(d-c=1/25\).
For an origin block \(N\le n<bN\), \(1<b\le2\), put
\[
 \mathcal P_N=\{p\ \mathrm{prime}:N^\eta<p\le N^{2\eta}\},
 \quad
 \mathcal Q_N=\{q\ \mathrm{prime}:N^c<q\le N^d\},
 \quad Y=N^{2\eta}.
\]
For \(p\in\mathcal P_N\), write \(K=N/p\) and
\(r_{p,q}=-(ap)^{-1}\bmod q\).
Uniformly for \(t\in[K,2K]\), once \(N\) is large,
\[
 ap\le t^\delta,\quad
 (\log t)^C\le Y\le t^\delta,\quad
 q\le t^{59/100},\quad q>\max(Y,t^{\delta/2}).
\]
Indeed, \(\eta\le10^{-3}\),
\(2\eta<\delta(1-2\eta)\), and
\(d<(59/100)(1-2\eta)\).
Apply \eqref{disp:dgs-input} with
\(a_1=-1\), \(a_2=ap\), and \(D=t^{\delta/2}\).
For \(f=1,\lambda\), this gives
\begin{equation}\label{disp:dgs-specialized}
 \sum_{q\in\mathcal Q_N}|E_{p,q,f}(t)|
 \ll t^{1-\delta/4}(\log t)^{10},
\end{equation}
where
\[
 E_{p,q,f}(t)=
 \sum_{\substack{k\le t\\P^+(k)\le Y\\k\equiv r_{p,q}\ (q)}}f(k)
 -\frac1{q-1}\sum_{\substack{k\le t\\P^+(k)\le Y}}f(k).
\]
The constant is independent of \(p,t,N\) and
\(a\in\{1,3\}\). In these ranges \(q>p\) and \(q\nmid a\).

\subsection{The mean of the smoothly truncated Liouville function}

The mean of \(\lambda\) on all integers does not directly give
its mean after a smoothness restriction. The next convolution
argument supplies that implication.

\begin{lemma}[A fixed-power smoothness threshold]
\label{lem:disp-smooth-liouville-mean}
For each fixed \(0<\theta\le1\),
\begin{equation}\label{disp:smooth-liouville-mean}
 \sup_{X^\theta\le Y\le X}
 \frac1X\left|\sum_{\substack{k\le X\\P^+(k)\le Y}}\lambda(k)\right|
 \longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
The function
\(\lambda_Y(k)=\lambda(k)\mathbf1_{P^+(k)\le Y}\)
is completely multiplicative. Put
\[
 h_Y(d)=\mu(d)^2\mathbf1_{\{p\mid d\ \Longrightarrow\ p>Y\}}.
\]
A check at prime powers gives the exact identity
\begin{equation}\label{disp:smooth-convolution}
 \lambda_Y=\lambda*h_Y.
\end{equation}
Let \(S_\lambda(u)=\sum_{k\le u}\lambda(k)\).
For fixed \(H\ge2\), the convolution implies
\[
 \frac1X\left|\sum_{k\le X}\lambda_Y(k)\right|
 \le\left(\sup_{u\ge H}\frac{|S_\lambda(u)|}{u}\right)
        \sum_{d\le X}\frac{h_Y(d)}d
      +\sum_{X/H<d\le X}\frac{h_Y(d)}d.
\]
Mertens' formula gives, uniformly for \(Y\ge X^\theta\),
\[
 \sum_{d\le X}\frac{h_Y(d)}d
 \le\prod_{Y<p\le X}(1+1/p)\ll_\theta1.
\]
Fix an integer \(B\ge2\). Once \(Y>B\), every contributing
\(d\) is coprime to \(\prod_{p\le B}p\), so
\[
 \sum_{X/H<d\le X}\frac{h_Y(d)}d
 \le\frac HX\#\{d\le X:(d,\prod_{p\le B}p)=1\}
 \le H\prod_{p\le B}(1-1/p)+o_{B,H}(1).
\]
For fixed \(H\), take \(X\to\infty\), then \(B\to\infty\).
Finally let \(H\to\infty\) and use \(S_\lambda(u)=o(u)\).
Every bound was uniform in \(X^\theta\le Y\le X\).
\end{proof}

\subsection{The smooth event and its mass}

Partition \(I_M\) into disjoint blocks
\([N_j,b_jN_j)\), where \(N_j=M2^j\) and \(1<b_j\le2\).
Only the final block may have \(b_j<2\).
Define
\begin{equation}\label{disp:smooth-event}
 \mathcal F_M=\bigcup_j
 \left\{N_j\le n<b_jN_j,\quad
 P\in\mathcal P_{N_j},\quad Q\in\mathcal Q_{N_j},\quad
 P^+(n/P)\le N_j^{2\eta}\right\}.
\end{equation}
For large \(M\),
\(\mathcal F_M\subset\{PQ\le n,\ Q>\sqrt n\}\):
indeed \(PQ\le N_j^{2\eta+d}<N_j\le n\) and
\(Q>N_j^c>\sqrt{2N_j}\ge\sqrt n\).
As before, this source event is used only to split a signed
measure; it need not be observable from the labels.

\begin{proposition}[The smooth submeasure]
\label{prop:disp-smooth-submeasure}
For \(\eta\) fixed by \eqref{disp:smooth-eta},
\begin{align}
 \sum_{p,q}\left|\E[\lambda(n)\mathbf1_{\{P=p,Q=q\}}
                    \mathbf1_{\mathcal F_M}]\right|&=o(1),
 \label{disp:smooth-signed-zero}\\
 \Prb(\mathcal F_M)&\longrightarrow
 \gamma_\eta:=\frac1{25}
 \int_\eta^{2\eta}\rho\left(\frac{1-x}{2\eta}\right)\,dx>0.
 \label{disp:smooth-mass}
\end{align}
Here \(\rho\) is the Dickman function:
\(\rho(u)=1\) for \(0\le u\le1\), and
\(u\rho'(u)=-\rho(u-1)\) for \(u>1\).
\end{proposition}

\begin{proof}
Apply \eqref{replace:approxlaw} after restricting to
\(\mathcal F_M\), at cost \(O_a(1/L)\).
On a block \([N,bN)\), with \(K=N/p\), the resulting sum is
\[
 \frac1{T_M}\sum_{p\in\mathcal P_N}\frac{\log p}{p}
 \sum_{q\in\mathcal Q_N}\log q
 \sum_{\substack{K\le k<bK\\P^+(k)\le Y\\k\equiv r_{p,q}\ (q)}}
       \frac{f(k)}{k(\log(pk))^2}.
\]
For the signed norm take \(f=\lambda\), insert absolute values
around the inner sum, and use the triangle inequality over
origin blocks. For the mass take \(f=1\).
The factor \(\lambda(p)=-1\) has no effect on the signed norm.

For \(w_p(t)=1/(t(\log(pt))^2)\),
\[
 \sup_{K\le t\le2K}w_p(t)
 +\int_K^{2K}|w_p'(t)|\,dt
 \ll\frac1{K(\log N)^2}.
\]
Partial summation using \eqref{disp:dgs-specialized} before the
sum over \(p\) shows that replacing every progression sum by
its principal term costs at most
\[
 O\left(\frac1{T_M}\sum_{p\in\mathcal P_N}\frac{\log p}{p}
           K^{-\delta/4}(\log N)^9\right)
 =O\left(\frac{N^{-(1-2\eta)\delta/4}(\log N)^{10}}{T_M}\right).
\]
Its sum over the origin blocks is \(o(1)\).
The estimate is used with
\(\sum_q|E_{p,q,f}(t)|\) inside the Abel integral;
it does not require a simultaneous maximum over all \(t\).

For \(f=\lambda\), Lemma~\ref{lem:disp-smooth-liouville-mean}
and another partial summation give
\[
 \sum_{\substack{K\le k<bK\\P^+(k)\le Y}}
       \frac{\lambda(k)}{k(\log(pk))^2}
 =o((\log N)^{-2}),
\]
uniformly in \(p\) and \(b\in[1,2]\), since
\(Y\ge(2K)^\eta\) for large \(N\).
Both prime-weight sums
\[
 \sum_{p\in\mathcal P_N}\frac{\log p}{p},\qquad
 \sum_{q\in\mathcal Q_N}\frac{\log q}{q-1}
\]
are \(O(\log N)\). The signed principal term is therefore
\(o(1/T_M)\) per block, uniformly for \(N\ge M\).
There are \(O(\log M)\) blocks and \(T_M\sim\log M\),
which proves \eqref{disp:smooth-signed-zero}.

For \(f=1\), the Dickman--de Bruijn estimate
\cite[Section~1, p.~51, equations~(1.1)--(1.4)]{deBruijn},
\[
 \Psi(X,Y)=X\rho(\log X/\log Y)+o(X),
\]
is uniform when the quotient stays in a fixed compact subset
of \((0,\infty)\). Here \(\rho\) is defined by equation~(1.2)
of that paper. The compact uniformity follows from combining
its estimates~(1.3) and~(1.4): after division by \(X\), their
errors are bounded by a constant depending on the compact set
times \(R(Y)+1/\log Y+1/X\), where \(R(Y)\to0\).
The proof of~(1.4) is in Section~4 of \cite{deBruijn}.
Partial summation gives, uniformly in \(b\in[1,2]\),
\[
 \sum_{\substack{K\le k<bK\\P^+(k)\le Y}}
       \frac1{k(\log(pk))^2}
 =\frac{\log b}{(\log N)^2}
   \rho\left(\frac{1-\log p/\log N}{2\eta}\right)
   +o((\log N)^{-2}).
\]
Mertens' formula and Stieltjes summation in \(x=\log p/\log N\)
then yield
\begin{align*}
 \sum_{q\in\mathcal Q_N}\frac{\log q}{q-1}
 &=\frac{\log N}{25}+O(1),\\
 \sum_{p\in\mathcal P_N}\frac{\log p}{p}
  \rho\left(\frac{1-\log p/\log N}{2\eta}\right)
 &=\log N\int_\eta^{2\eta}
       \rho\left(\frac{1-x}{2\eta}\right)\,dx+o(\log N).
\end{align*}
The block mass is
\((\log b)\gamma_\eta/T_M+o(1/T_M)\).
Since \(\sum_j\log b_j=\log M\), this proves
\eqref{disp:smooth-mass}. Positivity follows from
\(\rho(u)>0\) for every finite \(u\).
\end{proof}

\subsection{A strict upper bound and an exact localization}

\begin{corollary}[A strict improvement on \(13/16\)]
\label{cor:disp-strict-smooth-gain}
We have
\begin{equation}\label{disp:strict-lambda-bound}
 \limsup_M\Lambda_M(\lambda)\le\frac18-\gamma_\eta,
\end{equation}
and hence
\begin{equation}\label{disp:strict-prediction-bound}
 \frac34\le\liminf_M\mathrm{Succ}^*_M(\lambda)
 \le\limsup_M\mathrm{Succ}^*_M(\lambda)
 \le\frac{13}{16}-\frac{\gamma_\eta}{2}<\frac{13}{16}.
\end{equation}
\end{corollary}

\begin{proof}
The smooth event and \(\mathcal C_{\varepsilon,M}\) are disjoint
for large \(M\): the former has \(Q>\sqrt n\), the latter
\(Q\le n^{1/2-\varepsilon}\).
Their signed norms tend to zero, while their limiting masses
are respectively \(\gamma_\eta\) and
\(|\Omega_\varepsilon|\).
The triangle inequality bounds the remaining signed norm by
\(\Prb(B_M\setminus(\mathcal C_{\varepsilon,M}\cup\mathcal F_M))\).
Take \(M\to\infty\), then \(\varepsilon\downarrow0\), and use
\eqref{labels:signed-optimum-decomposition}.
\end{proof}

For any source event \(E\), write
\[
 b_E(p,q)=\E[\lambda(n)\mathbf1_{\{P=p,Q=q\}}\mathbf1_E],
 \qquad\|b_E\|_1=\sum_{p,q}|b_E(p,q)|.
\]
Define
\begin{equation}\label{disp:residual-events}
 \mathcal D_M=\{PQ\le n,\ Q>\sqrt n\},\qquad
 \mathfrak R_M=\mathcal D_M\setminus\mathcal F_M.
\end{equation}
The symbol \(\mathfrak R_M\) denotes an event, distinct from
the reconstruction probabilities \(\mathcal R_M\).

\begin{proposition}[Localization up to \(o(1)\)]
\label{prop:disp-residual-localization}
The signed remainder satisfies
\begin{align}
 \|b_{B_M\setminus\mathcal D_M}\|_1&\longrightarrow0,
 \label{disp:lower-half-zero}\\
 \Lambda_M(\lambda)&=\|b_{\mathfrak R_M}\|_1+o(1),
 \label{disp:exact-residual-localization}\\
 \Prb(\mathfrak R_M)&\longrightarrow\frac18-\gamma_\eta.
 \label{disp:localized-residual-mass}
\end{align}
Consequently,
\begin{equation}\label{disp:localized-optimal-success}
 \mathrm{Succ}^*_M(\lambda)
 =\frac34+\frac12\|b_{\mathfrak R_M}\|_1+o(1).
\end{equation}
\end{proposition}

\begin{proof}
The region \(\mathcal C_{\varepsilon,M}\) is contained in
\(B_M\setminus\mathcal D_M\), and
\[
 \|b_{B_M\setminus\mathcal D_M}\|_1
 \le\Lambda_{\varepsilon,M}^{\rm int}
  +\Prb((B_M\setminus\mathcal D_M)
                         \setminus\mathcal C_{\varepsilon,M}).
\]
The first term tends to zero, while the limiting mass in the
second is \(3/8-|\Omega_\varepsilon|\).
Letting \(\varepsilon\downarrow0\) proves
\eqref{disp:lower-half-zero}.
The disjoint decomposition
\[
 B_M=(B_M\setminus\mathcal D_M)
       \mathbin{\dot\cup}\mathcal F_M
       \mathbin{\dot\cup}\mathfrak R_M
\]
and the reverse triangle inequality give
\[
 |\Lambda_M(\lambda)-\|b_{\mathfrak R_M}\|_1|
 \le\|b_{B_M\setminus\mathcal D_M}\|_1
      +\|b_{\mathcal F_M}\|_1=o(1).
\]
Finally, \(\Prb(\mathcal D_M)\to1/8\) and
\(\Prb(\mathcal F_M)\to\gamma_\eta\).
\end{proof}

The limiting mass of \(\mathfrak R_M\) bounds its signed norm;
it is not a formula for that norm.
The external theorem supplies an admissible \(\delta>0\),
but no particular numerical value is extracted here.
The constant \(\gamma_\eta\) is nevertheless positive, with
\[
 \gamma_\eta\ge\frac{\eta}{25}
       \rho\left(\frac{1-\eta}{2\eta}\right)>0.
\]
The transfer to the second anchor requires its own fixed-modulus
constraint and its own weights; we establish it next.

\subsection{From prediction advantage to binary information}
\label{subsec:disp-entropie-binaire}

The comparison between Bayes error and conditional entropy
is classical; see Hellman--Raviv \cite{HellmanRaviv}.
We give the elementary binary argument in the form needed
for our observable confidence region.
Entropies and mutual informations are in nats. Division by
\(\log2\) converts them to bits. Let
\[
 h(u)=-u\log u-(1-u)\log(1-u),\qquad 0\log0=0.
\]

\begin{proposition}[Binary information bounds]
\label{prop:disp-entropie-binaire}
Let \(Z_M\in\{-1,1\}\) be a deterministic sign of the origin,
and let \(\mathsf T_M\) be the observed transcript. Suppose
\(\E Z_M=o(1)\), and suppose there is a
\(\mathsf T_M\)-measurable event \(A_M\) of probability
\(1/2+o(1)\) and a predictor \(\widehat Z_M(\mathsf T_M)\)
such that
\(\Prb(A_M,\widehat Z_M\ne Z_M)=o(1)\).
If, for a fixed \(0\le\beta\le1/2\),
\[
 \|\E[Z_M\mid\mathsf T_M]\|_1\le\frac12+\beta+o(1),
\]
then
\begin{align}
 \left(\frac12-\beta\right)\log2-o(1)
 &\le H(Z_M\mid\mathsf T_M)
 \le\frac12\log2+o(1),\label{disp:entropy-general}\\
 \frac12\log2-o(1)
 &\le I(Z_M;\mathsf T_M)
 \le\left(\frac12+\beta\right)\log2+o(1).
 \label{disp:information-general}
\end{align}
Existence of limits is not assumed.
\end{proposition}

\begin{proof}
Set \(m_M=\E[Z_M\mid\mathsf T_M]\).
Concavity of \(h\) on the two halves of \([0,1]\) gives
\[
 h\left(\frac{1+t}{2}\right)\ge(1-|t|)\log2
 \qquad(-1\le t\le1).
\]
Hence
\[
 H(Z_M\mid\mathsf T_M)
 =\E h((1+m_M)/2)
 \ge(1-\E|m_M|)\log2.
\]
For the other direction, let
\(E_M=\mathbf1_{\{\widehat Z_M\ne Z_M\}}\).
Given the transcript, this error bit determines \(Z_M\).
On \(A_M\), its conditional error probability is
\(e_M=\Prb(E_M=1\mid A_M)=o(1)\).
Since \(A_M\) is observable,
\[
 H(Z_M\mid\mathsf T_M)
 \le\Prb(A_M)h(e_M)+\Prb(A_M^c)\log2
 =\frac12\log2+o(1).
\]
The marginal mean hypothesis gives
\(H(Z_M)=\log2+o(1)\). Subtracting the conditional entropy
bounds proves the mutual information bounds.
\end{proof}

For \(\lambda(n)\), marginal balance follows from the prime
number theorem and partial summation on \(I_M\).
For \(\lambda(an+1)\), use the fixed class \(1\bmod a\).
Corollary~\ref{cor:labels-full-selection} supplies the observable
half on which either sign is recovered with error \(o(1)\).
Taking \(\beta=1/8\) gives, for either sign \(Z_M\),
\[
 \frac38\le\liminf_M\frac{H(Z_M\mid\mathsf T_M)}{\log2}
 \le\limsup_M\frac{H(Z_M\mid\mathsf T_M)}{\log2}\le\frac12,
\]
and
\[
 \frac12\le\liminf_M\frac{I(Z_M;\mathsf T_M)}{\log2}
 \le\limsup_M\frac{I(Z_M;\mathsf T_M)}{\log2}\le\frac58.
\]
For \(\lambda(n)\), the smooth improvement permits
\(\beta=1/8-\gamma_\eta\), so
\begin{equation}\label{disp:binary-strict-gain}
 \liminf_M\frac{H(\lambda(n)\mid\mathsf T_M)}{\log2}
 \ge\frac38+\gamma_\eta,\qquad
 \limsup_M\frac{I(\lambda(n);\mathsf T_M)}{\log2}
 \le\frac58-\gamma_\eta.
\end{equation}
All these bounds remain valid with the termination bits,
because the signed reduction retains the same lower remainder.

\section{The smooth gain at the second anchor}
\label{sec:phase-second-smooth}

We keep the parameters \(\delta,\eta,c,d\) from
\eqref{disp:smooth-eta}. To obtain the same positive gain for
\(\lambda(an+1)\), the congruence modulo \(a\) must be handled
before transferring the observation weights.

\subsection{Smooth truncation of a completely multiplicative function}

The convolution argument has a general form that will also
apply to character twists.

\begin{lemma}[Preservation of mean zero under smooth truncation]
\label{lem:phase-cm-smooth-zero}
Let \(f:\mathbb N\to\mathbb C\) be a fixed completely
multiplicative function satisfying \(f(1)=1\), \(|f(n)|\le1\),
and
\[
 S_f(X):=\sum_{n\le X}f(n)=o(X).
\]
For every fixed \(0<\theta\le1\),
\begin{equation}\label{phase:cm-smooth-zero}
 \sup_{X^\theta\le Y\le X}
 \frac1X\left|\sum_{\substack{n\le X\\P^+(n)\le Y}}f(n)\right|
 \longrightarrow0.
\end{equation}
The error may depend on \(f\) and \(\theta\).
\end{lemma}

\begin{proof}
Set \(f_Y(n)=f(n)\mathbf1_{\{P^+(n)\le Y\}}\) and
\[
 h_{f,Y}(d)=\mu(d)f(d)
            \mathbf1_{\{p\mid d\ \Longrightarrow\ p>Y\}}.
\]
At a power \(p^j\) with \(p>Y\), convolution gives
\(f(p)^j-f(p)f(p)^{j-1}=0\); at primes \(p\le Y\) it leaves
\(f\) unchanged. Hence
\begin{equation}\label{phase:cm-smooth-convolution}
 f_Y=f*h_{f,Y},\qquad
 |h_{f,Y}(d)|\le
 \mu(d)^2\mathbf1_{\{p\mid d\ \Longrightarrow\ p>Y\}}.
\end{equation}
For fixed \(H\ge2\),
\[
 \frac{|S_{f_Y}(X)|}{X}
 \le \sup_{u\ge H}\frac{|S_f(u)|}{u}
       \sum_{d\le X}\frac{|h_{f,Y}(d)|}{d}
      +\sum_{X/H<d\le X}\frac{|h_{f,Y}(d)|}{d}.
\]
The first weight sum is bounded by
\(\prod_{Y<p\le X}(1+1/p)\ll_\theta1\).
For fixed \(B\ge2\), put \(A_B=\prod_{p\le B}p\).
Once \(Y>B\), the second sum is at most
\[
 \frac HX\#\{d\le X:(d,A_B)=1\}
 \le H\frac{\varphi(A_B)}{A_B}+o_{B,H}(1).
\]
Take successively \(X\to\infty\), \(B\to\infty\), and
\(H\to\infty\). All estimates are uniform for \(Y\ge X^\theta\).
\end{proof}

\begin{lemma}[Smooth numbers in fixed residue classes]
\label{lem:phase-fixed-ap-smooth}
Fix \(a\ge1\) and a reduced class \(s\bmod a\).
If \(Y\le X\) and \(\log X/\log Y\) remains in a fixed compact
subset of \((0,\infty)\), then
\begin{align}
 \sum_{\substack{k\le X\\P^+(k)\le Y\\k\equiv s\ (a)}}1
 &=\frac Xa\,\rho\left(\frac{\log X}{\log Y}\right)+o_a(X),
 \label{phase:smooth-fixed-ap-mass}\\
 \sum_{\substack{k\le X\\P^+(k)\le Y\\k\equiv s\ (a)}}\lambda(k)
 &=o_a(X).
 \label{phase:smooth-fixed-ap-lambda}
\end{align}
The errors are uniform over the residue classes and over each
such compact set of quotients.
\end{lemma}

\begin{proof}
For every character \(\chi\bmod a\), both \(\chi\) and
\(\lambda\chi\) are completely multiplicative and bounded
by one in modulus.
A nonprincipal character has partial sums \(O_a(1)\).
The Davenport estimate, projected onto the finitely many
classes modulo \(a\), gives
\(\sum_{k\le X}\lambda(k)\chi(k)=o_a(X)\), including for the
principal character. Lemma~\ref{lem:phase-cm-smooth-zero}
applies to these functions.

For the unsigned principal character \(\chi_{0,a}\), once
\(Y\) exceeds all prime factors of \(a\), inclusion--exclusion
gives
\[
 \sum_{\substack{k\le X\\P^+(k)\le Y}}\chi_{0,a}(k)
 =\sum_{e\mid\operatorname{rad}(a)}\mu(e)\Psi(X/e,Y)
 =X\rho\left(\frac{\log X}{\log Y}\right)
             \frac{\varphi(a)}a+o_a(X),
\]
using the Dickman--de Bruijn estimate and continuity of \(\rho\).
Finally use
\[
 \mathbf1_{\{k\equiv s\ (a)\}}
 =\frac1{\varphi(a)}\sum_{\chi\bmod a}
                         \overline{\chi(s)}\,\chi(k).
\]
For \(a=1\), use the constant character and \(\varphi(1)=1\).
\end{proof}

The density in \eqref{phase:smooth-fixed-ap-mass} is \(1/a\).
The factor \(\varphi(a)/a\) from coprimality is already included
before character orthogonality divides by \(\varphi(a)\).

\subsection{The transposed smooth event}

On a block \(N\le n<bN\), put
\[
 \mathcal Q_N^-=\{q\ \mathrm{prime}:N^\eta<q\le N^{2\eta}\},
 \quad
 \mathcal P_N^+=\{p\ \mathrm{prime}:N^c<p\le N^d\},
 \quad Y=N^{2\eta}.
\]
With the same disjoint origin blocks as before, define
\begin{equation}\label{phase:second-smooth-event}
 \mathcal F_M^{(1)}
 =\bigcup_j\left\{N_j\le n<b_jN_j,\quad
 Q\in\mathcal Q_{N_j}^-,\quad P\in\mathcal P_{N_j}^+,\quad
 P^+((an+1)/Q)\le N_j^{2\eta}\right\}.
\end{equation}
For large \(M\),
\(\mathcal F_M^{(1)}\subset\{PQ\le n,\ P>\sqrt n\}\).
For \(q\in\mathcal Q_N^-\), write
\[
 an+1=qk,\qquad
 A_q=\frac{aN+1}{q},\qquad B_q=\frac{abN+1}{q},\qquad K=\frac Nq.
\]
The exact interval is \(A_q\le k<B_q\), and the congruences are
\begin{equation}\label{phase:second-crt}
 k\equiv q^{-1}\pmod p,\qquad
 k\equiv s_q:=q^{-1}\pmod a.
\end{equation}
For sufficiently large \(N\), we have \(p,q>a\) and \(p\ne q\).
Thus these two conditions are equivalent to \(qk\equiv1\pmod{ap}\).

For \(f=1,\lambda\), define
\[
 F_{f,s}(t,Y)=
 \sum_{\substack{k\le t\\P^+(k)\le Y\\k\equiv s\ (a)}}f(k)
\]
and
\[
 E_{q,p,f,s}(t)=
 \sum_{\substack{k\le t\\P^+(k)\le Y\\
                  k\equiv q^{-1}\ (p)\\k\equiv s\ (a)}}f(k)
       -\frac{F_{f,s}(t,Y)}{p-1}.
\]
Expand the fixed-class indicator in characters modulo \(a\).
For each character, apply \eqref{disp:dgs-input} to \(f\chi\)
with \(a_1=1\), \(a_2=q\), prime modulus \(p\), and
\(D=t^{\delta/2}\).
Uniformly for \(t\in[A_q,B_q]\), \(t\asymp_a K\), and
\[
 q,Y\le t^\delta,\qquad(\log t)^C\le Y,\qquad
 p\le t^{59/100},\qquad p>\max(Y,D).
\]
Only the principal character modulo \(p\) occurs in the
correction, and the smooth cofactors are coprime to \(p\).
Projection onto \(s\bmod a\) therefore yields
\begin{equation}\label{phase:second-dgs}
 \sum_{p\in\mathcal P_N^+}|E_{q,p,f,s}(t)|
 \ll_a t^{1-\delta/4}(\log t)^{10},
\end{equation}
uniformly in \(q,s,t,N\) in these ranges.
Although \(D\) varies with \(t\), the specialized correction
remains \(F_{f,s}(t,Y)/(p-1)\).

\subsection{Transferring the weights through the affine change}

\begin{proposition}[The transposed smooth submeasure]
\label{prop:phase-second-smooth-submeasure}
For \(a\in\{1,3\}\),
\begin{align}
 \sum_{p,q}\left|\E[\lambda(an+1)\mathbf1_{\{P=p,Q=q\}}
                         \mathbf1_{\mathcal F_M^{(1)}}]\right|
 &=o(1),\label{phase:second-smooth-zero}\\
 \Prb(\mathcal F_M^{(1)})&\longrightarrow\gamma_\eta
 =\frac1{25}\int_\eta^{2\eta}
          \rho\left(\frac{1-x}{2\eta}\right)\,dx>0.
 \label{phase:second-smooth-mass}
\end{align}
\end{proposition}

\begin{proof}
By \eqref{replace:approxlaw}, it suffices, with error \(O_a(1/L)\),
to use the mass
\[
 \frac{\log p\log q}{T_M n(\log n)^2}
               \mathbf1_{\{p\mid n,\ q\mid an+1\}}.
\]
After \(an+1=qk\), its weight in \(k\) is
\[
 v_q(t)=\frac1{((qt-1)/a)\{\log((qt-1)/a)\}^2}.
\]
It is positive and decreasing on \([A_q,B_q]\), with
\[
 \sup v_q+\int_{A_q}^{B_q}|v_q'(t)|\,dt
 \ll_a\frac1{N(\log N)^2}.
\]
The block mass is
\[
 \frac1{T_M}\sum_{q\in\mathcal Q_N^-}\log q
 \sum_{p\in\mathcal P_N^+}\log p
 \sum_{\substack{A_q\le k<B_q\\P^+(k)\le Y\\
                  k\equiv q^{-1}\ (p)\\k\equiv s_q\ (a)}}v_q(k).
\]
For the signed norm insert \(\lambda(k)\), take the absolute
value after the \(k\)-sum, and sum the block bounds.
The factor \(\lambda(q)=-1\) does not affect this norm.
Abel summation using \eqref{phase:second-dgs}, with the sum
over \(p\) inside the integral, bounds the total progression
error on the block by
\[
 \frac{C_a}{T_M}\sum_{q\in\mathcal Q_N^-}
      \frac{\log q}{q}K^{-\delta/4}(\log N)^9
 \ll_a\frac{N^{-(1-2\eta)\delta/4}(\log N)^{10}}{T_M}.
\]
The sum of these errors is \(o(1)\).

For the signed principal term,
Lemma~\ref{lem:phase-fixed-ap-smooth} gives
\(F_{\lambda,s_q}(t,Y)=o_a(t)\) uniformly in the block;
indeed \(Y\ge t^\eta\) for large \(N\).
Thus
\[
 \sum_{\substack{A_q\le k<B_q\\P^+(k)\le Y\\k\equiv s_q\ (a)}}
       \lambda(k)v_q(k)
 =o_a\left(\frac1{q(\log N)^2}\right).
\]
The estimates
\[
 \sum_{q\in\mathcal Q_N^-}\frac{\log q}{q}=O(\log N),
 \qquad
 \sum_{p\in\mathcal P_N^+}\frac{\log p}{p-1}=O(\log N)
\]
give \(o_a(1/T_M)\) per block and \(o(1)\) in total.
This proves \eqref{phase:second-smooth-zero}.

For the mass, set \(x_q=\log q/\log N\).
Uniformly on \([A_q,B_q]\), the same lemma gives
\[
 F_{1,s_q}(t,Y)
 =\frac ta\,\rho\left(\frac{1-x_q}{2\eta}\right)+o_a(t).
\]
The dependence of \(\log t\) on \(a,b\), and the additive
terms \(1\), is \(O_a(1)\), hence disappears after division
by \(\log Y=2\eta\log N\).
Partial summation yields
\begin{align}
 \sum_{\substack{A_q\le k<B_q\\P^+(k)\le Y\\k\equiv s_q\ (a)}}
      v_q(k)
 &=\frac1a\,\rho\left(\frac{1-x_q}{2\eta}\right)
       \int_{A_q}^{B_q}v_q(t)\,dt
       +o_a\left(\frac1{q(\log N)^2}\right).
 \label{phase:second-weighted-main}
\end{align}
Endpoint atoms cost \(O_a(1/(N(\log N)^2))\), which the
displayed error absorbs.
The exact substitution \(u=(qt-1)/a\) gives
\begin{equation}\label{phase:affine-density-cancellation}
 \frac1a\int_{A_q}^{B_q}v_q(t)\,dt
 =\frac1q\int_N^{bN}\frac{du}{u(\log u)^2}
 =\frac{\log b}{q(\log N)^2}
       +O\left(\frac1{q(\log N)^3}\right).
\end{equation}
Thus the fixed-class density \(1/a\) cancels the Jacobian
factor \(a\).
Mertens' formula and Stieltjes summation give
\begin{align*}
 \sum_{p\in\mathcal P_N^+}\frac{\log p}{p-1}
 &=\frac{\log N}{25}+O(1),\\
 \sum_{q\in\mathcal Q_N^-}\frac{\log q}{q}
       \rho\left(\frac{1-x_q}{2\eta}\right)
 &=\log N\int_\eta^{2\eta}
       \rho\left(\frac{1-x}{2\eta}\right)\,dx+o(\log N).
\end{align*}
The block mass is consequently
\((\log b)\gamma_\eta/T_M+o_a(1/T_M)\), uniformly for
\(b\in[1,2]\). Sum over the blocks to obtain
\eqref{phase:second-smooth-mass}.
\end{proof}

\subsection{The two signed remainders}

\begin{corollary}[The same smooth gain for both anchors]
\label{cor:phase-both-signs-strict}
For \(a=1,3\) and either \(W(n)=\lambda(n)\) or
\(W(n)=\lambda(an+1)\),
\[
 \limsup_M\Lambda_M(W)\le\frac18-\gamma_\eta,
\]
and
\begin{equation}\label{phase:both-signs-strict-success}
 \frac34\le\liminf_M\mathrm{Succ}^*_M(W)
 \le\limsup_M\mathrm{Succ}^*_M(W)
 \le\frac{13}{16}-\frac{\gamma_\eta}{2}<\frac{13}{16}.
\end{equation}
The conclusion includes observations with termination bits.
\end{corollary}

\begin{proof}
For \(W(n)=\lambda(an+1)\), the large sieve cancels
\(\mathcal C'_{\varepsilon,M}\), whose mass tends to \(3/8\)
as \(M\to\infty\) and then \(\varepsilon\downarrow0\).
This event has \(P\le n^{1/2-\varepsilon}\) and is disjoint
from \(\mathcal F_M^{(1)}\).
Bound the signed norm on the remaining part of \(B_M\) by
its mass, and apply
\eqref{labels:signed-optimum-decomposition}.
The first-anchor statement was proved above.
\end{proof}

The precise localization also transposes. Define
\[
 \mathcal D_M^{(1)}=\{PQ\le n,\ P>\sqrt n\},\qquad
 \mathfrak R_M^{(1)}
   =\mathcal D_M^{(1)}\setminus\mathcal F_M^{(1)},\qquad
 b_E^{(1)}(p,q)=
 \E[\lambda(an+1)\mathbf1_{\{P=p,Q=q\}}\mathbf1_E].
\]
Exhausting the transposed large-sieve region gives
\(\|b_{B_M\setminus\mathcal D_M^{(1)}}^{(1)}\|_1=o(1)\).
The reverse triangle inequality and
\eqref{phase:second-smooth-zero} then give
\begin{equation}\label{phase:second-residual-localization}
 \Lambda_M(\lambda(an+1))
 =\|b_{\mathfrak R_M^{(1)}}^{(1)}\|_1+o(1),\qquad
 \Prb(\mathfrak R_M^{(1)})\longrightarrow\frac18-\gamma_\eta.
\end{equation}

The smooth-truncation lemma applies to any fixed completely
multiplicative \(f\), bounded by one, with mean zero.
For the transfer to the second anchor, it is enough that \(f\)
have mean zero in every reduced class modulo the fixed \(a\);
orthogonality then gives mean zero for each \(f\chi\).
A global mean-zero assumption alone does not replace this
fixed-class hypothesis. The errors may depend on \(f,a\);
no uniformity for a varying family \(f=f_M\) is asserted.

\section{An explicit region without a smoothness restriction}
\label{sec:phase-green-rationnel}

A small explicit part of the remaining region can be treated
without requiring smooth cofactors. The required estimate adapts
Green's dispersion argument to rational residue classes, keeping
track of the cost of their denominator.

\subsection{Distribution in rational residue classes}

For \(Q\ge2\), write
\(\mathcal Q(Q)=\{q\ \mathrm{prime}:Q\le q<2Q\}\), and let
\(e_t(v)=\exp(2\pi i v/t)\).
We use Green's Proposition~2.2 \cite{Green}, a general
reduction by Ramaré weights, and Theorem~1 of
Bettin--Chandee \cite{BettinChandee}, applied to bilinear
forms with Kloosterman fractions. Green's theorem for a fixed
integer residue is not itself a theorem about the varying
rational classes below.

The exponent \(20/39\) is the one furnished by the particular
Green--Bettin--Chandee argument adapted here.
Fouvry--Radziwiłł \cite[Corollary~1.3 and Theorem~1.2]{FouvryRadziwill}
reach moduli up to \(X^{17/33-\epsilon}\) for a common integer
residue. In the cited arXiv numbering, Corollary~1.3 assumes
a Siegel--Walfisz condition on the values at primes and gives
summed error \(O_\epsilon(X/(\log X)^{1-\epsilon})\).
Theorem~1.2 gives a convolution estimate over prime moduli
without that condition. A transfer to the present problem
would still have to supply uniformity for the growing
denominator in \(c/d\bmod q\) and the
\(o(X/\log X)\) norm required for the weighted summation.
We establish that precise contract below.

\begin{proposition}[Rational classes with a small denominator]
\label{prop:phase-rational-local}
Fix \(a_0\ge1\), \(c\in\{-1,1\}\), and real numbers
\[
 0<\kappa_0\le\kappa,\qquad \frac12\le\vartheta,\qquad
 39\vartheta+22\kappa<20.
\]
Let \(r\) be prime, \(d=a_0r\), and suppose
\[
 X^{\kappa_0}\le r\le X^\kappa,\qquad
 X^{1/2}\le Q\le X^\vartheta.
\]
Uniformly in these parameters and in every multiplicative
function \(f\) with \(|f|\le1\),
\begin{equation}\label{phase:rational-local}
 \sum_{q\in\mathcal Q(Q)}
 \left|\sum_{\substack{n\le X\\dn\equiv c\ (q)}}f(n)
       -\frac1q\sum_{n\le X}f(n)\right|
 =o_{\kappa_0,\kappa,\vartheta,a_0}(X/\log X).
\end{equation}
For sufficiently large \(X\), all these \(q\) are coprime to \(d\).
\end{proposition}

\begin{proof}
Put
\[
 \Delta=1-\frac{39}{20}\vartheta-\frac{11}{10}\kappa>0.
\]
In particular, \(\kappa<1/44\), \(\vartheta<20/39\), and
\(\Delta<1/40\). Choose
\[
 0<\zeta<\min\{\kappa_0/2,\Delta/20,1/100\},\qquad
 s=\Delta/20,\qquad \epsilon_{\rm BC}=\Delta/100.
\]
These choices are independent of the tolerance introduced next.
For fixed \(0<\varepsilon<1/2\), set
\[
 Y=X^{\varepsilon\zeta},\qquad Z=X^\zeta.
\]
The choice \(\zeta<1/100\) gives
\(1<Y<Z<X^{1/16}\), as required by the corrected form of
\cite[Proposition~2.2]{Green}; also
\(\log Z/\log Y=\varepsilon^{-1}>2\).
For large \(X\), \(Y\) exceeds every prime factor of \(a_0\)
and \(Z<r\). Hence every auxiliary prime in \([Y,Z)\)
is coprime to \(d\).

Take complex coefficients \(|\xi_q|\le1\), supported on
\(\mathcal Q(Q)\), and define
\[
 F(n)=\sum_{q\in\mathcal Q(Q)}
       \xi_q\left(\mathbf1_{dn\equiv c\ (q)}-\frac1q\right)
       \qquad(|n|\le2ZX),
\]
extending \(F\) by zero elsewhere.
This extension covers every value used in the original sum,
the auxiliary correlations, and their smoothing.
For an integer \(n\) in this range, \(dn-c\ne0\) for large \(X\).
It cannot have three distinct prime divisors in \([Q,2Q)\):
that would give
\(X^{3/2}\le Q^3\le|dn-c|\ll X^{1+\kappa+\zeta}\).
Also \(\sum_{q\in\mathcal Q(Q)}1/q\ll1\). Thus
\begin{equation}\label{phase:F-bounded}
 |F(n)|\ll1
\end{equation}
uniformly in \(d,Q,\xi\).

Green's Proposition~2.2 gives
\begin{equation}\label{phase:ramare-input}
 \left|\frac1X\sum_{n\le X}f(n)F(n)\right|
 \ll E_{\rm triv}+E_{\rm sieve}+E_{\rm bil},
\end{equation}
where
\[
 E_{\rm triv}=Y^{-1/2}\|F\|_\infty,\qquad
 E_{\rm sieve}=\frac1X
 \sum_{\substack{n\le X\\
           (n,\prod_{Y\le\ell<Z}\ell)=1}}|F(n)|.
\]
The product is over primes.
For the bilinear term, write \(L=\max I\) for the right endpoint
of the interval \(I\). Green's corrected proposition normalizes
the correlation by \(1/\max I\). Thus \(E_{\rm bil}^2\) is the
supremum of
\[
 \frac1L\left|\sum_{\substack{m\in I\\(m,uv)=1}}
                    F(um)\overline{F(vm)}\right|
\]
over distinct primes \(Y\le u<v<Z\) and intervals
\(I\subset[0,X]\) with
\(X/(10YZ)<L=\max I\le X\).
In particular \(I\subset[0,L]\), even when its length is much
smaller than \(L\). All the following smoothing and Poisson
estimates retain the normalization \(1/L\).
We have \(E_{\rm triv}\ll X^{-\varepsilon\zeta/2}\).

Green's sieve estimate (3.2) is uniform in the residue class.
Its separate conditions \(Z<X^{1/10}\) and \(q<X^{3/4}\)
follow from \(\zeta<1/100\) and
\(q<2Q\le2X^\vartheta<X^{3/4}\) for sufficiently large \(X\).
The triangle inequality gives
\begin{equation}\label{phase:sieve-tolerance}
 E_{\rm sieve}\ll
 \frac{\log Y}{\log Z}\sum_{q\in\mathcal Q(Q)}\frac{|\xi_q|}{q}
 \ll\frac{\varepsilon}{Q}\sum_{q\in\mathcal Q(Q)}|\xi_q|.
\end{equation}
The implied constant is independent of
\(\varepsilon,d,\xi\).
It remains to obtain a power saving in \(E_{\rm bil}\) for
each fixed \(\varepsilon\).

\paragraph{Smoothing and Poisson summation.}
By \eqref{phase:F-bounded}, removing \((m,uv)=1\) costs
\(O(L/Y+1)\).
Replace \(\mathbf1_I(m)\) by \(W(m/L)\), where \(W\)
is the convolution of \(\mathbf1_{I/L}\) with a positive
smooth kernel of width \(X^{-s}\).
The cost is \(O(LX^{-s}+1)\).
We may arrange \(0\le W\le1\), support in \([-1,2]\), and
\[
 |\widehat W(t)|\ll_A |t|^{-A}X^{s(A-1)}
 \qquad(A\ge2).
\]
These estimates are uniform in \(I,u,v\).

Expand \(F(um)\overline{F(vm)}\).
The terms with one progression and one mean contribute an
error \(O(Q)\): bounded variation gives an \(O(1)\)
discrepancy between a progression sum of \(W(m/L)\) and
its \(1/q\) share of the unrestricted sum, and
\(\sum_q1/q\ll1\).
The diagonal \(q=q'\) costs \(O(L/Q+1)\).
Indeed, \(dum\equiv c\pmod q\) and
\(dvm\equiv c\pmod q\) cannot both hold, since
\(q>v-u\) and \((duv,q)=1\).

For \(q\ne q'\), let \(R(q,q')\bmod qq'\) be determined by
\[
 duR(q,q')\equiv c\pmod q,\qquad
 dvR(q,q')\equiv c\pmod{q'}.
\]
Poisson summation reduces the normalized off-diagonal term to
\begin{equation}\label{phase:poisson-sum}
 \sum_{h\ne0}
 \sum_{\substack{q,q'\in\mathcal Q(Q)\\q\ne q'}}
 \frac{\xi_q\overline{\xi_{q'}}}{qq'}
 \widehat W\left(\frac{Lh}{qq'}\right)
 e_{qq'}(hR(q,q')).
\end{equation}
Replacing the unrestricted sum of \(W(m/L)\) by its integral
in the mean term costs an arbitrarily large power saving,
by the same Fourier decay.
Truncate at \(0<|h|\le H\), where
\[
 H=\left\lceil(Q^2/L)X^{2s}\right\rceil.
\]
Since \(Q^2/L\ge1\), the tail is
\[
 \ll_A (Q^2/L)^A X^{s(A-1)}H^{1-A}
 \ll(Q^2/L)X^{-s(A-1)}.
\]
Also \(Q^2/L\ll X^{2\vartheta-1+2\zeta}\).
Choose \(A\), depending only on the exponent margin,
so that this tail is \(O(X^{-s})\).

For each remaining \(h\), use
\[
 \widehat W(Lh/(qq'))
 =q\int_{\mathbb R}W(qt)e(-Lht/q')\,dt.
\]
The integral has support of length \(O(1/Q)\), and the
remaining \(1/q'\) is absorbed into a bounded coefficient
with a factor \(Q^{-1}\).
Thus the inner sum in \eqref{phase:poisson-sum} is at most
\(CQ^{-2}\) times the supremum of
\begin{equation}\label{phase:S-form}
 |S_h(\alpha,\beta)|,\qquad
 S_h(\alpha,\beta)=
 \sum_{\substack{q,q'\in\mathcal Q(Q)\\q\ne q'}}
       \alpha(q)\beta(q')e_{qq'}(hR(q,q')),
 \qquad|\alpha|,|\beta|\le1.
\end{equation}
This separation incurs no derivative loss.

\paragraph{Rational reciprocity.}
The four primes \(u,v,q,q'\) are distinct and coprime to \(d\).
The Chinese remainder theorem and reciprocity give
\begin{equation}\label{phase:rational-reciprocity}
 e_{qq'}(hR(q,q'))
 =e_{vq}\left(ch(v-u)\overline{duq'}\right)
  e_d\left(-ch\,\overline{vqq'}\right)
  e\left(\frac{ch}{dvqq'}\right).
\end{equation}
For completeness, start from
\[
 e_{qq'}(hR)
 =e_q(ch\,\overline{duq'})
  e_{q'}(ch\,\overline{dvq}).
\]
The first factor is
\(e_{vq}(chv\,\overline{duq'})\); the second is
\(e_{duq'}(chu\,\overline{vq})e_d(-ch\,\overline{vqq'})\).
Apply
\(\overline A/B+\overline B/A\equiv1/(AB)\pmod1\)
with \(A=vq\), \(B=duq'\), obtaining
\eqref{phase:rational-reciprocity}.

Expand the extra factor on \((\mathbb Z/d\mathbb Z)^\times\):
\[
 e_d(-ch\,\overline v\,\overline t)
 =\sum_{\chi\bmod d}b_\chi\chi(t).
\]
Parseval gives \(\sum_\chi|b_\chi|^2=1\), hence
\begin{equation}\label{phase:character-cost}
 \sum_\chi|b_\chi|\le\sqrt{\varphi(d)}\le\sqrt d.
\end{equation}
The factor modulo \(d\) is consequently absorbed into
\(\alpha(q)\chi(q)\) and \(\beta(q')\chi(q')\), at total
cost at most \(\sqrt d\).
This step requires no equidistribution of primes modulo \(d\).
The last factor in \eqref{phase:rational-reciprocity} differs
from one by \(O(|h|/(dvQ^2))\), so its contribution after
normalization by \(Q^2\) is \(O(|h|/Q^2)\).

\paragraph{The Kloosterman-fraction estimate.}
For each character, put
\(m=duq'\), \(n=vq\), and \(b=ch(v-u)\ne0\).
The remaining form is
\[
 \sum_{\substack{m\asymp duQ,\ n\asymp vQ\\(m,n)=1}}
 A_mB_n e_n(b\overline m).
\]
Its coefficients are supported only where \(m/(du)\) and
\(n/v\) are primes in \([Q,2Q)\). In particular,
\(\|A\|_2\|B\|_2\ll Q\).
Theorem~1 of Bettin--Chandee, with its parameters \(A=1\)
and \(\vartheta=b\), bounds this form by
\[
 \ll_{\epsilon_{\rm BC}}
 Q\left(1+\frac{|b|}{duvQ^2}\right)^{1/2}
 \left[
 (duvQ^2)^{7/20+\epsilon_{\rm BC}}((du+v)Q)^{1/4}
 +(duvQ^2)^{3/8+\epsilon_{\rm BC}}((du+v)Q)^{1/8}
 \right].
\]
The differing dyadic interval conventions change only constants.
Since \(|b|\le|h|Z\ll Q^2X^{2s}Z/L\), the factor
\(|b|/(duvQ^2)\) is bounded throughout the truncated range.
Using \eqref{phase:character-cost}, \(u,v\le Z\), and then
dividing by \(Q^2\), gives
\begin{align}
 Q^{-2}|S_h(\alpha,\beta)|
 \ll_{\epsilon_{\rm BC}}{}&
 (dZ^2Q^2)^{\epsilon_{\rm BC}}
 \left[d^{11/10}Z^{19/20}Q^{-1/20}
              +dZ^{7/8}Q^{-1/8}\right]
 +\frac{|h|}{Q^2}.
 \label{phase:BC-rational}
\end{align}
The second term in brackets is no greater than the first.
Thus the right side is
\[
 \ll X^{3\epsilon_{\rm BC}}d^{11/10}ZQ^{-1/20}
                  +|h|/Q^2.
\]
Keeping the actual sparse coefficient norms is essential
for this estimate; their ambient interval lengths would
produce an unnecessary extra loss.

\paragraph{Closing the exponent inequalities.}
Sum over \(0<|h|\le H\).
Since \(L\gg X/Z^2\), the first term is
\[
 \ll Q^{39/20}d^{11/10}Z^3X^{-1+2s+3\epsilon_{\rm BC}}
 \ll X^{-\Delta+3\zeta+2s+3\epsilon_{\rm BC}}
 \ll X^{-\Delta/2}.
\]
The fixed factor \(a_0^{11/10}\) is absorbed into the constant.
The reciprocity error is
\[
 \ll H^2/Q^2\ll X^{2\vartheta-2+4\zeta+4s},
\]
also a power saving. The terms \(Q/L\), \(1/Q\), \(1/L\),
the Poisson tail, and the smoothing error are power savings
as well. Including the coprimality cost \(Y^{-1}\) gives
\[
 E_{\rm bil}\ll_\varepsilon X^{-\nu_\varepsilon}
\]
for some \(\nu_\varepsilon>0\).
The exponent parameters were fixed independently of
\(\varepsilon\).
Combining \eqref{phase:ramare-input} and
\eqref{phase:sieve-tolerance}, we obtain
\begin{equation}\label{phase:dual-quantitative}
 \left|\sum_{n\le X}f(n)F(n)\right|
 \le C\varepsilon\,\frac XQ
       \sum_{q\in\mathcal Q(Q)}|\xi_q|
       +O_\varepsilon(X^{1-\nu'_\varepsilon}),
\end{equation}
where \(C\) is independent of \(\varepsilon,d,f,\xi\).
Choose \(\xi_q\) to be the dual phases of the discrepancies
in \eqref{phase:rational-local}. Since
\(\#\mathcal Q(Q)\ll Q/\log Q\) and
\(\log Q\asymp\log X\), the normalized limiting upper bound
is at most \(C'\varepsilon\), uniformly in the stated ranges.
Let \(\varepsilon\downarrow0\) to prove the proposition.
\end{proof}

The rational-class adaptation has two explicit denominator
costs: character expansion contributes \(d^{1/2}\), and
the substitution \(m=duq'\) contributes \(d^{3/5}\)
in the first Bettin--Chandee term.
Together they give \(d^{11/10}\).
After Poisson summation, the needed power margin is
\(Q^{39/20}d^{11/10}<X\), which is exactly
\(39\vartheta+22\kappa<20\).

Wright's refinement \cite[Theorem~2.1]{Wright} treats
Kloosterman fractions with a prescribed factor in the
denominator. The structured variables \(m=duq'\) and
\(n=vq\) in the present argument make this a relevant
comparison. Applying that estimate here would require
matching the orientation of the reciprocal phase, the
coprimality restrictions and the sparse coefficient norms,
and then summing over the truncated frequencies with their
full parameter dependence. The bound just proved uses
Bettin--Chandee's stated estimate; no improvement from
Wright's theorem is incorporated in its exponent region.

\subsection{Applying the estimate to the Liouville sign}

For \(f=\lambda\), the centre in
\eqref{phase:rational-local} has total norm \(o(X/\log X)\)
by the prime number theorem. Thus
\begin{equation}\label{phase:lambda-rational}
 \sum_{q\in\mathcal Q(Q)}
 \left|\sum_{\substack{k\le X\\apk\equiv-1\ (q)}}\lambda(k)\right|
 =o(X/\log X),
\end{equation}
uniformly on every compact subset of the admissible exponent
domain, for \(a=1,3\) and prime \(p\).

A maximal version on comparable lengths is available in the
strict interior. Fix \(0<h<1\) and choose \(O(1/h)\) mesh
points of spacing at most \(hX\) in \([X,2X]\).
At these finitely many points, \eqref{phase:lambda-rational}
gives \(o_h(X/\log X)\). Between adjacent points, the
variation of a sum in a class modulo \(q\) is at most
\(hX/q+1\). Hence
\[
 \sum_{q\in\mathcal Q(Q)}\max_{X\le t\le2X}
 \left|\sum_{\substack{k\le t\\apk\equiv-1\ (q)}}\lambda(k)\right|
 \le o_h(X/\log X)+O(hX/\log Q+Q/\log Q).
\]
Since \(Q=o(X)\), taking \(X\to\infty\) and then \(h\downarrow0\)
proves
\begin{equation}\label{phase:lambda-rational-max}
 \sum_{q\in\mathcal Q(Q)}\max_{X\le t\le2X}
 \left|\sum_{\substack{k\le t\\apk\equiv-1\ (q)}}\lambda(k)\right|
 =o(X/\log X).
\end{equation}
The same proof applies to the centred discrepancies, whose
variation is at most \(2hX/q+1\).

On an origin block \(N\le n<2N\), write \(n=pk\).
If \(p\) has size \(N^x\) and \(q\) has size \(N^y\),
the cofactor scale \(X\asymp N/p\) gives
\[
 \kappa=\frac{x}{1-x},\qquad
 \vartheta=\frac{y}{1-x},
\]
up to \(o(1)\) changes. The exponent condition becomes
\begin{equation}\label{phase:new-triangle}
 42x+39y<20.
\end{equation}
It therefore cancels every cofactor in the open triangle
\[
 \mathcal G=\{(x,y):x>0,\ y>1/2,\ 42x+39y<20\}.
\]
This triangle has \(x+y<1\), so lies in the lower region,
and is disjoint from the large-sieve region \(y<1/2\).

To transfer the estimate with all its weights, first fix a
finite union of closed rectangles contained in \(\mathcal G\).
In a block \([N,2N)\), use bounds
\(N^{x_0}\le p\le N^{x_1}\) and
\(N^{y_0}\le q\le N^{y_1}\).
Then the endpoints for \(k=n/p\) are independent of \(q\).
A finite covering by exponent neighborhoods supplies uniform
power margins for every dyadic block.
For \(p\asymp P\), \(q\asymp Q\), \(K=N/p\), partial
summation with \(w_p(t)=1/(t(\log(pt))^2)\) and
\eqref{phase:lambda-rational-max} gives
\[
 \sum_{q\asymp Q}
 \left|\sum_{\substack{K\le k<bK\\apk\equiv-1\ (q)}}
                \lambda(k)w_p(k)\right|
 =o((\log N)^{-3}),\qquad 1\le b\le2.
\]
Equivalently, one may keep the sum of absolute discrepancies
inside the Abel integral and use
\eqref{phase:lambda-rational} directly.
After the factor \((\log p\log q)/(pT_M)\), the estimate
\(\sum_{p\asymp P}(\log p)/p\ll1\) gives
\(o(1/(T_M(\log N)^2))\) for each size block.
There are \(O((\log N)^2)\) size blocks and \(O(\log M)\)
origin blocks, with \(T_M\sim\log M\), so the final signed
norm is \(o(1)\).

The coordinates using \(\log N\) and \(\log n\) differ by
\(O(1/\log N)\). The corresponding events therefore differ
only near the rectangle boundaries, where the positive joint
limit gives mass tending to zero.
Finally exhaust \(\mathcal G\) from within.
The precision \(o(X/\log X)\), rather than merely \(o(X)\),
is what permits the weighted summation over size blocks.

\begin{theorem}[An explicit numerical upper bound]
\label{thm:phase-explicit-liouville}
For \(a\in\{1,3\}\),
\[
 \limsup_M\Lambda_M(\lambda)
 \le\frac18-\frac1{13104}=\frac{1637}{13104}.
\]
Consequently,
\begin{equation}\label{phase:explicit-success}
 \limsup_M\mathrm{Succ}^*_M(\lambda)
 \le\frac{13}{16}-\frac1{26208}
 =\frac{21293}{26208}
 =0.812461843711\ldots .
\end{equation}
\end{theorem}

\begin{proof}
The base of \(\mathcal G\) has length \(1/84\), and its
height is \(1/78\), so
\[
 |\mathcal G|=\frac12\frac1{84}\frac1{78}=\frac1{13104}.
\]
This cancelled mass is disjoint from the large-sieve mass
\(3/8\). Bound the signed norm on the complement of these
two regions by its mass, and exhaust \(\mathcal G\) by
compact subsets. This yields the remainder bound.
Equation~\eqref{labels:signed-optimum-decomposition} gives
the success bound.
\end{proof}

The explicit improvement is approximately
\(3.8156\times10^{-5}\) in the success probability.
This number records the region reached by the preceding
rational-class argument. No optimality of the analytic bound,
or existence of a limiting Liouville success probability,
is asserted.
The smooth gain may also be used, provided its overlap
with the rational region is removed. The next section
carries this out for both anchors.

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\textwidth]{observation_sectors.pdf}
 \caption{Cancellation regions for predicting \(\lambda(n)\).
 The rational triangle adds mass \(1/13104\) to the large-sieve
 region of mass \(3/8\). The smooth event also depends on the
 cofactor and is not represented by its logarithmic coordinates
 alone. For \(\lambda(an+1)\), the coordinates are interchanged.}
 \label{fig:phase-secteurs}
\end{figure}

\section{Combining the rational and smooth regions}
\label{sec:phase-two-anchor-combination}

The rational estimate transfers to the second anchor through
characters of a fixed modulus. A restricted smooth event then
provides a disjoint additional gain.
Write \(W_0(n)=\lambda(n)\), \(W_1(n)=\lambda(an+1)\), and
\[
 x_n=\frac{\log P}{\log n},\qquad y_n=\frac{\log Q}{\log n}.
\]
Define
\begin{align*}
 \mathcal G_M^{(0)}&=\{y_n>1/2,\ 42x_n+39y_n<20\},\\
 \mathcal G_M^{(1)}&=\{x_n>1/2,\ 39x_n+42y_n<20\}.
\end{align*}
Both events lie in \(B_M\) and have limiting mass \(1/13104\).

\subsection{The rational estimate at the second anchor}

On \(N\le n<bN\), writing \(an+1=qk\) gives
\[
 A_q=\frac{aN+1}{q}\le k<
 B_q=\frac{abN+1}{q},\qquad
 qk\equiv1\pmod p,\qquad k\equiv q^{-1}\pmod a.
\]
Work first with finitely many closed rectangles inside
\(\{(x,y):y>0,\ x>1/2,\ 39x+42y<20\}\), using powers of
\(N\) as prime bounds. The endpoints \(A_q,B_q\) are
independent of the modulus \(p\).
For \(q\) of size \(N^y\), \(p\) of size \(N^x\), and
\(t\asymp_a N/q\), the exponents in
Proposition~\ref{prop:phase-rational-local} are
\[
 \kappa=\frac{y}{1-y},\qquad
 \vartheta=\frac{x}{1-y},
\]
up to \(o(1)\). Thus its condition is precisely
\(39x+42y<20\). The compact exponent margins give uniformity
for the relevant prefixes and dyadic \(p\)-blocks.

For each \(\chi\bmod a\), apply the proposition with
\(a_0=1\), \(r=q\), \(c=1\), and \(f=\lambda\chi\).
The centre
\(p^{-1}\sum_{k\le t}\lambda(k)\chi(k)\)
has norm \(o_a(t/\log t)\) summed over \(p\asymp P_0\),
by fixed-modulus cancellation.
Projecting onto \(k\equiv q^{-1}\pmod a\) gives
\begin{equation}\label{phase:second-rational-prefix}
 \sum_{p\asymp P_0}
 \left|\sum_{\substack{k\le t\\qk\equiv1\ (p)\\
                       k\equiv q^{-1}\ (a)}}\lambda(k)\right|
 =o_a(t/\log t).
\end{equation}
The number of characters is fixed; no growing-modulus
uniformity is used in this projection.
With
\[
 v_q(t)=\frac1{((qt-1)/a)\{\log((qt-1)/a)\}^2},
 \qquad
 \sup v_q+\operatorname{Var}(v_q)
 \ll_a\frac1{N(\log N)^2},
\]
Abel summation, keeping the sum of absolute values inside
the integral, yields
\[
 \sum_{p\asymp P_0}
 \left|\sum_{\substack{A_q\le k<B_q\\qk\equiv1\ (p)\\
                       k\equiv q^{-1}\ (a)}}
              \lambda(k)v_q(k)\right|
 =o_a\left(\frac1{q(\log N)^3}\right).
\]
Multiplication by \(\log p\log q/T_M\) and summation over
\(q\asymp Q_0\) cost \(o_a(1/(T_M(\log N)^2))\)
per size block. Summing the \(O((\log N)^2)\) size blocks
and \(O(\log M)\) origin blocks gives \(o(1)\).
As in the first-anchor transfer, replace \(\log N\) by
\(\log n\) using the null boundary of each rectangle,
then exhaust the triangle. We obtain, for \(j=0,1\),
\begin{equation}\label{phase:both-rational-zero}
 \sum_{p,q}\left|
 \E[W_j(n)\mathbf1_{\{P=p,Q=q\}}
                    \mathbf1_{\mathcal G_M^{(j)}}]\right|=o(1).
\end{equation}
The order of choices is: a compact exponent set and positive
margin; bilinear parameters fixed independently of the
tolerance; \(M\to\infty\); tolerance tending to zero; finally
exhaustion of the triangle.

\subsection{A disjoint portion of the smooth event}

In \eqref{disp:smooth-event} and
\eqref{phase:second-smooth-event}, replace the interval for the
large prime by
\[
 (N^{13/25},N^{11/20}]=(N^{0.52},N^{0.55}].
\]
Call the resulting events
\(\mathcal F_M^{(0,+)}\), \(\mathcal F_M^{(1,+)}\), and put
\[
 b_E^{(j)}(p,q)
 =\E[W_j(n)\mathbf1_{\{P=p,Q=q\}}\mathbf1_E].
\]
The DGS estimates remain valid when the prime-modulus sums
are restricted to these intervals. Applying the smooth proofs
with this restriction gives
\begin{align}
 \|b_{\mathcal F_M^{(j,+)}}^{(j)}\|_1&=o(1),
 \label{phase:outer-smooth-zero}\\
 \Prb(\mathcal F_M^{(j,+)})&\longrightarrow\frac34\gamma_\eta,
 \qquad j=0,1.
 \label{phase:outer-smooth-mass}
\end{align}
The factor \(3/4\) is the ratio of the new logarithmic width
\(3/100\) to the old width \(1/25\).
This restricted cancellation follows from the restricted
distribution estimate, not from cancellation on the larger
event alone.

The large prime has logarithmic coordinate
\(>13/25+o(1)\) on the restricted smooth event, whereas
that coordinate is \(<20/39\) in the corresponding rational
triangle. Since \(13/25>20/39\), the two events are disjoint
for large \(M\), and both are disjoint from the relevant
large-sieve region.

\begin{corollary}[Combined gains for both anchors]
\label{cor:phase-combined-two-anchors}
For \(a=1,3\), \(j=0,1\), with or without termination bits,
\begin{align}
 \limsup_M\Lambda_M(W_j)
 &\le\frac18-\frac1{13104}-\frac34\gamma_\eta,
 \label{phase:combined-profile}\\
 \limsup_M\mathrm{Succ}_M^*(W_j)
 &\le\frac{13}{16}-\frac1{26208}-\frac38\gamma_\eta
 <\frac{21293}{26208}.
 \label{phase:combined-success}
\end{align}
\end{corollary}

\begin{proof}
Within the lower region of mass \(1/2\), the three disjoint
cancelled parts have limiting masses
\(3/8\), \(1/13104\), and \(3\gamma_\eta/4\).
The remaining signed norm is at most its remaining mass.
The reduction \eqref{labels:signed-optimum-decomposition}
gives the success bound.
\end{proof}

An exact localization remains available. Define
\[
 \mathcal D_M^{(0)}=\{PQ\le n,\ Q>\sqrt n\},\qquad
 \mathcal D_M^{(1)}=\{PQ\le n,\ P>\sqrt n\},
\]
and
\[
 \mathfrak S_M^{(j)}
 =\mathcal D_M^{(j)}\setminus
             (\mathcal G_M^{(j)}\cup\mathcal F_M^{(j,+)}).
\]
The cancellations and reverse triangle inequality give
\begin{equation}\label{phase:combined-localization}
 \begin{split}
 \Lambda_M(W_j)&=\|b_{\mathfrak S_M^{(j)}}^{(j)}\|_1+o(1),\\
 \Prb(\mathfrak S_M^{(j)})
 &\longrightarrow\frac18-\frac1{13104}-\frac34\gamma_\eta.
 \end{split}
\end{equation}
The explicit success gain \(1/26208\) and the positive
smooth gain \(3\gamma_\eta/8\) are separate quantities.
No numerical value for the latter is claimed.
Each remainder belongs to one sign; these estimates do not
control the product of the two signs.

\subsection{Information bounds for each Liouville sign}

Let \(\mathsf T_M\) consist of the labels, optionally with
their ordinary termination bits.

\begin{corollary}[Combined binary information bounds]
\label{cor:phase-combined-entropy}
For \(a=1,3\) and \(j=0,1\),
\begin{align}
 \frac38+\frac1{13104}+\frac34\gamma_\eta
 &\le\liminf_M\frac{H(W_j\mid\mathsf T_M)}{\log2}
 \le\limsup_M\frac{H(W_j\mid\mathsf T_M)}{\log2}
 \le\frac12,\label{phase:combined-entropy}\\
 \frac12
 &\le\liminf_M\frac{I(W_j;\mathsf T_M)}{\log2}
 \le\limsup_M\frac{I(W_j;\mathsf T_M)}{\log2}
 \le\frac58-\frac1{13104}-\frac34\gamma_\eta.
 \label{phase:combined-information}
\end{align}
No limiting entropy or information is asserted to exist.
\end{corollary}

\begin{proof}
Fixed-class cancellation and partial summation give
\(\E W_j=o(1)\).
The confidence selector recovers the origin on an observable
event of probability \(1/2+o(1)\) with error \(o(1)\),
and hence recovers either sign there.
Finally the signed reduction and
\eqref{phase:combined-profile} give
\[
 \|\E[W_j\mid\mathsf T_M]\|_1
 \le\frac12+\beta+o(1),\qquad
 \beta=\frac18-\frac1{13104}-\frac34\gamma_\eta.
\]
Apply Proposition~\ref{prop:disp-entropie-binaire} and divide
by \(\log2\).
\end{proof}

\section{A fixed sign attaining the universal guarantee}
\label{sec:phase-periodic}

The minimax argument allowed the sign table to change with
the window. A direct calculation on the lower fibres gives
examples defined once on all integers.

\begin{proposition}[Periodic equidistribution in the lower fibres]
\label{prop:phase-periodic-low}
Let \(g:\mathbb N\to\mathbb C\) be bounded with a fixed
period \(m\ge1\), and let
\(\overline g=m^{-1}\sum_{r=1}^m g(r)\).
Then
\begin{equation}\label{phase:periodic-low}
 \sum_{p,q}\left|
 \E[(g(n)-\overline g)
             \mathbf1_{\{P=p,Q=q,PQ\le n\}}]\right|
 \longrightarrow0.
\end{equation}
Both \(g\) and its period are fixed before \(M\to\infty\).
\end{proposition}

\begin{proof}
By scaling assume \(\|g\|_\infty\le1\).
The probability that a sampled prime divides \(m\) is
\(O_{a,m}(1/L)\), since the expected valuation of each
fixed prime is bounded and the sampling denominator is
at least \(L+O_a(1)\).
Remove these labels, then apply the positive comparison
\eqref{replace:approxlaw}. This reduces the weights to
\[
 \frac{\log p\log q}{T_M n(\log n)^2}
       \mathbf1_{\{p\mid n,\ q\mid an+1\}}.
\]
Fix \(0<\varepsilon<1\), and first impose
\(pq\le n^{1-\varepsilon}\).
In an origin block \(N\le n<2N\), intersected with \(I_M\),
the admissible origins form an interval in a single
progression of step \(pq\).
When \((pq,m)=1\), the sequence
\(g(z+jpq)-\overline g\) is periodic of period \(m\)
and has zero sum over a period. Every interval sum has
absolute value at most \(2m\).
Abel summation with \(v(t)=1/(t(\log t)^2)\) gives
\[
 \left|\sum_{\substack{n\text{ in the block}\\
            p\mid n,\ q\mid an+1\\pq\le n^{1-\varepsilon}}}
       \frac{g(n)-\overline g}{n(\log n)^2}\right|
 \ll\frac{m}{N(\log N)^2}.
\]
The exterior logarithms cancel \((\log N)^2\) up to a
constant. The number of admissible prime pairs is bounded
by the number of positive integer pairs of product at most
\((2N)^{1-\varepsilon}\), namely
\(O_\varepsilon(N^{1-\varepsilon}\log N)\).
Thus the block costs
\[
 \ll_\varepsilon\frac{mN^{-\varepsilon}\log N}{T_M}.
\]
Its sum over \(O(L)\) blocks tends to zero.
The discarded strip \(n^{1-\varepsilon}<PQ\le n\) has
limiting mass \(\varepsilon-\varepsilon^2/2\), by the
lower-triangle law. Its norm costs at most twice this
mass. First let \(M\to\infty\), then
\(\varepsilon\downarrow0\).
\end{proof}

\begin{corollary}[Exact profile of a periodic sign]
\label{cor:phase-periodic-sign}
For a fixed periodic sign \(W:\mathbb N\to\{-1,1\}\)
of mean \(\overline W\),
\begin{equation}\label{phase:periodic-profile}
 \Lambda_M(W)\longrightarrow\frac{|\overline W|}{2},
 \qquad
 \mathrm{Succ}_M^*(W)\longrightarrow
          \frac34+\frac{|\overline W|}{4}.
\end{equation}
The limits also hold with termination bits.
In particular, \(W(n)=(-1)^n\) has optimal limiting
success probability \(3/4\).
\end{corollary}

\begin{proof}
The proposition gives
\(\|b_{B,W}-\overline W\ell\|_1\to0\).
Since \(\sum\ell=\Prb(B_M)\to1/2\), the reverse triangle
inequality gives the first limit.
The signed reduction gives the second.
Both bits are zero on \(B_M\), so adding them changes
neither calculation.
\end{proof}

There is also a completely multiplicative example showing
why fixed-class mean-zero hypotheses are needed at the
second anchor. Define
\[
 f(n)=\chi_3(n/3^{v_3(n)}),
\]
where \(\chi_3\) is the nonprincipal real character modulo
three. Then \(f\) is completely multiplicative,
takes values \(\pm1\), and has \(f(3)=1\). It is the modified
character \(\lambda_3\) of Borwein, Choi and Coons~\cite{BorweinChoiCoons}.
The same function, denoted by \(\psi_+\) in~\cite[Appendix~E]{PoulyQuartic},
enters a mixture with the constant function attaining the dyadic
cocycle bound \(2/3\).
For fixed \(J\ge0\),
\[
 f_J(n)=f(n)\mathbf1_{3^{J+1}\nmid n}
\]
is periodic of period \(3^{J+1}\) and mean zero:
each valuation stratum \(0\le j\le J\) splits equally
between the two reduced classes after division by \(3^j\).
Moreover,
\[
 |f-f_J|=\mathbf1_{3^{J+1}\mid n},\qquad
 \lim_M\E|f-f_J|=3^{-J-1}.
\]
Proposition~\ref{prop:phase-periodic-low} and
\(\|b_{B,f}-b_{B,f_J}\|_1\le\E|f-f_J|\), followed by
\(J\to\infty\), give \(\Lambda_M(f)\to0\).
Thus \(f(n)\) also has optimal success tending to \(3/4\).
The same truncation proves
\(X^{-1}\sum_{n\le X}f(n)\to0\).
Yet \(f(3n+1)=1\) for every \(n\), so that sign is
predictable with probability one.
A global mean-zero condition cannot replace the fixed-class
conditions used for the second anchor.

\section{Zero-error certificates and dependence of the labels}
\label{sec:labels-certified-exact}
\label{sec:one-one-certificate}

Keep one logarithmically weighted prime from each anchor,
with the draws independent conditional on \(n\).
The joint logarithmic law proved above is
\begin{equation}\label{cert:joint-law}
 (S_M,X_M,Y_M)\Longrightarrow(S,U,V),\qquad
 (S,U,V)\sim\operatorname{Unif}[1,2]
             \otimes\operatorname{Unif}[0,1]^{\otimes2}.
\end{equation}
It determines a zero-error certificate probability and also
reveals a large total-variation dependence between the
exact labels.

\subsection{The optimal zero-error reconstruction probability}

A decoder with abstention is zero-error if
\(\Prb(\widehat n\notin\{n,\bot\})=0\) for each \(M\).
Its success is \(\Prb(\widehat n=n)\), so abstention does
not count as success.
Let \(R_M^{\mathrm{cert}}\) be the supremum of these
success probabilities for observation \((P,Q)\).

\begin{theorem}[The optimal certificate profile]
\label{thm:labels-certificat-optimal}
For \(a=1,3\),
\begin{equation}\label{cert:optimal}
 R_M^{\mathrm{cert}}\longrightarrow3-4\log2
                  =0.2274112777\ldots .
\end{equation}
The observable certificate
\begin{equation}\label{cert:product-event}
 \mathcal C_M^\times
 =\{(p,q):pq>M^2,\ \exists n\in I_M:
                           p\mid n,\ q\mid an+1\}
\end{equation}
attains this limit by returning the unique compatible
origin and abstaining elsewhere.
\end{theorem}

\begin{proof}
Under the true law a compatible origin exists.
The Chinese remainder theorem and \(pq>M^2\) guarantee
uniqueness in \(I_M\).
Since \(\log(PQ)/L=S_M(X_M+Y_M)\), the joint law gives
\begin{align*}
 \Prb(\mathcal C_M^\times)
 &\longrightarrow\Prb(S(U+V)>2)\\
 &=\int_1^2\frac{(2-2/s)^2}{2}\,ds
   =3-4\log2.
\end{align*}
The boundary \(s(u+v)=2\) has limiting measure zero.

Conversely, every compatible origin for an admissible
pair \((p,q)\) has strictly positive likelihood.
A zero-error decoder can therefore answer only if the
origin is unique in \(I_M\).
The CRT class is a progression of step \(d=pq\).
A half-open interval of length \(W_M=M^2-M\) contains
at least \(\lfloor W_M/d\rfloor\) points of any such
progression. Uniqueness forces \(d>W_M/2\). Hence
\[
 R_M^{\mathrm{cert}}\le\Prb(PQ>(M^2-M)/2).
\]
The logarithmic threshold again tends to two.
The absence of mass on \(s(u+v)=2\) gives the matching
upper limit.
\end{proof}

The simpler sufficient condition \(P>M\), \(Q>M\) has
exact limiting mass
\begin{equation}\label{cert:old-threshold}
 \Prb(P>M,Q>M)\longrightarrow
 \int_1^2(1-1/s)^2\,ds
 =\frac32-2\log2=0.1137056389\ldots .
\end{equation}
The product certificate therefore has twice this mass.
The elementary lower bound \(3/2-\sqrt2\) for the
two-threshold event is consistent with this exact value.

The limit \eqref{cert:optimal} also holds if ordinary
termination bits after the first removal are observed
at either or both anchors.
A bit equal to one forces \(n=p\) or \(an+1=q\).
The probability of either event is \(O_a(1/L)\):
Chebyshev's estimate and Abel summation give harmonic
mass \(O_a(1)\) for origins whose relevant anchor is prime,
before division by \(T_M\).
When the observed bits are zero, they can exclude at
most the two origins \(p\) and \((q-1)/a\) from the CRT
class. If only one candidate remains, the original class
contained at most three points, forcing \(d>W_M/4\).
This event has the same limiting mass \(3-4\log2\).
This candidate-count argument also accounts for the
information carried by observing a zero bit.

\subsection{A total-variation separation greater than one half}

Write
\[
 \mathsf P_M=\mathcal L(P,Q),\qquad
 \mathsf Q_M=\mathcal L(P)\otimes\mathcal L(Q).
\]
The confidence selector is
\begin{equation}\label{cert:selector}
 \mathcal A_M=\{(p,q):z_a(p,q)\in I_M,\
                              pq>z_a(p,q)L^4\}.
\end{equation}
We already know \(\mathsf P_M(\mathcal A_M)\to1/2\).

\begin{corollary}[Dependence of the exact prime labels]
\label{cor:labels-tv-half}
We have
\begin{equation}\label{cert:tv}
 \mathsf Q_M(\mathcal A_M)=O_a(1/L),\qquad
 \liminf_M\TV(\mathsf P_M,\mathsf Q_M)
 \ge\frac34-\frac{(\log2)^2}{2}
 =0.5097734930\ldots .
\end{equation}
The same total-variation lower bound holds when
termination bits are added to both label observations.
\end{corollary}

\begin{proof}
The pointwise marginal bounds give, for sufficiently large \(M\),
\(\Prb(P=p)\le42/p\) and \(\Prb(Q=q)\le42/q\).
For each \(z\in I_M\), there are at most
\(\omega(z)\omega(az+1)\ll_a L^2\) compatible prime pairs.
On \(\mathcal A_M\), \(1/(pq)<1/(zL^4)\), so
\[
 \mathsf Q_M(\mathcal A_M)
 \le42^2\sum_{z\in I_M}
       \sum_{\substack{p\mid z,\ q\mid az+1\\pq>zL^4}}
       \frac1{pq}
 \ll_a\frac1{L^2}\sum_{z\in I_M}\frac1z
 =O_a(1/L).
\]
For a stronger test, let
\(\mathcal D_M=\{(p,q):pq\le M\}\).
It is disjoint from \(\mathcal A_M\) for large \(M\).
Under the joint law,
\[
 \mathsf P_M(\mathcal D_M)\longrightarrow
 \Prb(S(U+V)\le1)
 =\int_1^2\frac1{2s^2}\,ds=\frac14.
\]
Each marginal logarithmic size \(\log P/L\), \(\log Q/L\)
converges to \(SU\). On \(0\le t\le1\),
\[
 \Prb(SU\le t)=\int_1^2\frac ts\,ds=t\log2.
\]
Under \(\mathsf Q_M\), these sizes are independent.
Their limit therefore has density \((\log2)^2\)
on the triangle \(u,v\ge0,\ u+v\le1\), yielding
\[
 \mathsf Q_M(\mathcal D_M)\longrightarrow\frac{(\log2)^2}{2}.
\]
The test \(\mathcal A_M\cup\mathcal D_M\) has limiting
probability \(3/4\) under \(\mathsf P_M\) and
\((\log2)^2/2\) under \(\mathsf Q_M\).
Projection onto the labels shows that adding bits
cannot reduce total variation.
\end{proof}

The zero-error certificate recovers a limiting proportion
\(3-4\log2\). The confidence selector accepts a limiting
proportion \(1/2\), with conditional error tending uniformly
to zero but possibly positive at finite \(M\).
These are distinct reconstruction guarantees.

\section{Reconstruction, stability, and the quartic mean}
\label{sec:quartic}

Recovering the origin makes every prescribed sign observable,
but does not determine the mean of that sign.
We record exact covariance identities for the quartic expression
that motivated the observation problem, then show that
successful reconstruction can make the joint observation
maximally unstable under an affine change of origin.

\subsection{Covariance after certified decoding}

Let \(\mathcal O\) be the observation of
Section~\ref{sec:two}, with two diverging budgets, and
let \(e_M\) be the abstention probability of its zero-error
decoder. For the anchors \(n,3n+1\), put
\[
 X=\lambda(3n+1),\qquad
 Y=\lambda(n)\lambda(n+1)\lambda(3n+2),\qquad
 C=XY,\qquad c_M=\E_{\mu_M}C.
\]
Write \(q_X=\E[X\mid\mathcal O]\) and
\(q_Y=\E[Y\mid\mathcal O]\).
On the observable success event, the origin and both signs
are determined, so their conditional covariance is zero.
Elsewhere its absolute value is at most one. Therefore
\begin{equation}\label{eq:cov-zero}
 \E|\Cov(X,Y\mid\mathcal O)|\le e_M\longrightarrow0.
\end{equation}
The full identity is
\begin{equation}\label{eq:cov-decomposition}
 c_M=\E[q_Xq_Y]+\E\Cov(X,Y\mid\mathcal O),\qquad
 |c_M-\E[q_Xq_Y]|\le e_M.
\end{equation}
The unknown quartic mean is transferred into the product
of the conditional means. No limit for \(c_M\) is assumed,
and \eqref{eq:cov-zero} does not imply its cancellation.

\subsection{Covariance after decoding with possible errors}
\label{subsec:covariance-error-decoder}

The asymmetric decoder has no observable certificate of success.
It still gives the following sharp general covariance bound.

\begin{proposition}[A covariance bound from reconstruction error]
\label{prop:covariance-error-decoder}
Let \(\widehat n\) be a deterministic decoder of an
observation \(\mathcal O\), and let
\(e=\Prb(\widehat n\ne n)\), counting abstentions as errors.
For any deterministic signs \(X=X(n)\) and \(Y=Y(n)\),
\begin{equation}\label{cov-error:bound}
 \E|\Cov(X,Y\mid\mathcal O)|\le\gamma(e)\le4e,\qquad
 \gamma(u)=
 \begin{cases}
 4u(1-u),&0\le u\le1/2,\\
 1,&1/2\le u\le1.
 \end{cases}
\end{equation}
Among general probability experiments, this is the best
bound that depends only on the reconstruction error.
\end{proposition}

\begin{proof}
Replace any abstention by a fixed candidate origin to
obtain a decoder \(\overline n\) with error at most \(e\).
Set
\[
 \epsilon(\mathcal O)=\Prb(n\ne\overline n\mid\mathcal O),
 \qquad
 r_X(\mathcal O)=
 \Prb(X(n)\ne X(\overline n)\mid\mathcal O).
\]
Then \(0\le r_X\le\epsilon\), and
\(\operatorname{Var}(X\mid\mathcal O)=4r_X(1-r_X)\).
The function \(4r(1-r)\) increases on \([0,1/2]\) and
is bounded by one on \([0,1]\), so
\[
 \operatorname{Var}(X\mid\mathcal O)\le\gamma(\epsilon),
 \qquad
 \operatorname{Var}(Y\mid\mathcal O)\le\gamma(\epsilon).
\]
Conditional Cauchy--Schwarz gives
\(|\Cov(X,Y\mid\mathcal O)|\le\gamma(\epsilon)\).
The function \(\gamma\) is increasing and concave;
Jensen's inequality yields
\[
 \E\gamma(\epsilon)
 \le\gamma(\E\epsilon)\le\gamma(e).
\]

For sharpness when \(e\le1/2\), take a constant observation,
two origins with probabilities \(1-e,e\), a decoder choosing
the first, and \(X=Y\) with opposite signs on the two origins.
Their covariance is \(4e(1-e)\).
For \(e\ge1/2\), use origins of masses
\(1-e\), \(e-1/2\), and \(1/2\), carrying signs \(+1,+1,-1\).
The decoder chooses the first origin; \(X=Y\) is balanced,
with covariance one. Omit zero masses at endpoints.
At \(e=1\), the decoder may choose a candidate outside
the support. These examples attain the bound.
\end{proof}

Applied to the quartic signs and the asymmetric decoder
of Section~\ref{sec:asym}, the proposition gives
\begin{equation}\label{cov-error:quartic}
 \left|c_M-\E\bigl[\E(X\mid\mathcal O)\E(Y\mid\mathcal O)\bigr]\right|
 \le\gamma(e_M)\le4e_M\longrightarrow0.
\end{equation}
One diverging budget and one auxiliary prime suffice,
under any admissible coupling.
The bound for the quartic harmonic mean in
\cite[Theorem~1.1]{PoulyQuartic} also applies to \(\mu_M\), since
\(T_M\sim\log M\to\infty\). Thus in either decoding regime above,
\[
 \limsup_{M\to\infty}
 \bigl|\E[q_Xq_Y]\bigr|\le\frac{196567331}{402653184}.
\]
Here the expectation is taken before the absolute value.

\subsection{An explicit instability of the joint observation}

First use the zero-error decoder from Section~\ref{sec:two},
with mean abstention probability \(e_M\).
Fix a prime \(p\equiv1\pmod3\), and define
\[
 g_p(n)=pn+(p-1)/3,\qquad
 3g_p(n)+1=p(3n+1).
\]
For every origin \(k\ge1\), let \(\mathsf J_M(k)\) be the
joint observation kernel, using the same budgets and the
same decoding window \(I_M\).
The decoder \(\mathcal D_M\) takes values in
\(I_M\cup\{\bot\}\). Put
\[
 \varepsilon_M(k)=
 \Prb_{\mathsf J_M(k)}(\mathcal D_M\ne k).
\]
It equals one outside \(I_M\), and
\(\E_{\mu_M}\varepsilon_M(n)=e_M\).
When \(g_p(n)\in I_M\), the transported harmonic mass
divided by \(\mu_M(g_p(n))\) is \(g_p(n)/n\le2p\).
The outgoing boundary has mass \(b_{M,p}=O_p(1/L)\), so
\[
 \E_{\mu_M}\varepsilon_M(g_p(n))
 \le2pe_M+b_{M,p}.
\]
The test \(\{\mathcal D_M=n\}\) distinguishes the two
origins, giving
\begin{equation}\label{eq:joint-dilation-tv}
 \E_{\mu_M}\TV(\mathsf J_M(n),\mathsf J_M(g_p(n)))
 \ge1-(1+2p)e_M-b_{M,p}\longrightarrow1.
\end{equation}

A single global sign table also witnesses the instability.
Define \(\Psi_M(t)=\lambda(3\mathcal D_M(t)+1)\) when
the decoder answers, and \(\Psi_M(t)=0\) on abstention.
Let \(a_M(k)=\E_{\mathsf J_M(k)}\Psi_M\).
For \(k\in I_M\), zero-error decoding gives
\[
 a_M(k)=(1-\varepsilon_M(k))\lambda(3k+1).
\]
Complete multiplicativity and \(\lambda(p)=-1\) imply
\begin{equation}\label{eq:joint-dilation-test}
 \E_{\mu_M}|a_M(g_p(n))-a_M(n)|
 \ge2-(1+2p)e_M-2b_{M,p}\longrightarrow2.
\end{equation}
Thus common reconstruction yields maximal separation
of the observation kernels and maximal instability of
a bounded signed test.
The prime \(p\) is fixed; no uniformity in a moving prime
is asserted.

For the asymmetric decoder, let \(e_M\) now count both
wrong answers and abstentions.
Under origin \(n\), output \(n\) has probability at least
\(1-\varepsilon_M(n)\), whereas under the distinct origin
\(g_p(n)\) it has probability at most
\(\varepsilon_M(g_p(n))\).
The same transport argument proves
\eqref{eq:joint-dilation-tv}.
For the global sign table, use instead
\[
 |a_M(k)-\lambda(3k+1)|\le2\varepsilon_M(k).
\]
This holds within the window and also trivially outside,
where \(\varepsilon_M(k)=1\). Consequently
\begin{equation}\label{eq:budget-asym-dilation-test}
 \E_{\mu_M}|a_M(g_p(n))-a_M(n)|
 \ge2-2(1+2p)e_M-2b_{M,p}\longrightarrow2.
\end{equation}
The extra factor two accounts for possible wrong answers.
One diverging budget and one auxiliary prime therefore
also suffice for maximal instability.
\clearpage
\part{Complete small-prime information and communication}
\label{part:communication}

\section{Reconstruction from a cofactor and three small-prime parts}
\label{comm:reconstruction}

The preceding experiments reveal a prescribed number of prime labels.
We now change the information supplied: one observer knows the entire
rough cofactor of the origin, while another knows the complete small-prime
parts of three neighbouring forms. The reconstruction threshold is then
set by the amount of information hidden in the central small-prime part
and by the congruences supplied by the neighbours.

For $w\ge2$ and $m\ge1$, write
\[
 s_w(m)=\prod_{p\le w}p^{v_p(m)},\qquad r_w(m)=m/s_w(m).
\]
Throughout this part, $n$ has harmonic distribution on
$I=(U,V]\cap\mathbb N$, where $1\le U<V$,
\begin{equation}\label{comm:regime}
 H_I=\sum_{n\in I}\frac1n,\quad
 \ell=\log(V/U)\longrightarrow\infty,\quad
 y,z\longrightarrow\infty,\quad
 \log(2\max(y,z))=o(\ell).
\end{equation}
Alice observes $v=r_y(n)$. Bob observes the ordered triple
\[
 S=(S_1,S_2,S_3),\qquad
 S_j=s_z(L_j(n)),\qquad
 (L_1(n),L_2(n),L_3(n))=(n+1,3n+1,3n+2).
\]
All valuations, including their multiplicities, are included in these
integers. Local computation is unrestricted. Public randomness is
independent of $n$. A budget of $b$ bits means at most $2^b$ possible
messages in a one-message protocol. For interaction, terminal incoming
bit strings are prefix-free; the stopping rule conveys no extra uncounted
information.

Let $D$ have the Dickman probability distribution, normalised by
\begin{equation}\label{comm:dickman-laplace}
 \E e^{-sD}=\exp\left(\int_0^1(e^{-su}-1)\frac{du}{u}\right),
 \qquad s\ge0.
\end{equation}
Thus its density is $e^{-\gamma}\rho(x)$ on $x>0$, where $\rho$ is the
Dickman--de Bruijn function and $\gamma$ is Euler's constant. In particular
$\rho$ itself is not the probability density. For independent copies
$D_0,D_1,D_2,D_3$, put
\begin{equation}\label{comm:P}
 P(t,\tau)=\Prb\{D_0<t,\ D_0<\tau(D_1+D_2+D_3)\},
 \qquad t,\tau\in[0,\infty].
\end{equation}
An inequality against $+\infty$ imposes no restriction; if $t=0$ or
$\tau=0$, this probability is zero.

\begin{theorem}[Optimal reconstruction with complete small-prime data]
\label{comm:thm-reconstruction}
Suppose that
\[
 \frac{\log z}{\log y}\longrightarrow\tau,\qquad
 \frac{b}{\log_2y}\longrightarrow t,
 \qquad t,\tau\in[0,\infty].
\]
The supremum of $\Prb(\widehat n=n)$ over protocols in which Bob sends at
most $b$ bits to Alice tends to $P(t,\tau)$. This remains true if Alice
may send arbitrarily many bits in the opposite direction. One message
from Bob to Alice already attains the limit.

The attaining protocol can allow an erasure and satisfy
\[
 \Prb(\widehat n=n)\longrightarrow P(t,\tau),\qquad
 \Prb(\widehat n\notin\{n,\bot\})\longrightarrow0.
\]
When the two inputs are pooled, the optimal success probability tends to
$P(\infty,\tau)$, with the same vanishing-error selection property.
\end{theorem}

The theorem is about identifying the complete integer. Its upper bound
uses a counting restriction on possible outputs, and therefore also
covers interaction. The corresponding upper bound for predicting only
$\lambda(n)$ will require a different argument and will be proved for
one message in Section~\ref{comm:message}.

\subsection{A product model for the harmonic origin}

The first step removes the moving boundary $av\in I$ without conditioning
away the information we are trying to measure. Set
\[
 m_y=\prod_{p\le y}(1-p^{-1}),\qquad
 \pi_y(a)=\frac{m_y}{a}\mathbf1_{P^+(a)\le y}.
\]
Here $P^+(1)=1$. Let $\nu_{I,y}$ be harmonic measure on the integers
$v\in I$ with no prime factor at most $y$.

The reciprocal-weight model $\pi_y$, its independent geometric
valuations, and its marginal Dickman limit are classical; see
\cite[Proposition~1 and Theorem~1]{Pinsky}. For the representation of a
harmonic sample on $[1,N]$ by geometric valuations conditioned on their
product, see \cite[Proposition~4.1 and Section~4.3]{JaramilloYang}.
The comparison below concerns the joint smooth part and rough cofactor
on a moving harmonic window, without retaining a conditioning on their
product.

\begin{lemma}[Harmonic factorisation with a moving cutoff]
\label{comm:factorisation}
The joint law of $(s_y(n),r_y(n))$ is at total variation distance
$O(\log(2y)/\ell)$ from $\pi_y\otimes\nu_{I,y}$.
The constant is absolute, and the estimate holds uniformly over all
bounded functions of the two entries, including functions of their product.
\end{lemma}

\begin{proof}
Write $S(J)=\sum_{v\in J,\,P^-(v)>y}1/v$ for an interval $J$ of
logarithmic width $w$. Under $\pi_y$,
\[
 \E\log a=\sum_{p\le y}\frac{\log p}{p-1}\ll\log(2y).
\]
Consequently $\sum_{a\le y^C,\,P^+(a)\le y}1/a\ge(2m_y)^{-1}$ for a
sufficiently large absolute $C$. Products of these $a$ with rough
$v\in J$ are all distinct, by unique factorisation, and lie in an
interval of logarithmic width at most $w+C\log y$. Comparing harmonic
masses gives
\begin{equation}\label{comm:rough-window}
 S(J)\ll m_y(1+w+\log(2y)).
\end{equation}
Unique factorisation also gives $m_yH_I=\E_{\pi_y}S(I/a)$. The symmetric
difference of $I$ and $I/a$ consists of at most two intervals of
logarithmic width at most $\log a$. Hence
\[
 \E_{\pi_y}S(I\mathbin\triangle I/a)\ll m_y\log(2y),\qquad
 S(I)=m_yH_I+O(m_y\log(2y)).
\]
The exact joint weights are $(avH_I)^{-1}\mathbf1_{av\in I}$ on smooth
$a$ and rough $v$. The product model replaces this support by $v\in I$
and its normalisation by $S(I)/m_y$. The preceding symmetric-difference
bound and normalisation estimate prove the result, since
$H_I=\ell+O(1)$.
\end{proof}

\subsection{The four logarithmic sizes}

\begin{lemma}[Joint Dickman limit]\label{comm:joint-dickman}
In the physical harmonic experiment,
\begin{equation}\label{comm:four-sizes}
 \left(\frac{\log s_y(n)}{\log y},
       \frac{\log S_1}{\log z},
       \frac{\log S_2}{\log z},
       \frac{\log S_3}{\log z}\right)
 \ \Longrightarrow\ (D_0,D_1,D_2,D_3).
\end{equation}
The four limiting variables are independent, continuous, and positive
almost surely.
\end{lemma}

\begin{proof}
On a dyadic interval $[X,2X]$, first keep only primes in $(w^\delta,w]$
at a site with threshold $w$, with $\delta>0$ fixed. Partition
$[\delta,1]$ into intervals and count primes in the corresponding ranges
of $\log p/\log w$. Joint factorial moments of every fixed order $k$
converge to those of independent Poisson counts with means $\int du/u$.
Indeed, distinct assigned primes impose one residue class by the Chinese
remainder theorem, with density $1/\prod p$ and counting error $O(1/X)$.
The sum of these errors is $O_k(\max(y,z)^k/X)$. A prime greater than $3$
cannot divide two of the four forms $n,n+1,3n+1,3n+2$; the unwanted
independent-model collisions have total weight
$O_k(\sum_{p>\min(y,z)^\delta}p^{-2})=o(1)$. Mertens' theorem gives the
claimed means. Poisson laws are determined by their moments.

Discard dyadic intervals with
$\log X\le\sqrt{\ell\log(2\max(y,z))}$; their harmonic mass is $o(1)$.
On the remaining intervals the errors above are uniform. Partial
summation supplies the harmonic weight; boundary intervals cost
$O(1/\ell)$. Repeated prime powers contribute $O(1/\log w)$ to each
normalised logarithm, and primes at most $w^\delta$ contribute
$O(\delta)+o(1)$, using $\sum_{p\le u}\log p/p\ll\log(2u)$.
The primes $2,3$ can be treated directly from their valuations.
Refining the partition and then letting $\delta\downarrow0$ gives four
independent integrals of $u$ against Poisson processes of intensity
$du/u$ on $(0,1]$. Their Laplace transform is
\eqref{comm:dickman-laplace}.

The largest point of one such process is uniform on $(0,1)$.
Conditional on it, the smaller points are an independent rescaled copy.
Thus $D\overset d=W(1+D')$, where $W$ is uniform and independent of
$D'\overset d=D$. This also proves continuity and positivity.
\end{proof}

\subsection{Two necessary conditions for reconstruction}

Set $a=s_y(n)$ and $P=S_1S_2S_3$. Fix $v$ and the public randomness.
At most $2^b$ possible incoming terminal strings give at most $2^b$
possible outputs. This remains true with interaction, since Alice can
reconstruct her own outgoing messages from $v$ and the received history.
Under the product model of Lemma~\ref{comm:factorisation}, each
$a>y^{t+\epsilon}$ has mass at most $m_y/y^{t+\epsilon}$.
For $t<\infty$, the total success mass on that set is therefore $o(1)$,
uniformly in $v$.

Pooling both inputs leaves a second obstruction. For fixed $v$ and a
fixed triple $(s_1,s_2,s_3)$ a decoder can identify at most one $a$.
Furthermore
\[
 \#\{(s_1,s_2,s_3)\in\mathbb N^3:s_1s_2s_3\le H\}
 \le H(1+\log H)^2.
\]
In the slice $y^{j\eta}\le P<y^{(j+1)\eta}$, successful origins with
$a>Py^{2\eta}$ therefore have total mass
\[
 O\left(m_y(1+(j+1)\eta\log y)^2y^{-\eta}\right).
\]
First restrict to $a\le y^K$, with fixed $K$, and use
$O(K/\eta+1)$ slices; then let $K\to\infty$ by tightness in
\eqref{comm:four-sizes}. Up to $o(1)$ mass, success requires both
$\log_y a\le t+\epsilon$ and $\log_y a\le\log_y P+2\eta$.
Lemma~\ref{comm:joint-dickman}, followed by
$\epsilon,\eta\downarrow0$, proves the upper bound of
Theorem~\ref{comm:thm-reconstruction}, including $t=0$ or $\tau=0$.

\subsection{Congruences, a hash, and a reliable answer}

Remove the factors $2,3$ from $S_j$ and denote the results by $S_j^\circ$.
These are pairwise coprime and each is coprime to $v$ and to the slope
of its form. This follows from the determinants of the four affine
forms. Put $P^\circ=\prod_jS_j^\circ$. If $L_j(n)=h_jn+k_j$, the
congruences
\[
 h_jva+k_j\equiv0\pmod{S_j^\circ},\qquad 1\le j\le3,
\]
specify one residue $a_*(v,S)\in\{1,\ldots,P^\circ\}$. When
$a\le P^\circ$, it equals $a$. The removed factors have logarithm
$O_{\Prb}(1)$, so they do not change the normalised limit. For
$\tau=\infty$, $\log P^\circ/\log y\to\infty$ in probability.

Fix $0<t'<t$. Alice enumerates integers $a'\le y^{t'}$, computes
$S(va')$, rejects $va'\notin I$, and retains only
$a'=a_*(v,S(va'))$. The triples in her resulting list are distinct.
Bob sends a public pairwise-independent uniform $b$-bit hash of his
triple, using the universal-hashing principle of \cite{CarterWegman}.
On $a\le y^{t'}$ and $a\le P^\circ$, the true candidate is in
the list, and a false hash collision has probability at most
$y^{t'}2^{-b}=o(1)$. The joint limit and $t'\uparrow t$ give the lower
bound. At $t=\infty$ use any finite $t'$ and then let it increase.

For the vanishing-error assertion, also require
\[
 a'\le y^K,\qquad P^\circ(S(va'))\ge a'y^\eta
\]
with fixed $K<\infty$ and $\eta>0$, and output an erasure unless the
hashed list has one member. Suppose the true $a\le y^K$ and a false
$a'\ne a$ has exactly the same triple. Then
\[
 d=P^\circ(S(va'))\mid |a-a'|,\qquad d\ge a'y^\eta.
\]
In the independent product model, rough $v<y^{K+1}$ have mass
$O_K(\log(2y)/\ell)$. For the remaining $v$, any residue class modulo
$d\le y^K$ has probability $O(\log(2y)/d)$: on a dyadic interval
$[X,2X]$ with $X\ge y^{K+1}/2$, omit roughness for the numerator and
divide by the harmonic rough mass
$m_y(\ell+O(1+\log y))$.
For fixed $a,a'$, distributing the prime powers of $d$ among three
sites gives at most $3^{\omega(d)}$ classes for $v$. There are no classes
if a prime of $d$ divides $a$. The probability of any false candidate
with the same triple is consequently
\[
 \ll\log(2y)
 \sum_{\substack{1\le a'\le y^K\\a'\ne a}}
 \frac1{a'y^\eta}\sum_{d\mid |a-a'|}3^{\omega(d)}
 \le y^{-\eta+o_K(1)}.
\]
Here $\sum_{d\mid m}3^{\omega(d)}=\prod_{p^e\Vert m}(1+3e)
\le d_2(m)^2=m^{o(1)}$, uniformly for $m\le y^K$.
Distinct-triple hash collisions cost the previous $y^{t'}2^{-b}$.
Take the limit in the window first, then $K\uparrow\infty$,
$t'\uparrow t$, and $\eta\downarrow0$, and use a slow diagonal choice.
All limiting boundaries have probability zero. This proves the theorem.

\section{Cancellation when the congruence information is too small}
\label{comm:central-cancellation}

Reconstruction alone gives a lower bound for sign prediction: on a
reliably decoded origin, return its sign; on an erasure, return a fair
sign. An upper bound must rule out predicting a parity without learning
the integer. We first do this when all inputs are pooled and the
neighbouring small-prime parts give a modulus smaller than the hidden
central part.

The proof works for a fixed collection
$L_j(n)=h_jn+k_j$, $1\le j\le m$, with positive integer slopes and
intercepts, pairwise nonproportional. In this section suppose
$z\ge2$, $\log(2z)=O(\log y)$, and retain
$\log(2\max(y,z))=o(\ell)$. Write
\[
 a=s_y(n),\quad v=r_y(n),\quad s_j=s_z(L_j(n)),\quad
 q(\boldsymbol s)=\operatorname{lcm}(s_1,\ldots,s_m).
\]

\begin{proposition}[Cancellation below the reconstruction threshold]
\label{comm:below-crt}
Fix $0<u_1<u_2<\infty$ and $0<\eta<1$. For
\[
 E=\{y^{u_1}<a\le y^{u_2},\quad q(\boldsymbol s)\le a^{1-\eta}\},
\]
one has
\begin{equation}\label{comm:central-zero}
 \sup_{|F|\le1}\left|
 \E_I\lambda(n)\mathbf1_EF(v,\boldsymbol s)\right|=o(1).
\end{equation}
The supremum includes functions depending on the window and on the
entire exact valuation tables.
\end{proposition}

\subsection{The signed smooth sequence and its progression estimate}

Lemma~\ref{comm:factorisation} permits independent $a\sim\pi_y$ and
$v\sim\nu_{I,y}$. Partition the permitted values of $a$ into intervals
$J\subset[A,2A]$ with $A\asymp y^u$, $u\in[u_1,u_2]$. We prove an
$o(1)$ bound after division by $A$, uniformly over these intervals.
There are $O(\log y)$ of them, and the Euler weight
$m_y\ll1/\log y$ pays this number. Absorb $\lambda(v)$ into $F$.

On one such interval set
$f(a)=\lambda(a)\mathbf1_{P^+(a)\le y}$ and use the exact convolution
\[
 f=\lambda*(\mu^2\mathbf1_{P^->y}).
\]
Retain terms $a=bd$ with $b>Y_0=\exp(\sqrt{\log y})$; call the
result $g(a)$. Since $a\le2y^{u_2}$, $|g(a)|\le2^{u_2+2}$.
The upper-bound sieve for rough $d$ gives
\begin{equation}\label{comm:truncation}
 \frac1A\sum_{a\sim A}|f(a)-g(a)|
 \ll_{u_2}\frac{1+\log Y_0}{\log y}=o(1).
\end{equation}
Indeed an omitted term has $d>1$, and, when $A/b\ge y/2$,
the number of rough $d\in(A/b,2A/b]$ is $O(A/(b\log y))$;
when $2A/b<y$ there are no such terms. This error is removed before
any quadratic estimate.

We shall use the following form of dispersion.
For fixed $\delta>0$, $C,H>0$ and $T\le A^{1-\delta}$,
\begin{equation}\label{comm:progression-dispersion}
 \sum_{Q\le T}d_2(Q)^C\sum_{r\bmod Q}
 \max_{A\le x\le2A}
 \left|\sum_{\substack{A<a\le x\\a\equiv r\pmod Q}}g(a)\right|^2
 \ll_{\delta,C,H,u_1,u_2}A^2(\log A)^{-H}.
\end{equation}
Here and below $a\sim A$ means $A<a\le2A$.
For completeness, first omit the divisor weight and the maximum.
Additive Parseval, grouping fractions by their reduced denominators,
bounds the sum by
\[
 O(\log(2A))\sum_{r\le T}\frac1r
 \sum_{h\bmod r}^{*}
 \left|\sum_{A<a\le x}g(a)e(ha/r)\right|^2.
\]
For $r\le(\log A)^G$, open the convolution defining $g$.
Siegel--Walfisz for $\lambda$ in each residue class, followed by partial
summation, bounds each inner sum by
$O_{G,B}(A(\log A)^{-B})$ for any $B$. The remaining Liouville factor
has argument above $Y_0$, so its logarithm is at least a constant times
$\sqrt{\log A}$; the modulus remains polylogarithmic at this scale.
The sum of $1/d$ over squarefree rough $d\le2A$ is $O_{u_2}(1)$.
The classical estimate for $\lambda$ follows from
$L(2s,\chi^2)/L(s,\chi)$ and the usual zero-free region; see
\cite[Chapter~5]{IwaniecKowalski}.

On a remaining denominator interval $R<r\le2R$, the additive large
sieve~\cite[Chapter~7]{IwaniecKowalski} gives
\[
 O_{u_2}\bigl(\log(2A)(A+4R^2)A/R\bigr).
\]
For $(\log A)^G\le R\le A^{1-\delta}$ this saves any prescribed
logarithmic power when $G$ is large enough. Cauchy--Schwarz reintroduces
$d_2(Q)^C$, using the trivial bound $O_{u_2}(A^2/Q+A)$ and the classical
divisor-moment estimates. Finally discretise $x$ with spacing
$A/(\log A)^J$. The grid costs $O((\log A)^J)$; the discretisation error
in each residue class is $O_{u_2}(1+A/(Q(\log A)^J))$. Its squared,
weighted total is
$O((T^2+A^2/(\log A)^{2J})(\log A)^{C'})$.
Choose $J$ first, then $G$ and the Siegel--Walfisz powers. This proves
\eqref{comm:progression-dispersion}, also for bounded-variation interval
weights by partial summation.

\subsection{Exact cells and a uniform sieve transfer}
\label{comm:exact-cells}

We first isolate the comparison needed here and in
Section~\ref{comm:message}. The remainder is summed over the exact
valuation cells before any inverse probability is introduced.

\begin{lemma}[Uniform sieve transfer for exact valuation cells]
\label{comm:uniform-sieve}
Fix an integer $r\ge1$, positive integers $c_1,\ldots,c_r$, and a
modulus $Q_0\ge1$. Let $H_1,\ldots,H_r$ be arbitrary positive integers,
let $\xi\bmod Q_0$ be fixed, and put
\[
 {\mathsf S}_{\boldsymbol H}(v)
       =\bigl(s_z(H_iv+c_i)\bigr)_{i=1}^r,\qquad
 w=2\max(y,z),\qquad m_y=\prod_{p\le y}(1-p^{-1}),
\]
where $y\ge1$ and $z\ge2$; for $1\le y<2$ the product is one.
Let $X_0\ge3$, $1\le B\le X_0^{1/4}$, and let $\mathcal T$ be any
collection of $z$-smooth tuples $\boldsymbol d=(d_1,\ldots,d_r)$
with
\[
 q(\boldsymbol d)=\operatorname{lcm}(d_1,\ldots,d_r)\le B.
\]
Write $P_{\boldsymbol d}$ for the probability of
$v\equiv\xi\pmod{Q_0}$ and
$\mathsf S_{\boldsymbol H}(v)=\boldsymbol d$ when the local
coordinates of $v$ are independent Haar units at $p\le y$ and Haar
integers at $p>y$. These probabilities may have total mass less than
one because of the fixed congruence and the truncation.

There are constants $c,C,s_0>0$, depending only on
$r,\boldsymbol c,Q_0$, such that, if
$\log X_0/\log w\ge s_0$, then for every $X\ge X_0$, with
$\epsilon_X=\exp(-c\log X/\log w)$,
\begin{equation}\label{comm:sieve-count}
 \left|\frac{N_{\boldsymbol d}(X)}X-m_yP_{\boldsymbol d}\right|
 \le C\epsilon_Xm_yP_{\boldsymbol d}
       +R_{\boldsymbol d}(X),
\end{equation}
where $N_{\boldsymbol d}(X)$ counts positive integers $v\le X$ satisfying the
cell, the fixed congruence, and $P^-(v)>y$. The remainders can be
chosen nonnegative with
\begin{equation}\label{comm:sieve-remainder}
 \sum_{\boldsymbol d\in\mathcal T}R_{\boldsymbol d}(X)
       \le C B X^{-11/12}(\log(2X))^C.
\end{equation}
All constants are independent of the moving slopes $H_i$, the
particular cells, and their collection $\mathcal T$. A cell of zero
local mass has zero physical count.

For the harmonic application, suppose
$\log w=o(\log X_0)$ and $\log X_0=o(\ell)$, where
$I=(U,V]$, $1\le U<V$, and $\ell=\log(V/U)\to\infty$. Set
\[
 T=\max(U,X_0),\qquad
 \mathcal N_{I,y}=\sum_{\substack{v\in I\\P^-(v)>y}}\frac1v,\qquad
 \vartheta_I=\frac{m_y\log(V/T)}{\mathcal N_{I,y}}.
\]
Then
$\vartheta_I=1+O((\log X_0+\log(2y))/\ell)=1+o(1)$,
independently of the slopes and cells.
Write
\[
 p_{\boldsymbol d}^{I}
 =\nu_{I,y}\{v>T,\ v\equiv\xi\pmod{Q_0},\
              \mathsf S_{\boldsymbol H}(v)=\boldsymbol d\}.
\]
For arbitrary complex weights $h_{\boldsymbol d}$ one has
\begin{align}
 \left|\sum_{\boldsymbol d\in\mathcal T}h_{\boldsymbol d}
        (p_{\boldsymbol d}^{I}-\vartheta_I P_{\boldsymbol d})\right|
 &\le C\epsilon_{X_0}\sum_{\boldsymbol d\in\mathcal T}
                       |h_{\boldsymbol d}|P_{\boldsymbol d}
 \notag\\
 &\quad+C\|h\|_\infty
       \frac{B X_0^{-11/12}(\log(2X_0))^C}{m_y\ell}.
 \label{comm:sieve-harmonic}
\end{align}
The probability on the left is not renormalised after discarding
$v\le X_0$. A fixed congruence of positive local mass can instead be
conditioned on, at the cost of a constant depending on $Q_0$.

Finally, in the local rough model,
\begin{equation}\label{comm:sieve-rankin}
 \E\left(\prod_{i=1}^r s_z(H_iv+c_i)\right)^{1/(4r\log(2z))}
       \ll_{r,\boldsymbol c}1.
\end{equation}
Consequently a product cutoff
$\prod_i d_i\le X_0^\kappa$, $0<\kappa\le1/4$ fixed, discards
$o(1)$ mass in both the local and harmonic physical models.
After controlling this cutoff, their full table laws are at total variation
distance $o(1)$ after the negligible deletion of $v\le X_0$.
These assertions include $y=1$, when no roughness is imposed.
\end{lemma}

\begin{proof}
Fix a tuple and put $q=q(\boldsymbol d)$ and
$Q=\operatorname{lcm}(q,Q_0)$. If
$d_i\mid H_iv+c_i$ is soluble, then
$\gcd(H_i,d_i)\mid c_i$. There are therefore at most
$\prod_i c_i$ simultaneous residue classes for $v$ modulo $q$.
Intersecting with the prescribed class modulo $Q_0$ gives at most
the same number of classes $v=b+Qt$. This bound does not depend on
any $H_i$.

On such a class the quotient forms
\[
 F_i(t)=\frac{H_i(b+Qt)+c_i}{d_i}
\]
have integer coefficients. The exact table condition is
$p\nmid F_i(t)$ for every $p\le z$, and roughness additionally
requires $p\nmid b+Qt$ for $p\le y$. At a prime, a quotient with
both coefficients divisible by $p$ makes the class impossible;
a quotient with zero slope and nonzero constant modulo $p$
forbids no residue. Every remaining quotient forbids one residue.
Let $\Omega_p$ be the union of these forbidden residues and write
$\rho(p)=|\Omega_p|$. If $\rho(p)=p$ for some $p$, the class has
zero mass in both models and is discarded. In all other classes,
\[
 0\le\rho(p)<p,\qquad \rho(p)\le r+1.
\]
This treatment includes the contents of the quotient forms.
It also includes the extra $p$-adic digit needed for an exact
valuation: after the division by $d_i$, exclusion of a root of
$F_i$ modulo $p$ is precisely exclusion of divisibility by the
next power of $p$. When other forced divisibilities already fix
that digit, the quotient is constant modulo $p$ and the preceding
two cases apply.

For $2\le u\le t$, Mertens' product estimate gives, uniformly in
the surviving class,
\[
 \prod_{u<p\le t}(1-\rho(p)/p)^{-1}
 \le\left(\frac{\log t}{\log u}\right)^{r+1}
                     \left(1+\frac{C_r}{\log u}\right).
\]
Indeed, above $2r+2$ each factor is at most
$(1-1/p)^{-(r+1)}(1+O_r(p^{-2}))$.
The finitely many smaller primes are absorbed by increasing $C_r$,
since each surviving factor is at most $p$. Thus the dimension and
the constant in this sieve condition are independent of the
moving slopes, their common factors, and the forced modulus.

Apply the fundamental lemma of the sieve in this fixed dimension,
in its upper- and lower-weight form
\cite[Section~6.4, pp.~158--160]{IwaniecKowalski}.
More explicitly, at level $D=X^{1/12}$ it supplies weights
$\lambda_d^-$ and $\lambda_d^+$, of modulus at most one, supported
on squarefree $d\le D$ with primes at most $w$, which bracket
the indicator of avoiding every $\Omega_p$. Their local
expectations both equal
\[
 V_b\bigl(1+O_r(e^{-c\log D/\log w})\bigr),
 \qquad V_b=\prod_{p\le w}(1-\rho(p)/p).
\]
The parameter $\log D/\log w=\log X/(12\log w)$ exceeds the
required fixed threshold by our choice of $s_0$. For each $d$,
the Chinese remainder theorem gives
$\rho(d)=\prod_{p\mid d}\rho(p)$ residue classes for $t\bmod d$.
Each becomes a progression of modulus $Qd$ in $v$ and has
count $X/(Qd)+O(1)$. Hence the count on the base class is
\[
 \frac XQ V_b\bigl(1+O(\epsilon_X)\bigr)
       +O\left(\sum_{d\le D}(r+1)^{\omega(d)}\right),
\]
with the error interpreted through the two bounds. The final
sum is $O_r(D(\log(2D))^C)$.

The exact profinite mass of this base class and all its
exclusions is $V_b/Q$. Summing the base classes gives exactly
$m_yP_{\boldsymbol d}$, since conditioning the ordinary local
integer on roughness changes its mass by $m_y$. This proves
\eqref{comm:sieve-count}. For each $q$ there are at most
$d_2(q)^r$ tuples with $\operatorname{lcm}(d_1,\ldots,d_r)=q$.
Thus the sum of all absolute progression-count errors is at most
\[
 C\sum_{q\le B}d_2(q)^r
       \sum_{d\le D}(r+1)^{\omega(d)}
       \ll B D(\log(2BD))^C.
\]
Equivalently, on regrouping by the final modulus $Qd$ the
multiplicity is bounded by a fixed divisor power. Division by
$X$, using $B\le X^{1/4}$, gives
\eqref{comm:sieve-remainder}. No primorial enters this count.

For the harmonic assertion, apply Abel summation to
$N_{\boldsymbol d}(x)-m_yP_{\boldsymbol d}x$ on $(T,V]$.
The relative part of \eqref{comm:sieve-count}, including the two
boundary terms, costs at most
\[
 C\epsilon_{X_0}m_yP_{\boldsymbol d}
                       \bigl(2+\log(V/T)\bigr).
\]
For the absolute part, sum over cells first. Its two boundary
terms and integral are bounded by
\[
 C B T^{-11/12}(\log(2T))^C
       \ll B X_0^{-11/12}(\log(2X_0))^C.
\]
Here and below the last comparison is for sufficiently large
$X_0$. Lemma~\ref{comm:factorisation} gives
$\mathcal N_{I,y}=m_y\ell(1+O(\log(2y)/\ell))$; for $y=1$
this is the ordinary harmonic-sum estimate.
Dividing by this mass proves \eqref{comm:sieve-harmonic}.
Also $\log(V/T)=\ell+O(\log X_0)$, proving
$\vartheta_I=1+o(1)$. These estimates remain uniform when
$\log U$ is much larger than $\ell$.

To prove \eqref{comm:sieve-rankin}, put
$\alpha=1/(4r\log(2z))$ and use H\"older across the $r$ forms.
At a prime not dividing $c_i$,
the tail probability of a positive valuation of $H_iv+c_i$ is
at most $2p^{-e}$ at level $e$, uniformly in $H_i$ and in whether
$v_p$ is Haar or a Haar unit. At primes dividing $c_i$, the same
bound holds after shifting the valuation by $v_p(c_i)$.
Consequently the local moment with exponent $r\alpha$ is bounded,
apart from these fixed factors, by
\[
 1+2\frac{p^{r\alpha}-1}{p-p^{r\alpha}}
       =1+O\left(\frac{\alpha\log p}{p}\right).
\]
Independence over primes and
$\sum_{p\le z}\log p/p\ll\log(2z)$ give a bounded product.
Markov's inequality therefore bounds the local tail beyond a
product cutoff $B_0$ by
$C\exp(-\log B_0/(4r\log(2z)))$.

Apply \eqref{comm:sieve-harmonic} with $|h|\le1$ on the retained
product cells, which all have $q\le B_0$. The same counting
argument with only the roughness condition estimates the total
retained-$v$ mass. Subtracting the small-cell mass from that
total bounds the physical table tail by its local counterpart
plus the same errors. With $B_0=X_0^\kappa$, these errors tend
to zero: the absolute term is
$X_0^{\kappa-11/12+o(1)}/\ell$, since
$m_y^{-1}\ll\log(2y)=X_0^{o(1)}$.
The deleted low-$v$ mass is
$O((\log X_0+\log(2y))/\ell)=o(1)$ by
\eqref{comm:rough-window}. The weighted bound on the small
cells and the two tail bounds prove the total variation
assertion. A positive fixed congruence has local rough mass
bounded below in terms of $Q_0$, so conditioning preserves
these conclusions.
\end{proof}

Put $\beta=1-\eta$, $Q_*=(2A)^\beta$, and
\[
 w_q(a)=\frac A a\mathbf1_{a\in J,\ a\ge q^{1/\beta}},\qquad
 W_{\boldsymbol s}(v)=\frac1A\sum_{a\sim A}
   g(a)w_{q(\boldsymbol s)}(a)
   \mathbf1_{S(av)=\boldsymbol s}.
\]
Let $\pi_{\boldsymbol s}$ be the exact probability of the table
$\boldsymbol s=(s_z(L_j(n)))_j$ for a Haar-distributed profinite integer
$n$. Keep only cells of positive mass. Cauchy--Schwarz gives
\begin{equation}\label{comm:cell-CS}
 \E_v\sum_{\boldsymbol s}|W_{\boldsymbol s}(v)|
 \le\left(\E_v\sum_{q(\boldsymbol s)\le Q_*}
      \frac{|W_{\boldsymbol s}(v)|^2}{\pi_{\boldsymbol s}}\right)^{1/2}.
\end{equation}
For fixed forms,
\begin{equation}\label{comm:pi-bound}
 (q(\boldsymbol s)\pi_{\boldsymbol s})^{-1}
 \ll(\log(2z))^{C_m}.
\end{equation}
At a prime not dividing a slope, intercept or determinant, the local
empty state has mass $1-m/p$, and an occupied state of exact valuation
$e$ has mass $p^{-e}(1-1/p)$. At the finitely many remaining primes,
a soluble configuration contains a residue class modulo
$p^{v_p(q)+1}$. These descriptions prove \eqref{comm:pi-bound}.

Discard rough $v\le X_0$, where
$X_0=\exp(\sqrt{\ell\log(2\max(y,z))})$, before applying
\eqref{comm:cell-CS}. The loss is $o(1)$ by
\eqref{comm:rough-window}. The parameters satisfy
\[
 \frac{\log X_0}{\log(2\max(y,z))}\longrightarrow\infty,\qquad
 \frac{\log X_0}{\ell}\longrightarrow0,\qquad
 A=X_0^{o(1)},\qquad Q_*=X_0^{o(1)}.
\]
For $a,a'\sim A$, let $P_{\boldsymbol s}(a,a')$ be the joint
probability of $S(av)=S(a'v)=\boldsymbol s$ in the local rough model.
Apply Lemma~\ref{comm:uniform-sieve} to the $2m$ forms with slopes
$(h_ja)_j,(h_ja')_j$ and intercepts $(k_j)_j,(k_j)_j$.
Here $Q_0=1$ and the two tables are identical, so their joint forced
modulus is $q(\boldsymbol s)\le B=Q_*$, not its square.
In particular the slopes are $O(y^{u_2})=X_0^{o(1)}$, although the
lemma does not need this bound for its counting constants.

Let $\mathcal Q_A^{\rm phys}$ denote the squared expression on the
right of \eqref{comm:cell-CS}, after this deletion, and let
$\mathcal Q_A^{\rm loc}$ be its local counterpart:
\[
 \mathcal Q_A^{\rm loc}
 =\frac1{A^2}\sum_{a,a'\sim A}g(a)\overline{g(a')}
    \sum_{q(\boldsymbol s)\le Q_*}
       w_{q(\boldsymbol s)}(a)w_{q(\boldsymbol s)}(a')
       \frac{P_{\boldsymbol s}(a,a')}{\pi_{\boldsymbol s}}.
\]
Since the interval weights and $g$ are bounded, the harmonic estimate
\eqref{comm:sieve-harmonic}, averaged over $a,a'$, gives
\begin{equation}\label{comm:pooled-sieve-transfer}
 \left|\mathcal Q_A^{\rm phys}
       -\vartheta_I\mathcal Q_A^{\rm loc}\right|
 \ll \epsilon_{X_0}\mathcal U_A+
       \frac{Q_*^2X_0^{-11/12}(\log(2X_0))^C}{m_y\ell},
\end{equation}
where
\begin{equation}\label{comm:unsigned-bound}
 \mathcal U_A=
 \frac1{A^2}\sum_{a,a'\sim A}\sum_{q(\boldsymbol s)\le Q_*}
       \frac{P_{\boldsymbol s}(a,a')}{\pi_{\boldsymbol s}}=O(1).
\end{equation}
The second power of $Q_*$ in
\eqref{comm:pooled-sieve-transfer} comes from the inverse weight
$\pi_{\boldsymbol s}^{-1}\ll Q_*(\log(2z))^{C_m}$,
after the sum of absolute cell remainders has already cost one
power of $Q_*$. The displayed absolute error is
$X_0^{-11/12+o(1)}/\ell$, hence in particular $O(X_0^{-3/4})$.
Since $|\mathcal Q_A^{\rm loc}|\ll\mathcal U_A$, replacing
$\vartheta_I$ by one costs at most
$O((\log X_0+\log(2y))\mathcal U_A/\ell)$.
The next two subsections prove
$\mathcal Q_A^{\rm loc}=o(1)$ and \eqref{comm:unsigned-bound}
entirely in the local model. Thus the relative error multiplies
an absolute $O(1)$ quantity. This is needed when
$\ell/\log\max(y,z)$ tends to infinity arbitrarily slowly.

\subsection{A local expansion with a prescribed modulus}

Let $\mathcal B$ contain all prime divisors of the slopes, intercepts
and nonzero pairwise determinants, and all primes at most $2m+2$.
Set
\[
 R(a,a')=aa'\prod_{i,j}(k_ih_ja'-k_jh_ia).
\]
For a good prime $p\le z$ not dividing $q$, the local factor for the
joint empty condition has reference value $1-2m/d_p$, where
$d_p=p-1$ for $p\le y$ and $d_p=p$ otherwise. Its correction is
$O_m(1/p)$, depends on $a,a'\bmod p$, and vanishes unless $p\mid R$.

If $p^e\Vert q$ is good, only one site can be occupied. Its joint exact
valuation requires $p\nmid aa'$ and $a\equiv a'\pmod{p^e}$.
After multiplication by $p^e$, the factor is
\[
 \frac p{d_p}\mathbf1_{p\nmid aa',\ a\equiv a'\bmod p^e}
 \left(1-\frac2p+\frac1p
                \mathbf1_{a\equiv a'\bmod p^{e+1}}\right).
\]
At a bad prime the normalised factor is $O_{\mathcal B}(1)$ and is
determined modulo $p^{v_p(q)+1}$. In every nonempty cell,
$q\mid C(a-a')$ for a fixed $C$, for instance a multiple of
$\prod_jk_j^2$. Indeed $s_j\mid h_jv(a-a')$ and the common divisors
with $h_jv$ are bounded in terms of $k_j$.

Expand the good local factors into their reference and correction
terms. The contribution indexed by the squarefree product $d$ of
corrected primes, in the kernel $qP_{\boldsymbol s}$, depends only on
residues modulo $Q=C_0qd$, with fixed $C_0$, and satisfies
\begin{equation}\label{comm:kernel-expansion}
 |k_{d,\boldsymbol s}(a,a')|
 \ll (\log(2A))^{C_m}\frac{B^{\omega(d)}}d
 \mathbf1_{a\equiv a'\bmod q/(q,C)}
 \mathbf1_{p\mid d\Rightarrow p\mid R(a,a')}.
\end{equation}
The product of the factors $p/d_p$ is at most logarithmic in
$\log(3q)$; all remaining reference factors are at most one.
In particular no reference involves the full primorial up to $z$.

Take $D=A^{\eta/2}$. For $R\ne0$,
$|R|\ll A^{m^2+2}$, and there are only $A^{o(1)}$ permitted cells for
the pair $(a,a')$, since $q\mid C(a-a')$. Thus the tail in
\eqref{comm:kernel-expansion} is at most
\[
 (\log(2A))^{C_m}D^{-1/2}
       \prod_{p\mid R}(1+Bp^{-1/2})=D^{-1/2}A^{o(1)},
\]
also after summing cells. If $R=0$ and $a\ne a'$, the pair lies on
one of finitely many rational lines, giving $O(A)$ pairs and
$A^{o(1)}$ cells. The real and truncated kernels give
$A^{-1+o(1)}$ after division by $A^2$.
On the exact diagonal the total real or truncated contribution is
$\ll Q_*(\log(2A))^{C'}/A=o(1)$, by counting the permitted cells.
The weight \eqref{comm:pi-bound} costs only additional logarithms.

For $d\le D$, the residue matrix modulo $Q=C_0qd$ has $O(d)$
possible entries in each row and column. Write
$S(Q,r;q)=\sum_{a\sim A,\ a\equiv r\bmod Q}g(a)w_q(a)$.
The inequality $2|uv|\le|u|^2+|v|^2$ bounds a cell's contribution by
\[
 \ll\frac{(\log(2A))^{C_m}B^{\omega(d)}}{A^2}
       \sum_{r\bmod Q}|S(Q,r;q)|^2.
\]
For each $Q$, the number of choices of $q,d$ and cell is bounded by
a fixed power of $d_2(Q)$. Since $Q\ll A^{1-\eta/2}$,
\eqref{comm:progression-dispersion} makes the signed total $o(1)$.

\subsection{An absolute bound for the sieve transfer}
\label{comm:absolute-sieve}

It remains to justify \eqref{comm:unsigned-bound}. Compare uniform
integers $a,a'\sim A$ with two independent Haar profinite integers.
The truncation just proved has error $O(A^{-c_\eta})$ up to fixed
logarithmic factors. Under Haar measure, a correction prime not dividing
$q$ requires one of a bounded number of lines modulo $p$, and therefore
has an additional probability factor $O_m(1/p)$. At $p^e\Vert q$ a
correction requires equality modulo $p^{e+1}$, giving the same additional
factor conditional on equality modulo $p^e$. Consequently
\[
 \E_{a,a'\text{ Haar}}|k_{d,\boldsymbol s}(a,a')|
 \ll (\log(2A))^{C_m}\frac{B_1^{\omega(d)}}{q d^2}.
\]
Since $\sum_{\boldsymbol s:q\le Q_*}1/q$ is bounded by a fixed
power of $\log(2A)$, the tail is negligible under Haar measure too.

For $d\le D$, change the distribution of one argument at a time.
Each residue modulo $Q$ has probability error $O(1/A)$, and only
$O(d)$ residues are permitted for the second argument at a fixed
first argument. Including \eqref{comm:pi-bound}, the error per cell
and per $d$ is
$O((\log(2A))^{C_m}B^{\omega(d)}/A)$.
There are $O(Q_*(\log(2A))^{C_m})$ cells. The total error is $o(1)$
because $DQ_*\ll A^{1-\eta/2}$.

For the full Haar expression, lift $q\le Q_*$ by positivity. At a
fixed profinite $v$, the two tables are independent. If their common
law is $\pi_{\boldsymbol s}(v)$, the expression becomes
$\E_v\sum_{\boldsymbol s}\pi_{\boldsymbol s}(v)^2/
\pi_{\boldsymbol s}$. It factors over primes. For $p\le y$, $v$ is
a unit and multiplication by $v$ preserves Haar measure, so the local
factor is one. For $y<p\le z$, the prime is eventually good: if $v$
is a unit the factor is one, while if $p\mid v$ the table is the empty
state, of probability $1-m/p$ under the reference law. The averaged
factor is
\[
 (1-1/p)+\frac1{p(1-m/p)}=1+O_m(p^{-2}).
\]
The Euler product is bounded. This proves
\eqref{comm:unsigned-bound} independently of the physical measure.
Equation~\eqref{comm:pooled-sieve-transfer} now transfers the signed
local $o(1)$ estimate to the physical quadratic expression, and
\eqref{comm:cell-CS} proves Proposition~\ref{comm:below-crt}.

\begin{corollary}[The optimal sign with pooled inputs]
\label{comm:pooled-sign}
For the three specified neighbours and the regime of
Theorem~\ref{comm:thm-reconstruction},
\[
 \left\|\E_I[\lambda(n)\mid v,S]\right\|_1
 \longrightarrow P(\infty,\tau).
\]
Thus the optimal probability of correctly predicting $\lambda(n)$
tends to $(1+P(\infty,\tau))/2$.
\end{corollary}

\begin{proof}
For finite positive $\tau$, the product $\prod_jS_j$ and their least
common multiple differ by a bounded factor, because their pairwise
greatest common divisors divide fixed determinants. Thus
$\log q/\log y\Rightarrow\tau(D_1+D_2+D_3)$ jointly with
$\log a/\log y\Rightarrow D_0$. Apply
Proposition~\ref{comm:below-crt} and let
$u_1\downarrow0$, $u_2\uparrow\infty$, $\eta\downarrow0$.
Continuity gives the upper bound. The selective reconstruction theorem
gives the lower bound by returning $\lambda(\widehat n)$ on acceptance
and zero on erasure. At $\tau=0$, the same cancellation argument and
tightness give zero. At $\tau=\infty$, selective reconstruction gives
one, which is already the maximal possible advantage.
\end{proof}

\section{The exact cost of one message for a Liouville sign}
\label{comm:message}

\begin{theorem}[One-message sign prediction]\label{comm:one-message}
Under the hypotheses of Theorem~\ref{comm:thm-reconstruction}, let
$\mathcal A_I(b)$ be the supremum of
$|\E_I\lambda(n)F(v,\mathsf M)|$ over $[-1,1]$-valued outputs and
one message $\mathsf M$ from Bob to Alice of at most $b$ bits.
Then
\[
 \mathcal A_I(b)\longrightarrow P(t,\tau),\qquad
 \operatorname{Succ}_I^*(b)\longrightarrow\frac{1+P(t,\tau)}2.
\]
Public randomness is allowed. No assertion of this sign upper bound is
made for interaction with an unrestricted preliminary message from Alice.
\end{theorem}

The lower bound follows from the selective decoder. For the upper
bound, Proposition~\ref{comm:below-crt} treats the region where the
combined modulus is too small. It remains to prove cancellation on
each dyadic interval $A<a\le2A$, with
$a\in[y^{u_1},y^{u_2}]$, for which
\begin{equation}\label{comm:bit-gap}
 2^b\le A^{1-\delta}
\end{equation}
with fixed $\delta,u_1,u_2>0$. This argument permits arbitrary
$\log z/\log y$, including a limit of infinity.

\subsection{From a message to a weighted quadratic expression}
\label{comm:message-quadratic}

Fix the public randomness. The messages partition the exact tables
into $B_1,\ldots,B_N$, $N\le2^b$. Remove a fixed bad-prime set
$\mathcal B$ containing all divisors of slopes, intercepts and
determinants, and all $p\le2m+2$. Their valuations can first be bounded
by a fixed $J$, losing $o_{J\to\infty}(1)$, uniformly in sufficiently
large windows. We may give these coordinates to Alice for free.
There are then finitely many classes modulo a fixed $Q_0$ for $n$ and,
after factorisation, for $a$ and $v$. Include the class of $a$ in $g$
and the class of $v$ in the sieve. All subsequent conductors are
coprime to $Q_0$.

Let $\pi$ be the law of the good-prime table when its central argument
is a Haar unit at each good $p\le z$, and set $\alpha_l=\pi(B_l)$.
Discard messages with $\alpha_l<A^{-\delta/4}/N$ before using inverse
weights. For all dyadic intervals one may use the common cutoff
$y^{-u_1\delta/4}/N$. The ordinary profinite table law is dominated
by $C\pi$: an occupied state has density ratio $(p-1)/p$, and the
empty state has ratio
\[
 \frac{1-m/p}{1-m/(p-1)}=1+O_m(p^{-2}).
\]
The total variation conclusion of Lemma~\ref{comm:uniform-sieve},
applied to the fixed forms in the origin $n$ with no roughness
condition ($y=1$ in that lemma), remains valid on each of the fixed
classes modulo $Q_0$. Since the union of the discarded cells has
$\pi$-mass at most $y^{-u_1\delta/4}$, its physical mass is $o(1)$.
For the remaining messages,
\begin{equation}\label{comm:alpha}
 \alpha_l^{-1}\le NA^{\delta/4}\le A^{1-3\delta/4}.
\end{equation}
A common cutoff $y^{-\epsilon_0}/N$ with
$0<\epsilon_0<u_1\delta/4$ gives the same dyadic inequality.

Discard $v\le X_0=\exp(\sqrt{\ell\log(2\max(y,z))})$.
Put $H=X_0^{1/20}$ and truncate the full tables, including their
fixed bad-prime coordinates, at $\prod_js_j\le H$.
The low-$v$ deletion has mass
$O((\log X_0+\log(2y))/\ell)=o(1)$.
The Rankin estimate \eqref{comm:sieve-rankin} and the table-tail
conclusion of Lemma~\ref{comm:uniform-sieve}, again applied first to
the physical origin with fixed slopes, show that the discarded table
mass is $o(1)$. These deletions precede Cauchy--Schwarz and every
inverse probability weight. Intersect $B_l$ with the product
truncation; the original $\alpha_l$ may be retained, so
$\sum_l\alpha_l\le1$ and the new cell probabilities are no larger.

Use $g$ from \eqref{comm:truncation}, now including the bounded weight
$A/a$, the dyadic interval, and the fixed class. Cauchy--Schwarz in
the message and then in $v$ bounds the absolute dyadic correlation by
the square root of
\begin{equation}\label{comm:message-CS}
 \E_{v\text{ physical}}\sum_l\frac1{\alpha_l}
 \left|\frac1A\sum_{a\sim A}g(a)
               \mathbf1_{S(av)\in B_l}\right|^2.
\end{equation}
The freely chosen output function has disappeared.
We prove that the corresponding profinite expression is $o(1)$ for
the signed $g$, and $O(1)$ for the unsigned sequence $1$.

Here is the precise second application of
Lemma~\ref{comm:uniform-sieve}. For fixed $a,a'\sim A$, use the
$2m$ forms with slopes $(h_ja)_j,(h_ja')_j$, and retain the prescribed
class of $v\bmod Q_0$ in both the physical and local measures.
The two tables can now be different. Their joint forced modulus
satisfies
\[
 \operatorname{lcm}(s_1,\ldots,s_m,s'_1,\ldots,s'_m)
       \le\prod_j s_js'_j\le H^2=X_0^{1/10}.
\]
Thus take $B=H^2$, with the extra fixed modulus handled by $Q_0$
in the lemma. For every $X\ge X_0$,
\eqref{comm:sieve-remainder} bounds the sum of the normalised
absolute remainders, over all pairs of retained tables, by
\[
 C H^2X^{-11/12}(\log(2X))^C
       \le X^{-49/60+o(1)}.
\]
This estimate is uniform over $a,a'$; their slopes are
$O(y^{u_2})=X_0^{o(1)}$.

The test applied to the two exact cells is
\[
 K(\boldsymbol s,\boldsymbol s')
     =\sum_l\frac{\mathbf1_{\boldsymbol s,\boldsymbol s'\in B_l}}
                    {\alpha_l},
 \qquad
 0\le K\le\alpha_*^{-1},\qquad
 \alpha_*=\min_l\alpha_l.
\]
Disjointness of the message cells gives the pointwise bound; there
is no additional factor $N$. Let $\mathcal V_A^{\rm phys}$ denote
\eqref{comm:message-CS} with the low-$v$ deletion and the fixed
class retained, and let $\mathcal V_A^{\rm loc}$ be the same
quadratic expression in the local rough model. Write
$\mathcal U_A^{\rm msg}$ for its unsigned version with $g=1$.
Averaging \eqref{comm:sieve-harmonic} over $a,a'$ gives
\begin{equation}\label{comm:message-sieve-transfer}
 \left|\mathcal V_A^{\rm phys}
         -\vartheta_I\mathcal V_A^{\rm loc}\right|
 \ll \epsilon_{X_0}\mathcal U_A^{\rm msg}
       +\frac{\alpha_*^{-1}H^2X_0^{-11/12}
                       (\log(2X_0))^C}{m_y\ell}.
\end{equation}
By \eqref{comm:alpha},
$\alpha_*^{-1}\le A^{1-3\delta/4}=X_0^{o(1)}$, and
$m_y^{-1}\ll\log(2y)=X_0^{o(1)}$.
The absolute term in \eqref{comm:message-sieve-transfer} is
therefore $X_0^{-49/60+o(1)}/\ell$, and in particular
$O(X_0^{-2/3})$. Replacing $\vartheta_I$ by one costs at most
$O((\log X_0+\log(2y))\mathcal U_A^{\rm msg}/\ell)$.

The following two subsections prove
$\mathcal V_A^{\rm loc}=o(1)$ and
$\mathcal U_A^{\rm msg}=O(1)$ using only the local model.
Both the relative sieve error and the harmonic normalisation error
then tend to zero without a logarithmic loss, even for arbitrarily
slow growth of $\ell/\log(2\max(y,z))$.

\subsection{Small conductors}

In the profinite rough model, condition on the set $\mathcal J$ of
primes $y<p\le z$ that divide $v$. At these good primes all forms
$h_jav+k_j$ are units, independently of $a$. Outside $\mathcal J$,
$v$ is a product of Haar units. The conditional reference law is
dominated by $C(\mathcal J)\pi$, where
\[
 C(\mathcal J)=\prod_{p\in\mathcal J}
                  (1-m/(p-1))^{-1},\qquad
 \E_{\mathcal J}C(\mathcal J)
 =\prod_{y<p\le z}(1+O_m(p^{-2}))\ll1.
\]
This is uniform even if $\log z/\log y\to\infty$.
Omit the forced coordinates and let $\nu$ be the remaining table law.

Let $G=\prod_{p\le z,\,p\notin\mathcal B\cup\mathcal J}
\mathbb Z_p^\times$. A continuous character $\chi$ has an exact
primitive conductor $q$; extend it by zero when an integer is not a
unit at a prime dividing $q$. For the table $S_1$ of a Haar element
of $G$, put $R_\chi(s)=\E[\chi(v)\mid S_1=s]$. If $\pi_p(0)$
is the local empty probability, then $\pi_p(0)=1-m/(p-1)$.
Define
\[
 w_a(s)=\prod_{\substack{p\mid a\\p\text{ indexes }G}}
              \frac{\mathbf1_{s_p=0}}{\pi_p(0)}.
\]
The law of $S(av)$ is $w_a\,d\nu$. If $p\mid(a,q)$ the local
Fourier coefficient is zero. Otherwise multiplication by $a$ on the
unit coordinates gives
\begin{equation}\label{comm:fourier-coefficient}
 \int_G\mathbf1_{S(av)\in B_l}\overline{\chi(v)}\,dv
 =\chi(a)\int_{B_l}\overline{R_\chi(s)}w_a(s)\,d\nu(s).
\end{equation}

For $p^e\Vert q$, the local squared norm of $R_\chi$ is
$O_m(p^{-e})$. At exact valuation $k$, one knows a residue modulo
$p^k$ with one child residue excluded. The character average is zero
if $k<e-1$, at most $1/(p-1)$ in modulus if $k=e-1\ge1$, and at
most one if $k\ge e$; the last states have mass $O_m(p^{-e})$.
For $e=1$, the empty state has character average $O_m(1/p)$ by
orthogonality after deleting the $m$ roots, and occupied states have
mass $O_m(1/p)$. Thus
\[
 \|R_\chi\|_2^2\le C^{\omega(q)}/q.
\]
On the support of $\chi(a)$, the weight $w_a$ uses no prime dividing
$q$, so these factors integrate independently. With
$\theta_p=\pi_p(0)^{-1}-1\ll_m1/p$ and the squarefree
multiplicative extension $\theta_d$, one has
\[
 \int w_aw_{a'}\,d\nu
 =\prod_{p\mid(a,a')}(1+\theta_p)
 =\sum_{d\mid(a,a')}\theta_d.
\]

Apply Parseval on $G$, retaining conductors
$q\le D=A^{1-\delta/2}$. Cauchy--Schwarz on each message cell,
using $\nu(B_l)\le C(\mathcal J)\alpha_l$, bounds their total by
\begin{equation}\label{comm:small-conductors}
 \frac{C C(\mathcal J)}{A^2}
 \sum_{d\le2A}\theta_d
 \sum_{q\le D}\frac{C_1^{\omega(q)}}q
 \sum_{\chi\bmod q}^{*}
 \left|\sum_{\substack{a\sim A\\d\mid a}}g(a)\chi(a)\right|^2.
\end{equation}
Positivity permits extending the conductor sum to all $q$.
For $R<q\le2R$, $R\ge(\log A)^G$, the multiplicative large sieve
bounds the contribution for a fixed $d$, before $\theta_d$, by
\[
 O_\epsilon\left(R^{-1+\epsilon}/d^2+
                         R^{1+\epsilon}/(Ad)\right).
\]
Here $C_1^{\omega(q)}\ll_\epsilon q^\epsilon$ and $\chi(d)$
separates when $(d,q)=1$; otherwise the summand is zero.
Since $\sum_d\theta_d/d\ll1$, the sum up to $D$ saves any desired
logarithmic power by choosing $\epsilon<\delta/4$ and then $G$ large.

For $q\le(\log A)^G$, the terms $d>(\log A)^H$ are negligible
when $H$ is large, by the trivial bound and
$\theta_d\ll_\epsilon d^{-1+\epsilon}$. For polylogarithmic $q,d$,
open $a=ru$ in the truncated convolution. Since $P^-(r)>y$,
$(r,d)=1$ and $d\mid u$. Write $u=dm$. Siegel--Walfisz for
$\lambda(m)\chi(m)$, with the fixed residue condition and partial
summation, gives
\[
 O_{B,G,H}\left(\frac A{rd}(\log A)^{-B}\right).
\]
Indeed the remaining Liouville factor lies above $Y_0/d$, and its
logarithm is $\gg\sqrt{\log A}$. The rough reciprocal sum in $r$
is bounded. Thus \eqref{comm:small-conductors} is $o(1)$ for signed
$g$. For the unsigned expression remove the fixed class by positivity
before Parseval. Nonprincipal primitive characters have partial sums
$O(q)$, and the conductor-one term is
$O(\sum_d\theta_d/d^2)=O(1)$. The same calculation yields $O(1)$.

\subsection{Large conductors and the exceptional rational lines}

At a good prime, let $J_{p,e}(a,a')$ be the joint law of the two
tables when two Haar units $v,v'$ are conditioned to agree modulo
$p^e$ and are independent within that class. For $e=0$ they are
independent. Put $K_{p,0}=J_{p,0}$ and
$K_{p,e}=J_{p,e}-J_{p,e-1}$ for $e\ge1$.
Pairing against functions of the tables, $J_{p,e}$ is projection on
characters of conductor dividing $p^e$; the difference selects exact
conductor $p^e$. Thus $K_q=\bigotimes_pK_{p,v_p(q)}$ is precisely
the contribution of all characters of exact conductor $q$ to Parseval
at $(a,a')$. This is first an identity for finitely truncated tables
and then follows by convergence of the orthogonal projections.

Use the same polynomial $R(a,a')$ as above. If $p\nmid R$, the
$2m$ roots are distinct modulo $p$. Passing from two independent
residues to an identical residue changes their first-level correlation
only. Both marginal laws are fixed; the mass of simultaneously
occupied states in the independent law is $O_m(p^{-2})$, whereas
it is zero in the common-residue law. It follows that
\[
 \|K_{p,1}\|_{\rm var}\ll_m p^{-2}\quad(p\nmid R),\qquad
 \|K_{p,1}\|_{\rm var}\ll_m p^{-1}\quad(p\mid R).
\]
Here $\|\cdot\|_{\rm var}$ is absolute mass, without a factor $1/2$.
If $p\mid a$ or $p\mid a'$, one marginal is deterministic and the
difference is actually zero. For $e\ge2$, a nonzero difference
requires a root of one family to agree with a root of the other
modulo $p^{e-1}$. This implies $p^{e-1}\mid R$.
The relevant common class has mass $O_m(p^{1-e})$ and the next digit
changes a valuation with probability $O_m(1/p)$; equality of
marginals then gives
\[
 \|K_{p,e}\|_{\rm var}\ll_m p^{-e}.
\]

For $R\ne0$, $|R|\ll A^{m^2+2}$. For fixed $0<\epsilon<1$,
\begin{align*}
 \sum_{q>D}\|K_q(a,a')\|_{\rm var}
 &\ll D^{-1+\epsilon}
   \prod_{p\nmid R}(1+C_m p^{-1-\epsilon})
   \prod_{p\mid R}(1+C_{m,\epsilon})\\
 &\le D^{-1+\epsilon}A^{o(1)}.
\end{align*}
This is uniform in $\mathcal J$. The message test
$\sum_l\mathbf1_{s,s'\in B_l}/\alpha_l$ is bounded by
$\max_l\alpha_l^{-1}$. Combining with \eqref{comm:alpha} and
$D=A^{1-\delta/2}$ makes this tail $o(1)$ for sufficiently small
$\epsilon$.

If $R=0$, then $a'=a$ or $a'/a$ is one of a fixed finite set of
rational numbers, so there are $O(A)$ pairs. The full joint law is
a probability, and the sum of variations for conductors at most $D$
is $O((\log A)^C)$ by the local $O_m(p^{-e})$ bounds and Mertens'
product estimate. Subtract the finite projector from the full law
instead of summing an infinite tail absolutely. These pairs contribute
\[
 O\left(A^{-1}(\log A)^C\max_l\alpha_l^{-1}\right)=o(1).
\]
The same estimates justify passage from truncated valuations to exact
tables. Averaging $C(\mathcal J)$ finishes the signed $o(1)$ and
unsigned $O(1)$ estimates for the profinite version of
\eqref{comm:message-CS}, with any fixed bad-prime class contributing
only its bounded mass. In the notation of
\eqref{comm:message-sieve-transfer}, these are precisely
$\mathcal V_A^{\rm loc}=o(1)$ and
$\mathcal U_A^{\rm msg}=O(1)$.
That transfer estimate now proves cancellation under
\eqref{comm:bit-gap} in the physical experiment.

To finish Theorem~\ref{comm:one-message}, split according to
$\log_y a\le t+\epsilon$ or its complement. On the first set use
the pooled-input upper bound and Proposition~\ref{comm:below-crt};
on the second use \eqref{comm:bit-gap} on the dyadic intervals.
Restrict first to $y^{u_1}<a\le y^{u_2}$, then let
$u_1\downarrow0$, $u_2\uparrow\infty$ and all fixed boundary margins
decrease to zero. The joint Dickman law has null boundaries.
When $\tau=\infty$, the neighbouring modulus dominates $a$ in
probability and only the communication bound is needed. When
$\tau=0$, the pooled-input bound is zero. At $t=\infty$,
Corollary~\ref{comm:pooled-sign} and selective decoding suffice.
An unrestricted preliminary message depending on $v$ would make the
partition $B_l$ depend on $v$; the proof above does not cover that
different protocol.

\section{The Dickman curve and a reproducible numerical value}
\label{comm:numerics}

The limiting probability has useful exact and asymptotic forms.
For $0\le t\le\min(1,\tau)$ with $\tau>0$,
\begin{equation}\label{comm:small-budget-formula}
 P(t,\tau)=e^{-\gamma}t-
             \frac{e^{-4\gamma}t^4}{24\tau^3}.
\end{equation}
Indeed the density of $D_0$ is $e^{-\gamma}$ on $(0,1)$, and for
$Q=D_1+D_2+D_3$,
$\Prb(Q<x)=e^{-3\gamma}x^3/6$ on $0<x\le1$.
Integrate $\Prb(Q>u/\tau)$ against $e^{-\gamma}\,du$.

The same convolution gives
$\Prb(Q<x)\le e^{-3\gamma}x^3/6$ for every $x>0$, since the
Dickman density is bounded by $e^{-\gamma}$. Its cumulants are
$\kappa_j(D)=1/j$, so $\E D^3=17/6$. Hence
\begin{equation}\label{comm:large-ratio}
 1-P(\infty,\tau)\le\frac{17}{36}e^{-3\gamma}\tau^{-3},
 \qquad
 1-P(\infty,\tau)\sim\frac{17}{36}e^{-3\gamma}\tau^{-3}
 \quad(\tau\to\infty).
\end{equation}
The asymptotic follows by dominated convergence after conditioning
on $D_0$; this is a second limit, after the arithmetic window limit.
With a single neighbour $n+1$ and equal thresholds, the corresponding
limiting pooled reconstruction probability equals $1/2$ by symmetry of
two independent continuous Dickman variables.

\begin{proposition}[Equal thresholds]\label{comm:certified-number}
For three neighbours and equal thresholds,
\[
 0.9302864610<P(\infty,1)<0.9302864868.
\]
Accordingly, the limiting optimal success probability for the sign
in the pooled or unlimited-one-message experiment lies between
$0.9651432305$ and $0.9651432434$.
\end{proposition}

\begin{proof}
Let $Z=D_0-D_1-D_2-D_3$ and put
\[
 A(t)=\int_0^t\frac{\cos u-1}{u}\,du,\qquad
 B(t)=\int_0^t\frac{\sin u}{u}\,du.
\]
The characteristic function of $Z$ is $\exp(4A(t)-2iB(t))$.
The inversion formula of Gil-Pelaez~\cite{GilPelaez} at zero, justified
here either by an exponential regulariser or by the Dirichlet
integral, gives
\[
 P(\infty,1)=\frac12+\int_0^\infty f(t)\,dt,
 \qquad f(t)=\frac{e^{4A(t)}\sin(2B(t))}{\pi t}
           =-\frac1\pi\E\int_0^Z\cos(tu)\,du.
\]
In particular $f(0)=2/\pi$.
Since $A(t)=\operatorname{Ci}(t)-\gamma-\log t$,
$B(t)=\operatorname{Si}(t)$, integration by parts in the tails gives
$|\operatorname{Ci}(t)|\le2/t$ and $|B(t)-\pi/2|\le2/t$.
For $T>8$ it follows that
\begin{equation}\label{comm:fourier-tail}
 \left|\int_T^\infty f(t)\,dt\right|
 \le\frac4{15T^5(1-8/T)}.
\end{equation}
We used $e^{-4\gamma}\le1$, $e^{8/T}\le(1-8/T)^{-1}$ and $\pi>3$.
The fifth moment of $D_0+D_1+D_2+D_3$ is $14024/5$, obtained from
cumulants $4/j$ and the recurrence
$m_{n+1}=\sum_{i=0}^n\binom ni\kappa_{i+1}m_{n-i}$.
Differentiation in the expectation representation of $f$ yields
\[
 \sup_t|f^{(4)}(t)|\le\frac{\E|Z|^5}{5\pi}
                      \le\frac{14024}{75}.
\]
Composite Simpson integration on $[0,48]$, with spacing $1/256$,
therefore has error at most $1753/150994944000$.
The tail bound \eqref{comm:fourier-tail} is $1/796262400$.

The accompanying standard-Python program
\texttt{verification/dickman\_certificate.py} evaluates the finite
Simpson sum with outward-rounded integer intervals in units of
$2^{-192}$. At $t=k/256$, it sums the power series for $A$ and $B$
through degree $240$ and bounds each alternating tail by
$t^{240}/(240\cdot240!)$. For $e^{4A}$ and $\sin(2B)$ it first
checks that the arguments have modulus at most $24$, then sums
through degree $160$ and bounds the absolute tail by
$2\cdot24^{161}/161!$. The identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$ supplies an interval for $\pi$
using consecutive alternating sums. Adding the two analytic errors
gives the displayed rational decimal bounds. The execution record is
\texttt{verification/dickman\_output.txt}. Both files accompany this
article in the source supplement and in the \href{https://doi.org/10.5281/zenodo.24443266}{Zenodo PDF}
attachment \texttt{dickman-certificate.zip}. This calculation certifies the
limiting probability; it supplies no rate of arithmetic convergence.
\end{proof}
\section*{AI assistance and verification}
\addcontentsline{toc}{section}{AI assistance and verification}
The author used OpenAI's GPT-6 Astra Pro to assist with derivations,
computation, critical reading and preparation of the English text.
The accompanying supplement contains the programs for the finite
reciprocity checks and the integer-interval Dickman certificate, together
with their reproduced outputs. The programs verify the stated finite
identities and numerical enclosure. The author is responsible for the
mathematical arguments and the final text.

\end{document}